\documentclass[a4paper,UKenglish,cleveref,autoref]{lipics-v2021}
\hideLIPIcs
\usepackage{booktabs}
\title{Which Skolem Relations Can~Be~Added~to~Addition?}
\titlerunning{Which Skolem Relations Can Be Added to Addition?}
\author{Szilárd Zsolt Fazekas}{Akita University, Japan}{}{}{}
\author{Florin Manea}{University of Göttingen, Germany}{}{}{}
\authorrunning{S. Z. Fazekas and F. Manea}
\Copyright{Szilárd Zsolt Fazekas and Florin Manea}
\ccsdesc[500]{Theory of computation~Logic}
\ccsdesc[300]{Theory of computation~Computability}
\keywords{Presburger arithmetic, Skolem arithmetic, definability, decidability, Büchi arithmetic, prime numbers}

\newcommand{\N}{\mathbb{N}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Primes}{\mathbb{P}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Bu}{\mathsf{Val}}   
\newcommand{\Po}{\mathsf{Pow}^{\times}}   
\newcommand{\Pw}{\mathsf{Pow}}   
\newcommand{\Mm}{\mathfrak{M}}   
\newcommand{\K}{\mathsf{Sk}}
\newcommand{\iref}[1]{\textup{(\ref{#1})}}
\newcommand{\condition}[1]{\hyperlink{condition-#1}{\textup{(#1)}}}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\newcommand{\Ord}{\mathfrak I}
\newcommand{\cP}{\mathcal Q}
\newcommand{\EP}{\mathcal A}
\newcommand{\LeanId}[1]{{\small\texttt{\detokenize{#1}}}}

\begin{document}
\maketitle

\begin{abstract}
A relation on the positive integers is called a Skolem relation if it is
first-order definable from multiplication, possibly with named constants.
Given a finite list of such relations, how can we tell whether adjoining
them to addition preserves decidability?

We show that decidability is preserved precisely when a single prime $p$
and one of two expansions of addition suffice to define the entire list.
The first expansion assigns to each integer the largest power of $p$ that
divides it, while the second provides the powers of $p$ together with
multiplication restricted to those powers. From the input formulas we
either compute definitions in a common expansion or exhibit two entries,
possibly equal, that together give an undecidable theory.

When no constants are named, a Skolem relation preserves decidability
exactly when it is a Boolean combination of $x_i=1$ and $x_i=x_j$.
Every other such relation defines, over addition, the powers of all but
finitely many primes and hence gives an undecidable theory. In arity
one it even defines multiplication over addition. In particular, addition
and the prime predicate define multiplication.

For Skolem relations we also characterise automaticity by counting the
distinct relations that remain when we fix residues and vary the
quotients, and we determine exactly which infinite sets of moduli give
bounded counts. Finally, if every unary set definable in an expansion
of addition is definable from addition and the powers of a fixed base,
then the same holds for all Skolem relations definable in that expansion,
regardless of arity. Our Lean formalisation of the classification assumes
the external decision results and three estimates on the distribution of primes.
\end{abstract}

\section{Introduction}\label{sec:intro}

A finite automaton can check an addition by reading the digits of the
summands and their sum in parallel, keeping just the carry in its state.
Since Boolean operations and projection on automata implement the logical
connectives and quantifiers, this observation leads to a decision procedure
for the first-order theory of addition. The procedure continues to work
when we add any finite list of relations recognised by automata in the
same base~\cite{BruyereHMV94}. If the relations are given by arithmetic
formulas, how can we tell whether such a base exists? And how much further
can we go if we allow other decision procedures?

We study these questions for relations defined by multiplication. Although
addition and multiplication each have a decidable first-order theory on
the natural numbers~\cite{Presburger29,Skolem30,Mostowski52}, together
they give true arithmetic. Once we have multiplication, even successor
suffices to define addition~\cite{Robinson49}. Starting from addition,
however, we have considerably more freedom in choosing which parts of
multiplication to retain.

Consider, for example, two relations on the positive integers. One assigns
to $x$ the largest power of $2$ dividing $x$, while the other consists
of the triples $(2^i,2^j,2^{i+j})$ for nonnegative integers $i,j$.
Both are definable from multiplication with the constant $2$, and either
can be added to addition while preserving decidability~\cite{Buchi60,BruyereHMV94,Semenov84}.
Yet if we add both, we can define multiplication on the entire domain.
We shall see why these two ways of using a prime account for \emph{every}
decidable case.

The example also explains why we take as input a finite list of first-order
formulas over multiplication, in which we allow finitely many named integers.
In the companion paper~\cite{Companion}, which considers the reverse problem
of adding relations to multiplication, all the individually permitted
relations can be used together. Here we must decide whether the relations
on the list are compatible, in the sense that adjoining them all to addition
preserves decidability. The answer depends only on the relations, even when
different presentations name different integers.

\subsection{Structures and main results}\label{sec:results}
Write $\N=\{0,1,\ldots\}$ and $\D=\N\setminus\{0\}$, and let $\Primes$
denote the set of primes. We work over $\D$, postponing the transfer to
$\N$ until \cref{sec:prelim}. Throughout the paper we use first-order
definability, identify functions with their graphs and allow truth
constants in Boolean combinations. Since $1$ is the unique element of
$(\D,+)$ that cannot be written as a sum, every positive integer is
definable by repeated addition. We can therefore eliminate parameters
in any expansion of addition.

A relation on $\D$ is \emph{Presburger} if it is definable in $(\D,+)$,
with the analogous convention on $\N$. We call a relation \emph{Skolem}
if it is definable from multiplication with finitely many named constants.
To keep track of these constants, we say that a relation is
\emph{Skolem over $S$}, for a finite set of primes $S$, if it has a
definition in which every prime divisor of a named positive constant
belongs to $S$. Equivalently, we may use the primes in $S$ themselves
as constants, which is why we call them the \emph{named primes} of the
presentation even when some are dispensable. Taking $S=\varnothing$
gives the parameter-free case, since multiplication defines its identity
and, on $\N$, also its zero.

\begin{definition}[The three prime structures]\label[definition]{def:structures}
For any integer $b\ge2$ let $b^\N=\{b^n:n\in\N\}$ and $\Pw_b=(\D,+,b^\N)$.
For a prime $p$, let $\nu_p(x)$ be the exponent of $p$ in $x$ and put
\[
 V_p(x)=p^{\nu_p(x)},\qquad
 M_p=\{(p^i,p^j,p^{i+j}):i,j\in\N\}.
\]
Our two \emph{target structures} at $p$ are the Büchi structure
$\Bu_p=(\D,+,V_p)$ and the power structure
$\Po_p=(\D,+,p^\N,M_p)$. Both define $\Pw_p$.
\end{definition}

To see that all three extra relations are Skolem over $\{p\}$, recall
that multiplication defines both divisibility and primality. An integer
is a power of $p$ precisely when every one of its prime divisors equals
$p$, and among the powers of $p$ dividing $x$ the greatest in the
divisibility order is $V_p(x)$. Conversely, the fixed points of $V_p$
are precisely the powers of $p$.

The two targets allow us to use these powers in different ways.
In $\Bu_p$ we can test a digit at a position specified by its weight
$p^i$, whereas in $\Po_p$ we can use $p^i$ to represent the index $i$
and add indices by means of $M_p$. Both targets have decidable
theories~\cite{Buchi60,BruyereHMV94,Semenov84}. For $\Po_p$ one may
either interpret the restricted product in addition with the exponential
function $n\mapsto p^n$ or use the direct argument of \cref{app:periods}.
Combining the two operations changes the situation completely, since
$V_p$ and $M_p$ together with addition define ordinary multiplication
(\cref{lem:positions}).

To state the classification, fix a finite set $S$ of primes and put
\[
 m_S=\prod_{p\in S}p,\qquad
 \D_S=\{x\in\D:x>1,\ \gcd(x,m_S)=1\},
\]
where $m_\varnothing=1$. We shall need two ways in which an expansion
$\Mm$ of $(\D,+)$ can distinguish integers by their prime divisors.
\begin{description}
\item[\hypertarget{condition-U}{(U)}] For some finite $S$, $\Mm$ defines
a nonempty proper subset of $\D_S$ that is Skolem over $S$.
\item[\hypertarget{condition-P}{(P)}] For some distinct primes $p,q$, $\Mm$
defines both $p^\N$ and $q^\N$.
\end{description}
We call $\Mm$ \emph{tame} if neither condition holds. In a tame expansion,
every definable unary predicate that is Skolem over $S$ must be constant
on $\D_S$, since otherwise intersecting it with $\D_S$ in both languages
would give a witness to the first condition.

\begin{theorem}[Finite-list classification]\label[theorem]{thm:main}
Let $R_1,\ldots,R_n$ be Skolem relations of possibly different arities,
and put $\Mm=(\D,+,R_1,\ldots,R_n)$. The following are equivalent.
\begin{enumerate}[(i)]
\item\label{it:dec} The theory of $\Mm$ is decidable.
\item\label{it:tam} The expansion $\Mm$ is tame.
\item\label{it:struct} There is a prime $p$ such that either all $R_i$
are definable in $\Bu_p$ or all $R_i$ are definable in $\Po_p$.
\end{enumerate}
Given Skolem formulas for the $R_i$, one can decide these conditions and,
when they hold, compute a common target and definitions of every $R_i$ in it.
If some $R_i$ is not Presburger and the conditions hold, the prime $p$ is
unique and belongs to every finite set over which that $R_i$ is Skolem.
\end{theorem}

For a single input $R$, testing the decidability of $(\D,+,R)$ thus
amounts to asking whether either target at some prime defines $R$.
For several inputs we must find a target common to the whole list,
as the two relations at $2$ illustrate.

The classification itself requires no estimates for primes in almost
all short intervals. We explain in \cref{sec:overview,rem:fallback}
where these estimates enter the stronger conclusion about definability
of multiplication.

\subparagraph*{The parameter-free case.}
When the formula names no primes, we can express the classification
in terms of finite automata. To make the connection, extend
$R\subseteq\D^d$ by false on tuples with a zero coordinate and consider
what remains to be decided once the residues modulo $m\ge2$ are known.
For each $\bar r\in\{0,\ldots,m-1\}^d$ we obtain a relation on the
quotients, as follows.
\[
 R_{m,\bar r}=\{\bar u\in\N^d:m\bar u+\bar r\in R\},\qquad
 s_R(m)=\bigl|\{R_{m,\bar r}:\bar r\in\{0,\ldots,m-1\}^d\}\bigr|.
\]
We call $R_{m,\bar r}$ a \emph{residue section}, so that $s_R(m)$ counts
the distinct sections as the residues vary. For $b\ge2$ we say that a
relation is \emph{$b$-automatic} if a finite automaton recognises it by
reading the base-$b$ digits of its arguments in parallel, least significant
first, allowing any number of leading zeros~\cite{BruyereHMV94}.

\begin{theorem}[Without constants]\label[theorem]{thm:paramfree}
Let $R\subseteq\D^d$ be definable in $(\D,\times)$ without parameters.
The following are equivalent.
\begin{enumerate}[(i)]
\item\label{it:pf-dec} The theory of $(\D,+,R)$ is decidable.
\item\label{it:pf-eq} $R$ is a Boolean combination of equations $x_i=1$ and $x_i=x_j$.
\item\label{it:pf-aut} $R$ is $b$-automatic for some $b\ge2$.
\item\label{it:pf-sec} The numbers $s_R(m)$ are bounded on some infinite set of moduli~$m$.
\end{enumerate}
If these conditions fail, $(\D,+,R)$ defines $p^\N$ for all but finitely many primes $p$, with a
separate definition allowed for each $p$. In arity one it then defines multiplication.
From the input formula one can decide the conditions and, if they hold,
compute a defining Boolean combination.
\end{theorem}

In the decidable case \cref{prop:sharp} gives the exact section counts
and a sharp bound on when they stabilise. In the undecidable case the
unary conclusion applies, for example, to the primes, the squares and
the numbers with exactly two distinct prime divisors, as well as to the
power-free numbers discussed in \cref{sec:related}.

For sets of prime powers we can dispense with the assumption of Skolem
definability altogether. Indeed, we may exclude any finite set of primes
$S\subseteq\Primes$ and allow any nonempty set of exponents $J\subseteq\D$,
giving the set
\[
 \cP_S(J)=\{q^j:q\in\Primes\setminus S,\ j\in J\}.
\]
\begin{theorem}[Prime powers]\label[theorem]{cor:primes}
For every such $S$ and $J$, the structure $(\D,+,\cP_S(J))$ defines multiplication. In particular
$(\N,+,\Primes)$ defines multiplication.
\end{theorem}

For the prime predicate, Bateman, Jockusch and Woods obtained this conclusion
under the linear case of Schinzel's hypothesis~\cite{BatemanJW93}, while
Nieuwveld proved undecidability unconditionally~\cite{Nieuwveld26}.
The key to our proof is to recover the graph of squaring, as we explain in
\cref{sec:overview}.

\subparagraph*{Detecting undecidability.}
For the expansions in \cref{thm:main}, the ability to define two power
predicates at distinct primes already characterises undecidability.
Why, then, include \condition{U} in the definition of tameness?
Ruling it out tells us how little a unary set can distinguish among
integers whose prime divisors lie outside the named set. At the named
primes we encounter a second way to define multiplication, this time
through a relation between exponents.

We say that $f\colon\N\to\N$ has \emph{unbounded excess} if $f(n)-n$ is
unbounded above. For a prime $p$ and a Presburger function $f$ write
\[
    \Gamma_p(f)=\{(p^n,p^{f(n)}):n\in\N\}.
\]
Consider the following condition on an expansion $\Mm$ of addition.
\begin{description}
\item[\hypertarget{condition-G}{(G)}] For some prime $p$, $\Mm$ defines
$V_p$ and $\Gamma_p(f)$ for a Presburger function $f$ of unbounded excess.
\end{description}

\begin{theorem}[Undecidability and multiplication]\label[theorem]{thm:undec}
For a finite list $R_1,\ldots,R_n$ of Skolem relations the theory of
$(\D,+,R_1,\ldots,R_n)$ is undecidable if and only if \condition{P} holds.
In any expansion of $(\D,+)$, each of \condition{U} and \condition{G}
is equivalent to definability of multiplication.
\end{theorem}

Since multiplication defines $p^\N$ for every fixed $p$, either
\condition{U} or \condition{G} implies \condition{P}. To see why the
converse fails, consider the powers of $2$ and of $3$. Adjoining both
predicates to addition gives an undecidable theory~\cite{HieronymiS22},
yet multiplication remains undefinable~\cite{Schulz25}.

\subparagraph*{Compatible families.}

To pass from a single list to a family, call a set $F$ of Skolem relations
of possibly different arities \emph{compatible} if, for every finite list
$R_1,\ldots,R_n$ of its members, the theory of $(\D,+,R_1,\ldots,R_n)$ is
decidable. We allow repetitions in the list, and when $F$ is infinite we
require no uniform algorithm for an infinite signature. Write $\K(\Mm)$
for the set of all Skolem relations definable in $\Mm$ and put
$\K_+=\K((\D,+))$.

\begin{theorem}[Two maximal families per prime]\label[theorem]{thm:families}
\leavevmode
\begin{enumerate}[(a)]
\item\label{it:lists} For any set $F$ of Skolem relations the following are equivalent.
\begin{enumerate}[(i)]
\item $F$ is compatible.
\item For every $R,T\in F$, including $R=T$, the theory of $(\D,+,R,T)$ is decidable.
\item For some prime $p$, either $F\subseteq\K(\Bu_p)$ or $F\subseteq\K(\Po_p)$.
\end{enumerate}
\item\label{it:maximal} The maximal compatible sets are exactly $\K(\Bu_p)$ and $\K(\Po_p)$ for the
primes $p$. These families are pairwise distinct.
\item\label{it:meet} We have $\K(\Bu_p)\cap\K(\Po_p)=\K(\Pw_p)$. For $p\ne q$, the intersection of
either family at $p$ with either family at $q$ is $\K_+$.
\end{enumerate}
Membership in each of $\K(\Bu_p),\K(\Po_p),\K(\Pw_p)$ is decidable from a Skolem formula and $p$. For a
finite list of formulas one can compute a prime and definitions of all entries in the same structure at
that prime, or return two entries, possibly equal, whose joint theory is undecidable.
\end{theorem}

\subsection{Intersections, automaticity and unary sets}\label{sec:consequences}

The parameter-free classification gives a second proof of Korec's
conjecture~\cite[p.~119]{Korec01}, alongside the one in~\cite{Companion}.
\begin{corollary}[Korec's conjecture]\label[corollary]{cor:korec}
A relation on $\D$ is definable without parameters both in $(\D,+)$ and in $(\D,\times)$ if and only if
it is a Boolean combination of equations $x_i=1$ and $x_i=x_j$.
\end{corollary}

\begin{proof}
Since every Presburger relation is automatic in every
base~\cite{BruyereHMV94}, the forward direction follows from the
implication \iref{it:pf-aut} to \iref{it:pf-eq} in \cref{thm:paramfree}.
The only result about primes needed for this implication is Dirichlet's
theorem. The converse follows at once, since each structure defines both
kinds of equations.
\end{proof}

The reduction in \cref{sec:prelim} extends the result to $\N$ once we
also allow the tests $x_i=0$.

The family formulation lets us say more about an arbitrary decidable
expansion of addition. Even if it contains other predicates, a single
prime suffices for all the Skolem relations it defines.

\begin{corollary}[Transfer]\label[corollary]{cor:transfer}
If $\Mm$ is a decidable expansion of $(\D,+)$, there is a prime $p$ such that $\K(\Mm)$ is
contained in $\K(\Bu_p)$ or in $\K(\Po_p)$. The parameter-free Skolem relations definable in $\Mm$ are
exactly the Boolean combinations of $x_i=1$ and $x_i=x_j$.
\end{corollary}

\subparagraph*{Automaticity and the choice of moduli.}
A multiplicative formula gives us no preferred base in which to try
to recognise a relation by an automaton. The next result determines
all possible bases and, more generally, the sets of moduli on which
the section counts stay bounded. We write $u_p(m)=m/p^{\nu_p(m)}$
for the \emph{$p$-free part} of $m$.

\begin{corollary}[Local criterion]\label[corollary]{cor:local}
For every Skolem relation $R$ the following are equivalent.
\begin{enumerate}[(i)]
\item The numbers $s_R(m)$ are bounded on some infinite set of moduli~$m$.
\item $R$ is $b$-automatic for some $b\ge2$.
\item $R$ is definable in $\Bu_p$ for some prime~$p$.
\end{enumerate}
One can decide these conditions from a Skolem definition. If they fail, then
$s_R(m)\to\infty$ as $m\to\infty$.

Suppose that they hold and $R$ is not Presburger. Let $p$ be the unique prime in
\textup{(iii)}. For every infinite set $\mathcal I$ of moduli,
\[
 \sup_{m\in\mathcal I}s_R(m)<\infty
 \quad\Longleftrightarrow\quad
 \sup_{m\in\mathcal I}u_p(m)<\infty.
\]
The bases in which $R$ is automatic are exactly the powers $p^j$ with $j\ge1$.
\end{corollary}

For example, suppose $R$ is automatic and non-Presburger and its prime
is $2$. The moduli $3\cdot 2^a$ and $6^a$ are both even for every
positive integer $a$, but their odd parts behave quite differently.
In the first sequence the odd part is constant, so the section counts
stay bounded, whereas in the second it grows without bound and the
counts are unbounded. For a Presburger relation, closure under definitions
from addition alone gives a uniform bound over all moduli
(\cref{lem:sections}).

\subparagraph*{What unary sets determine.}
Bell, Block Gorman and Schulz~\cite[Question~5.4]{BellBGS26} ask whether a
$b$-automatic relation of higher arity is definable from addition and $b^\N$
whenever its expansion of addition defines exactly the same unary sets as
addition with $b^\N$. For Skolem relations we can answer this question
under the weaker hypothesis of containment of the unary sets, without
assuming automaticity.

\begin{theorem}[Unary containment]\label[theorem]{thm:containment}
Let $b\ge2$ and let $\Mm$ be an expansion of $(\D,+)$. If every unary set
definable in $\Mm$ is definable in $\Pw_b$, then
\[
                    \K(\Mm)\subseteq\K(\Pw_b).
\]
In other words, every Skolem relation definable in $\Mm$, of whatever arity,
is already definable in $\Pw_b$. The same assertion holds over $\N$.
\end{theorem}

In particular, when $\Mm$ expands $\Pw_b$, the two classes of Skolem
relations coincide, regardless of what other predicates $\Mm$ contains.

\begin{table}
\caption{Examples for a fixed prime $p$. Each target denotes its family
of Skolem relations, and the last column indicates whether the relation
is automatic in some base.}\label{tab:examples}
\centering
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.235\linewidth}lc@{}}
\toprule
& Relation & Definable data & Targets & Automatic\\
\midrule
1 & $x=y$ or $x=1$ & Equality & All & Yes\\
2 & $x\in p^\N$ & Powers of $p$ & $\Bu_p$, $\Po_p$ & Yes\\
3 & $\nu_p(x)$ is even & $V_p$ & $\Bu_p$ & Yes\\
4 & $M_p(x,y,z)$ & Sum of indices & $\Po_p$ & No\\
5 & $x=2^i3^j$ for some $i,j\in\N$ & $2^\N$ and $3^\N$ & None & No\\
6 & $x,y$ have the same prime divisors & Squarefree numbers & None & No\\
7 & $\nu_2(y)=2\nu_2(x)$ & $V_2$ and $2^n\mapsto 2^{2n}$ & None & No\\
\bottomrule
\end{tabularx}
\end{table}

\subparagraph*{Examples.}
Rows 3 and 4 of \cref{tab:examples} show why we need both targets.
The parity of $\nu_p(x)$ can be tested in $\Bu_p$ because
$p^n\equiv1\pmod{p+1}$ precisely for even $n$. Conversely, since this
test distinguishes consecutive valuation levels, we can use it to
recover $V_p$ by \cref{lem:valuation}. To see what prevents automaticity
in row 4, identify the first two arguments of $M_p$. The resulting
graph of $p^n\mapsto p^{2n}$ has section counts tending to infinity
by \cref{lem:sections}\iref{it:sec-map}.

The last three rows illustrate different ways of obtaining an
undecidable theory. In row 5 we can recover both power predicates,
since the odd elements form $3^\N$ and the elements not divisible
by $3$ form $2^\N$. In row 6 the least element of each class is the
product of its distinct prime divisors, so taking these least elements
gives precisely the squarefree numbers. In row 7 two first arguments
have the same partners exactly when their $2$-adic valuations agree.
We can therefore take the least first argument in the class
of $x$ to recover $V_2(x)$ and then restrict the relation to powers of $2$ to obtain
the map in the table. Thus rows 5, 6 and 7 illustrate
\condition{P}, \condition{U} and \condition{G}, respectively, where
we remove $1$ from the squarefree numbers to witness \condition{U}.

\subsection{How the proof works}\label{sec:overview}

\subparagraph*{From decidability to a common prime.}
A decidable expansion must be tame, since \condition{U} gives
multiplication and \condition{P} already gives an undecidable theory
with the two power predicates alone. To see what tameness tells us
about a Skolem formula over $S$, factor each argument into its powers
at the primes of $S$ and its \emph{outside part}, the largest divisor
coprime to $m_S$. The crucial step is to show that the only information
the formula can use about the outside parts is which of them are equal
to one another or to $1$ (\cref{thm:equality,cor:pattern}).

We can now separate the contributions of the different equality patterns.
Consider a group of equal outside parts whose common value can vary.
Wherever the contribution is nonzero, the differences between the
exponents of a named prime in this group must stay bounded, since an
unbounded difference would give \condition{G}. We can therefore treat
the finitely many possibilities by keeping equations between fixed
multiples, such as $2x=y$.

What remains depends on the kind of coordinate. For a coordinate
supported on $S$, any prime whose exponent is unbounded yields its
power predicate. For a coordinate with unconstrained outside part,
either all sufficiently high exponents at $p$ are interchangeable or
we can recover $V_p$ and hence also $p^\N$. Tameness allows at most
one such prime $p$ with a definable power predicate across the entire
list. If no prime arises, addition alone suffices. Otherwise we obtain
definitions of the whole list in $\Bu_p$ when the expansion defines
$V_p$, and in $\Po_p$ when it does not
(\cref{prop:tame,prop:common,prop:algorithm}).

\subparagraph*{Why two runs of primes yield squaring.}
The main difficulty in the unary argument is to recover ordinary
multiplication from a sparse set. Consider $\cP_S(J)$ with $1\in J$,
and call an increasing list of consecutive elements of this set a
\emph{run}. We find two runs $a_0<\dots<a_k$ and $b_0<\dots<b_k$
whose displacements from their respective starting points differ by
$d_i=(a_i-a_0)-(b_i-b_0)=iw$ for a common step $w$.

It is tempting to read off the index by division, but the step $w$
varies from one construction to the next and addition does not allow
us to divide by a variable $w$. To recover $i$, we choose a base
point $c$ and a bound $A$ so that the unique $h$ in $[0,A]$ with
$c+d_i+h\in\cP_S(J)$ is $h_i=i(i+1)$. We can check these labels
using addition alone, since the first two values and the constant
second difference determine the entire sequence. The equation
$h_i-h_{i-1}=2n$ then picks out $i=n$, giving $n^2=h_i-n$
independently of $w$.

When $\min J\ge2$, the proof of multiplication uses prime grids in
short intervals. For the classification alone we can avoid these
estimates by combining an upper-bound sieve with a counter-machine
argument (\cref{rem:fallback}). \Cref{tab:inputs} records which
conclusions require the stronger estimates.

\begin{table}
\caption{Inputs to the proofs beyond Dirichlet's theorem and elementary
facts about Presburger arithmetic and finite automata.}\label{tab:inputs}
\centering
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.44\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Conclusion & Further inputs\\
\midrule
\Cref{thm:paramfree}\iref{it:pf-eq}--\iref{it:pf-sec},
\cref{prop:sharp}, \cref{cor:korec,cor:local}, \cref{thm:containment},
\cref{thm:families}\iref{it:meet}, the membership tests and
\cref{prop:full,prop:localtame}
& No further prime estimates or decision procedures for proper expansions of addition\\
\Cref{prop:primes} ($1\in J$)
& Prime number theorem and upper-bound sieve for \cref{lem:spacing},
linear equations in primes for \cref{lem:labels}\\
\Cref{prop:primepowers} ($\min J\ge2$)
& Short-interval uniformity, pseudorandom majorant and generalised
von Neumann estimate~\cite{MatomakiRSTT24}\\
\Cref{thm:unary,cor:primes}, the cofinite and unary conclusions of
\cref{thm:paramfree}, and \cref{thm:undec}
& The preceding two rows and, for the undecidability criterion,
the classification\\
Decidability implies tameness
& The unary theorem, with the alternative in \cref{rem:fallback}
available, and two-power undecidability~\cite{HieronymiS22}\\
Tameness implies decidability for a finite list of Skolem relations
& The decision procedures for $\Bu_p$ and $\Po_p$~\cite{Buchi60,BruyereHMV94,Semenov84}\\
\bottomrule
\end{tabularx}
\end{table}

\subparagraph*{Scope of the classification.}
The assumption that the inputs are Skolem matters here. Tameness
puts all the Skolem relations definable in an expansion in a common
decidable target, but it imposes no such requirement on the other
predicates. For example, if $X\subseteq\N$ is noncomputable, then
adjoining $\{p^n:n\in X\}$ to addition gives a tame expansion by
\cref{prop:powertame}. Its theory is nevertheless undecidable, since
a decision procedure would decide $X$ by testing the individual
numerals $p^n$.

\subsection{Related work}\label{sec:related}

\subparagraph*{Automatic expansions.}
Our two decidable settings come from Büchi arithmetic~\cite{Buchi60,BruyereHMV94}
and addition with an exponential function~\cite{Semenov84}. A related
dichotomy arises in the work of Bell, Block Gorman and Schulz~\cite{BellBGS26}.
They consider a unary $b$-automatic set that is not ultimately periodic,
meaning that no positive shift preserves membership above a threshold.
Over addition, such a set either defines all $b$-automatic sets or gives
the same definable sets as the powers of $b$.

For expansions of $(\N,+,b^\N)$ that define no new unary sets,
Schulz~\cite{SchulzSublinear26} proves that there are no new definable
relations whose number of points in $[0,n]^d$ is $o(n)$.
In \cref{thm:containment} we restrict the relations by their origin
instead of their growth. The theorem applies to Skolem relations of
arbitrary growth, even when the expansion is only assumed to define
a subset of the unary sets of $\Pw_b$.

\subparagraph*{Two bases.}
For an integer base $b\ge2$, write $V_b(x)$ for the greatest power of $b$
dividing $x>0$. Two bases are multiplicatively independent if no positive
power of one equals a positive power of the other. For independent bases,
Villemaire~\cite{Villemaire92} obtained multiplication from the two
valuation functions, and Bès~\cite{Bes97} showed that the powers of
the second base suffice in place of its valuation. Thus, for distinct
primes $p,q$, addition with $V_p$ and $q^\N$ already defines multiplication.
With only the two power predicates, the theory remains undecidable by a
result of Hieronymi and Schulz~\cite{HieronymiS22}, although multiplication
is then undefinable by a result of Schulz~\cite{Schulz25}.

The domain matters in these statements. They concern the natural numbers
or, equivalently for full first-order logic, the ordered integers.
Over the additive group of integers \emph{without order}, Hieronymi,
Reitmeir and Wang~\cite{HRW26} obtained decidability for two power
predicates, whereas on $\D$ addition already defines order
(\cref{sec:prelim}).

\subparagraph*{Primes and power-free numbers.}
For the prime predicate, the conditional definability result of Bateman,
Jockusch and Woods~\cite{BatemanJW93} leaves open what can be proved
unconditionally. Nieuwveld~\cite{Nieuwveld26} established undecidability
for the predicate and defined multiplication using the function that
enumerates the primes. His argument combines the counter-machine framework
of Karimov, Nieuwveld and Ouaknine~\cite{KarimovNO26} with a discrete
variant of a theorem of Hildebrand and Maier on prime gaps~\cite{HildebrandM88}.
In \cref{cor:primes} we obtain multiplication from the predicate itself.
For this case we use upper-bound sieves~\cite{HalberstamR74,Gallagher76}
and linear equations in primes~\cite{GreenT10,GreenT12,GreenTZ12}.
The extension to sets of higher prime powers also draws on estimates
for almost all short intervals~\cite{MatomakiRSTT24}.

For $r\ge2$, an integer is \emph{$r$-power-free} if no $r$-th power
greater than $1$ divides it. Bhardwaj and Tran~\cite{BhardwajT17} used
consecutive squarefree numbers to define multiplication in the presence
of addition and order. Karimov, Nieuwveld and
Ouaknine~\cite[Section~8.3, Theorem~43 and Lemma~45]{KarimovNO26}
prove undecidability for every fixed $r\ge2$ when the predicate
picks out the $r$-power-free numbers. Their gap lemma allows them to prescribe arbitrary odd gaps
within successive pairs in a run, with parity distinguishing the two
members of each pair.

To recover the squarefree result, they prescribe the gaps $4i^2+1$
for $i=1,\ldots,N$. Once the fixed offset and scale have been removed,
the first two squares and the constant second difference determine the
whole list of squares. Since the gap lemma holds for every $r\ge2$,
the same argument works throughout that range. Our unary theorem
applies more generally to every parameter-free Skolem set that takes
both truth values on the integers greater than $1$. For background on
arithmetical definability we refer to Bès~\cite{Bes01}.

\subparagraph*{Quantifier fragments.}
Our classification concerns full first-order theories. When we restrict
the quantifiers, the choice of language becomes important because
substituting a definition for a predicate may introduce new quantifier
alternations. In particular, a reduction that preserves the truth of
every sentence may take an existential sentence outside the existential
fragment. In the next two paragraphs we take as our starting point
the ordered integers with $0,1,+$ and specify the additional predicates
or functions in each result.

For distinct primes $p,q$, the existential fragment with $p^\N$ and
$q^\N$ is decidable~\cite{KarimovLNOW25}, whereas the $\exists\forall$
fragment is already undecidable~\cite{Reid26}. Both results hold more
generally for multiplicatively independent integer bases. Since Reid's
reduction quantifies over powers, both the witnesses and the universally
tested values are positive. For valuation functions, Nieuwveld~\cite{NieuwveldBuchi26}
proves existential decidability for two coprime bases. By restricting the
variables to positive integers, we thus obtain decidable existential
theories on the positive domain both with $V_2,V_3$ and with $2^\N,3^\N$,
even though the corresponding full theories are undecidable.

A different approach is to restrict the number of variables. Bacik
et al.~\cite[Theorems~6 and~16]{BNOVVW26} give one-variable decision
procedures for a language with a predicate $\{n^k:n\in\Z\}$ for each
fixed exponent $k\ge2$ and, in a separate result, for images of
integer-valued polynomials of degree at most three. Their existential
undecidability result for squares~\cite[Theorem~27]{BNOVVW26} uses
Xiao's announced proof of Büchi's conjecture~\cite{Xiao24}. In the
language with both the prime and square predicates, Pasten had already
proved existential undecidability over the integers~\cite[Chapter~8]{Pasten14}.
Jones~\cite[Theorem~C]{Jones26} gives another proof and also treats
the natural numbers. Neither result for the two predicates settles the
corresponding question for the prime predicate alone.

\subparagraph*{Organisation.}
After the preliminaries in \cref{sec:prelim}, we treat unary sets in
\cref{sec:unary}. We use the unary result in \cref{sec:equality} to
show that equality tests capture all dependence on the outside parts.
This leaves the exponents at the named primes, which we analyse in
\cref{sec:named}. In \cref{sec:proofs} we bring the two arguments
together, first to find a common target for a list of relations and
then to derive the classifications and the algorithms. The appendices contain
the number-theoretic arguments and the alternative reduction by
counter machines, followed by the proofs about digit positions and
relations on powers. The final appendix describes the Lean formalisation
and identifies which results depend on external hypotheses.

\section{Preliminaries}\label{sec:prelim}

Over $\D$ we can express $x<y$ by requiring $x+z=y$ for some $z\in\D$.
Repeated addition likewise gives the maps $x\mapsto cx$ for fixed $c\in\D$
and hence divisibility by fixed positive integers and congruences modulo
fixed integers.

For a positive integer $x$, its \emph{support} $\supp(x)$ is the set of
its prime divisors, and the support of a tuple is the union of the
supports of its coordinates. We say that $x\in\D$ is \emph{$S$-smooth}
if $\supp(x)\subseteq S$. We write its outside part as
$u_S(x)=x/\prod_{p\in S}p^{\nu_p(x)}$, so that $u_{\{p\}}(x)=u_p(x)$.
In particular, the outside part of a smooth integer is $1$, even though
$\D_S$ excludes $1$.

\subparagraph*{Natural numbers.}
In additive formulas it will be convenient to use $0$ and to let
variables range over $\N$. We can always split the range of such a
variable into a zero case and a positive case, just as we can handle
signed differences and fixed rational linear expressions by rearranging
inequalities and clearing denominators. In the other direction, both
$0$ and $\D$ are definable in $(\N,+)$.

To see how this convention applies to a relation $R$ on $\N^d$, write
$R_I$ for the restriction to tuples whose coordinates in $I$ are zero
and whose remaining coordinates are positive, omitting the zero coordinates.
Since multiplication by $0$ always gives zero, the same case distinction
applied to a multiplicative formula gives Skolem formulas on $\D$ for
all the $R_I$. In an additive formula, once we know which arguments of $R$
vanish, we can replace the corresponding atom by one involving the
appropriate $R_I$. Conversely, each $R_I$ is obtained by substitution.
These effective translations reduce the classification over $\N$ to the
finite-list statement over $\D$. To recover multiplication itself, we
need only extend the positive graph by the cases with a zero factor.

\subsection{Skolem normal form}

Prime factorisation identifies multiplication with the weak direct
power $(\D,\times)\cong(\N,+)^{(\omega)}$. We use the
Feferman--Vaught--Mostowski normal form for this power with
constants~\cite{FefermanV59,Mostowski52}, as also discussed
in~\cite[Appendix~A]{Stonestrom21}.

\begin{lemma}[Normal form]\label[lemma]{lem:normal}
Let $R\subseteq\D^d$ be a Skolem relation over $S$.
One can compute a number $T\ge1$, a partition of $\N^d\setminus\{0\}$ into finitely many Presburger
sets, called \emph{cells}, and a Boolean combination of the following conditions that defines~$R$.
\begin{enumerate}[(1)]
\item\label{it:namedtest} $(\nu_p(x_1),\dots,\nu_p(x_d))\in Q$ for a prime $p\in S$ and a Presburger set $Q\subseteq\N^d$.
\item\label{it:outsidetest} At least $j$ primes $q\notin S$ have their vector $(\nu_q(x_1),\dots,\nu_q(x_d))$ in the cell $c$,
for some cell~$c$ and some $j\le T$.
\end{enumerate}
Conversely, each such condition is a Skolem relation over~$S$.
\end{lemma}

\begin{proof}
Under prime factorisation a tuple becomes a finitely supported family
of exponent columns, one for each prime, and products become sums within
each column. We can therefore express an atomic equation by imposing
the local equality in every named column and requiring that no outside
column violate it. To take Boolean combinations we pass to a common
refinement of the finite partitions and a common threshold.

The point to check is how the counts behave when we eliminate an
existential variable. Fix an accepting case by specifying the truth
values of the local tests at the named primes and a truncated count for
each nonzero cell of the extended tuple. At a named prime we simply
apply Presburger projection. Outside the named set, call the vector of
exponents of the unquantified variables the \emph{old column}. For
each nonzero old column we record which extended cells we can reach
by choosing the new exponent. This gives finitely many types, each
described by a Presburger condition. At a zero column we can leave
the exponent zero without affecting any count, or use fresh primes
to supply any reachable nonzero cell as often as needed.

A count below $T$ prescribes an exact number of columns, whereas a
count of $T$ gives only a lower bound. If there are $b$ extended cells,
we claim that it suffices to retain at most $\max(1,bT)$ columns of
each old type. Indeed, from a successful assignment we keep every
contribution to an exact count and $T$ witnesses for each saturated
cell, filling out the retained list for each type arbitrarily.
Conversely, suppose the assignment succeeds on the retained columns.
A type represented at least $bT$ times must send some column to a
saturated cell, since the cells with exact counts take at most
$b(T-1)$ columns altogether. We can send every omitted column of that
type to the same cell without changing the truncated counts. As only
finitely many fresh primes need a nonzero exponent, this finite test
also reconstructs a positive integer witness. Presburger elimination
computes all the required refinements.

For the converse, represent the exponent $n$ at a prime $q$ by $q^n$,
allowing $q$ itself to be a variable. Divisibility orders these powers,
multiplication adds their exponents, and we can define the greatest
power dividing any given argument. This lets us express the local
tests and, by asking for distinct prime witnesses, every outside threshold.
\end{proof}

\subsection{Power predicates and periods}

The ultimate periodicity of unary Presburger sets allows us to recover
all powers of a prime even when we initially have access only to certain
exponents.

\begin{lemma}[Power sets]\label[lemma]{lem:powers}
Let $\Mm$ be an expansion of $(\D,+)$ and $p$ a prime.
\begin{enumerate}[(a)]
\item If $\Mm$ defines $V_p$, then it defines~$p^{\N}$.
\item If $\Mm$ defines $\{c\,p^n:n\in J\}$ for some $c\in\D$ and an infinite ultimately periodic set
$J\subseteq\N$, then it defines~$p^{\N}$.
\item If $\Mm$ defines $p^{\N}$ and $q^{\N}$ for primes $p\ne q$, then its theory is
undecidable~\cite{HieronymiS22}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We recover the powers of $p$ as the fixed points of~$V_p$.

(b) Dividing by the fixed constant $c$ gives $\{p^n:n\in J\}$. Since
the set of allowed exponents is infinite and ultimately periodic, there is
a bound $B$ such that every $n\in\N$ has some $n+j\in J$ with
$0\le j\le B$. It follows that $x\in p^{\N}$ precisely when
$p^jx\in\{p^n:n\in J\}$ for some $j\le B$, a finite disjunction in
which each $p^j$ is a fixed multiplier.

(c) Hieronymi and Schulz proved the undecidability of
$(\N,+,p^{\N},q^{\N})$ for multiplicatively independent $p,q$.
Their theory reduces to that of $\Mm$ by the case distinction above,
since $\N$ is obtained from $\D$ by adjoining a single element.
\end{proof}

Let $A_{\bar t}$ be a family of subsets of $\D$ given by a formula
$A(x,\bar t)$ in an expansion of $(\D,+)$. We call $h\ge1$ an
\emph{eventual period} of $A_{\bar t}$ if
$A_{\bar t}(x)\leftrightarrow A_{\bar t}(x+h)$ for all sufficiently
large~$x$. This condition is definable in $(\bar t,h)$. Since the
positive difference of two distinct eventual periods is again an
eventual period, whenever such periods exist they are precisely the
positive multiples of the least one.

\begin{lemma}[Splitting periods]\label[lemma]{lem:periods}
Suppose that the least eventual periods of the sets $A_{\bar t}$ include infinitely many pairwise
coprime numbers greater than~$1$.
Then the expansion defines multiplication.
\end{lemma}

\begin{proof}
We use the periods to encode arbitrary finite sets. Write $m(\bar t)$
for the least eventual period of $A_{\bar t}$ when it exists, and for
$n\ge1$ and $a,b\in\D$ put
\[
C(i;n,a,b)\iff 1\le i\le n\ \land\ \exists\bar t\,\big(m(\bar t)>n\ \land\ b\text{ and }a+i\text{ are eventual periods of }A_{\bar t}\big).
\]
We claim that every subset $I$ of $[1,n]$ has the form
$\{i:C(i;n,a,b)\}$ for suitable $a,b$. If $I=\varnothing$, taking
$b=1$ rules out every witness. Otherwise, for each $j\in I$ choose a
different least period $m_j$ from the given pairwise coprime set,
avoiding periods with a prime divisor $\le n$. This excludes only
finitely many choices, since each small prime divides at most one
member of the set. With $b=\prod_{j\in I}m_j$, the Chinese remainder
theorem gives $a\ge1$ satisfying $a\equiv-j\pmod{m_j}$ for all
$j\in I$. Both required numbers are then multiples of the chosen
period, so every $j\in I$ satisfies $C$.

To check that the code introduces no extra elements, suppose $i$
satisfies $C$ with witness $\bar t$, and choose a prime divisor $q$
of $m(\bar t)>1$. Since $q$ divides both $b$ and $a+i$, it divides
some $m_j$ and hence also $i-j$. Our choice of $m_j$ excluded every
prime divisor $\le n$, so $q>n$ forces $i=j$.

We can now express $x\mid y$ by asking for a coded subset of $[1,y]$
that contains $x$ and $y$ and in which each element $z<y$ has $z+x$
as its immediate successor. Since there is no element of the set between
$z$ and $z+x$, following these successors from the given starting point
produces an arithmetic progression ending at the largest element.
Conversely, when divisibility holds we can take the positive multiples
of the divisor up to and including the dividend. Divisibility gives the least common multiple, from
which we obtain squaring via $x^2+x=\operatorname{lcm}(x,x+1)$ and then
multiplication via $2xy=(x+y)^2-x^2-y^2$.
\end{proof}

For the family $\{x:\gcd(x,t)=1\}$, the least periods are the products
of the distinct prime divisors of~$t$. Taking prime parameters thus
recovers the classical fact that coprimality, together with addition,
defines multiplication~\cite{Robinson49,Bes01}.

\subsection{Reading a valuation}

For $C\ge1$ put $X_C=\{x\in\D:x>1,\ \gcd(x,C)=1\}$. We will recover
$V_p$ from a test that distinguishes certain neighbouring valuation
levels. A typical instance is a unary test $g(\nu_p(x))$ on $X_C$,
where $g\colon\N\to\{0,1\}$ is ultimately periodic but not eventually
constant. In the notation of the next lemma, $H$ then consists of the
$h\in X_C$ for which $g(\nu_p(h))\ne g(\nu_p(h)+1)$, and $x\sim y$
means that $g(\nu_p(x))$ and $g(\nu_p(y))$ agree.

\begin{lemma}[Reading a valuation]\label[lemma]{lem:valuation}
Let $\Mm$ be an expansion of $(\D,+)$, $p$ a prime, and $C\ge1$ with $p\nmid C$.
Suppose that $\Mm$ defines a set $H\subseteq X_C$ and a binary relation $\sim$ on $X_C$ with the following
properties for $x,y\in X_C$.
\begin{enumerate}[(1)]
\item The set $\Lambda=\{\nu_p(h):h\in H\}$ is infinite, and its gaps, including $\min\Lambda$, are bounded.
\item $x\sim y$ holds whenever $\nu_p(x)=\nu_p(y)$.
\item If $h\in H$, $\nu_p(x)=\nu_p(h)$ and $\nu_p(y)=\nu_p(h)+1$, then $x\not\sim y$.
\end{enumerate}
Then $\Mm$ defines~$V_p$.
\end{lemma}

\begin{proof}
Fix $h\in H$ with $k=\nu_p(h)$. For each $x\in\D$ consider the $p^2$
numbers $s_j=h+Cx+Cjh$ with $0\le j<p^2$. They all belong to $X_C$
because $s_j\equiv h\pmod C$. Let $\mathit{Test}(h,x)$ assert that
$s_j\not\sim s_{j'}$ for some $j,j'$.

If $\nu_p(x)<k$, then $\nu_p(s_j)=\nu_p(x)$ for every $j$, so the
test fails by~(2). If $\nu_p(x)\ge k$, however, the quotients $s_j/p^k$
run through all residues modulo $p^2$, since the common difference
$Ch/p^k$ is invertible modulo~$p$. In particular, we have $\nu_p(s_j)=k$
for some $j$ and $\nu_p(s_{j'})=k+1$ for some $j'$, so the test
succeeds by~(3). Thus $\mathit{Test}(h,x)$ expresses $p^k\mid x$,
and the least $x$ satisfying $\mathit{Test}(h,x)$ is $p^k$.

To reach the intervening valuation levels, let $B$ bound the gaps
of $\Lambda$, including $\min\Lambda$. We claim that $V_p(x)$ is the
largest $y$ for which there exist $h\in H$ and $j\le B$ satisfying
two requirements. The number $p^jy$ must be the least $z$ with
$\mathit{Test}(h,z)$, and $\mathit{Test}(h,p^jx)$ must hold.
Together these requirements make every candidate $y$ a power $p^{k-j}$
with $k-j\le\nu_p(x)$. Conversely, we can choose $k\in\Lambda$ with
$\nu_p(x)\le k\le\nu_p(x)+B$, and taking $j=k-\nu_p(x)$ then gives
$y=V_p(x)$.
\end{proof}

\subsection{Squaring}

\begin{lemma}[Initial segments]\label[lemma]{lem:segments}
Let $\Mm$ be an expansion of $(\D,+)$ and let $G(\bar\lambda,n,y)$ be a formula of its language.
Suppose that for every $M\ge1$ there are $\bar\lambda$ such that for all $n\le M$ and all $y$, the
formula $G(\bar\lambda,n,y)$ holds if and only if $y=n^2$.
Then $\Mm$ defines multiplication.
\end{lemma}

\begin{proof}
Although the parameters may depend on the length of the initial
segment, we can check the required recurrence using addition alone.
Let $\Psi(\bar\lambda,M)$ say that for every $n\le M$ there is exactly
one $y$ with $G(\bar\lambda,n,y)$, that $G(\bar\lambda,1,1)$ holds,
and that $G(\bar\lambda,n,y)$ and $G(\bar\lambda,n+1,y')$ imply
$y'=y+2n+1$ whenever $n<M$.

If $\Psi(\bar\lambda,M)$ holds, induction shows that the unique $y$
with $G(\bar\lambda,n,y)$ is $n^2$ for every $n\le M$. Consequently
$y=n^2$ if and only if $G(\bar\lambda,n,y)$ holds for some $\bar\lambda$
and some $M\ge n$ satisfying $\Psi(\bar\lambda,M)$, since the hypothesis
guarantees the existence of such $\bar\lambda$ and $M$. This gives
multiplication as well, because $z=xy$ is equivalent to
$2z+x^2+y^2=(x+y)^2$.
\end{proof}

\subsection{Residue sections}

In counting residue sections we must allow the quotients to range over
$\N$, even when the original relation is on $\D$.

\begin{lemma}[Sections]\label[lemma]{lem:sections}
\leavevmode
\begin{enumerate}[(a)]
\item\label{it:sec-def} Let $\mathcal I$ be an infinite set of moduli on which $s_{R_1},\dots,s_{R_n}$
are bounded. Then $s_F$ is bounded on $\mathcal I$ for every relation $F$ that is definable in
$(\D,+,R_1,\dots,R_n)$.
\item\label{it:sec-mult} The graph of multiplication has at least $m-1$ sections at every modulus~$m$.
\item\label{it:sec-powers} For a prime $p$ put $u=u_p(m)$ and let $\operatorname{ord}_u(p)$ be the
multiplicative order of $p$ modulo $u$, with $\operatorname{ord}_1(p)=1$.
Then
\begin{equation}\label{eq:powerbound}
 s_{p^\N}(m)\ge\operatorname{ord}_u(p),\qquad
 s_{p^\N}(m)\le K\ \Longrightarrow\ u<p^K.
\end{equation}
Consequently for primes $p\ne q$ the functions $s_{p^\N}$ and $s_{q^\N}$
cannot both be bounded on an infinite set of moduli.
\item\label{it:sec-map} Let $p$ be a prime and suppose $f\colon\N\to\N$ satisfies
$f(b+an)=d+cn$ for all $n\ge0$, for some $a,b,c,d\in\N$ with $0<a<c$. Then the graph of $p^n\mapsto p^{f(n)}$ has $s(m)\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
\iref{it:sec-def}
We argue by induction on formulas built from the atoms $x+y=z$, $x=y$
and $R_i(\bar x)$, allowing repeated variables. Throughout the induction
we enforce positivity of the free variables. For this purpose the only
information we need about their residues is which of them vanish.

Before imposing positivity, the section of $x+y=z$ at $(r_1,r_2,r_3)$
depends only on whether $r_1+r_2-r_3$ is $0$, $m$ or neither, while
the section of $x=y$ depends only on whether $r_1=r_2$. Repeating,
permuting or adding variables amounts to restricting a section to a
diagonal, permuting its coordinates or taking its product with a
factor~$\N$.

For a conjunction we intersect the corresponding sections, whereas
for a negation we take the complement relative to the allowed positive
inputs, which again requires only knowing which residues are~$0$.
Finally, a section of $\exists y\,F(\bar x,y)$ at $\bar r$ is the union
of the projections of the sections of $F$ at $(\bar r,r)$ for
$0\le r<m$. Since only the set of sections entering this union matters,
we obtain $s_{\exists yF}(m)\le2^{s_F(m)}$.

\iref{it:sec-mult}
For each $1\le r<m$, the triple $(0,1,r)$ distinguishes the section
of $x_1x_2=x_3$ at $(r,0,0)$ from all the others in this family.
Indeed, the equality $r\cdot m=m\cdot r$ puts it in this section,
but it belongs to no section at $(r',0,0)$ with $r'\ne r$.

\iref{it:sec-powers}
Write $m=p^au$ with $p\nmid u$. For $k\ge a$ the residues of $p^k$
modulo $m$ recur with exact period $\operatorname{ord}_u(p)$, so for
each residue $r$ in this cycle the section of $p^{\N}$ at $r$ is
infinite. If two of these sections coincided, they would share
arbitrarily large quotients. This would give distinct powers of $p$
differing by less than $m$, which is impossible once both exceed $pm$. We thus obtain
at least $\operatorname{ord}_u(p)$ sections, and the second bound
in \eqref{eq:powerbound} follows because $u$ divides
$p^{\operatorname{ord}_u(p)}-1$.

If in addition $s_{q^{\N}}(m)\le K$ for a different prime $q$, the
part of $m$ prime to $q$ is less than $q^K$. Hence $p^a<q^K$ and
$m<p^Kq^K$, leaving only finitely many possible moduli.

\iref{it:sec-map}
Choose $n\ge0$ so that $p^{b+an}<m$ and $p^{d+cn}\ge2m$. The section
at $(p^{b+an},p^{d+cn}\bmod m)$ contains
$(0,\lfloor p^{d+cn}/m\rfloor)$, which is its only element with first
entry~$0$ because the relation is the graph of a function. These
quotients distinguish the sections for different $n$, since the
numbers $p^{d+cn}\ge2m$ differ by at least a factor of~$2$. The number
of eligible $n$ is at least $(1/a-1/c)\log_pm-O(1)$, which tends to
infinity.
\end{proof}

\section{Unary Skolem sets}\label{sec:unary}

To show that \condition{U} suffices to define multiplication, we first
restrict the given set to multiples of a suitably chosen constant. This
leaves two possibilities for the remaining factor. Either membership
depends only on which positive exponents occur in its prime factorisation,
or it amounts to being a prime power with exponent in a specified set.

In the first case we sometimes need to prescribe a pattern of consecutive
elements. The sieve below, proved in \cref{app:sieve}, lets us do this
by imposing congruences at finitely many primes while excluding square
divisors at all other primes.

\begin{lemma}[Sieve]\label[lemma]{lem:sieve}
Let $W\subseteq\N$ be finite, let $Q$ be a finite set of primes, and for every $q\in Q$ let a residue
class modulo a power of $q$ be given.
Suppose that for every prime $p\notin Q$ the numbers $-w$, $w\in W$, do not cover all residues modulo~$p^2$.
Then the numbers $t\in\N$ that lie in the given classes and satisfy $p^2\nmid t+w$ for all primes
$p\notin Q$ and all $w\in W$ have positive lower density.
\end{lemma}

For instance, to impose $\nu_q(t+w)=h$ at a particular offset $w$, we
may require $t\equiv q^h-w\pmod{q^{h+1}}$.

To describe the first possibility alongside the prime-power sets, we
write, for a finite set $T$ of primes and a nonempty $E\subseteq\D$,
\[
 \EP_T(E)=\{x\in\D_T:\nu_q(x)\in E\text{ for every }q\in\supp(x)\}.
\]

\begin{theorem}[Unary sets]\label[theorem]{thm:unary}
Let $A\subseteq\D_S$ be a Skolem relation over $S$ that is neither empty nor all of~$\D_S$.
Then $(\D,+,A)$ defines multiplication.
\end{theorem}

\begin{proof}
We seek a fixed multiplier that reduces membership to a test in
$\EP_T(E)$ or in a set $\cP_T(J)$ of prime powers. To find it,
apply \cref{lem:normal} to $A$ and observe that on $\D_S$ all named
exponents vanish. The remaining tests have the form $h_r(x)\ge t_r$,
where
\[
 h_r(x)=\bigl|\{p\in\supp(x):\nu_p(x)\in C_r\}\bigr|,\qquad C_r\subseteq\D.
\]
We discard the constant tests, in particular those with
$C_r=\varnothing$ or $t_r=0$. If the Boolean expression becomes true
when we set all remaining tests to true, we replace $A$ by
$\D_S\setminus A$. Since $\D_S$ is Presburger, this preserves
definability over addition and allows us to assume that each $c\in A$
fails at least one test.

For $c\in\D_S$ put
\[
 s(c)=\sum_r\min\{t_r,h_r(c)\},\qquad
 E(c)=\{j\in\D:\text{for all }r,\ j\in C_r\Rightarrow h_r(c)\ge t_r\}.
\]
Thus $E(c)$ consists of the exponents we can introduce at a new prime
without increasing any of the capped counts. For $c\in A$ it is a
proper subset of the positive integers, since a failed test excludes
a nonempty $C_r$.

Suppose first that $E(c)$ is nonempty for some $c\in A$. Among
these $c$ we can choose one maximising $s(c)$, since the sum is
bounded by $\sum_r t_r$. With $T=S\cup\supp(c)$ and $E=E(c)$, we
claim that
\[
                     \{x\in\D_T:cx\in A\}=\EP_T(E).
\]
Indeed, for $x\in\D_T$ the supports are disjoint, so
$h_r(cx)=h_r(c)+h_r(x)$ and hence $E(c)\subseteq E(cx)$. If $cx\in A$,
maximality forces $s(cx)=s(c)$. Thus no exponent of $x$ can belong to
a cell $C_r$ whose test fails at $c$, since it would increase the
corresponding capped count. Conversely, if every positive exponent of
$x$ lies in $E$, all the capped counts remain unchanged and $cx\in A$.
This proves the claim and gives a definition of $\EP_T(E)$ in
$(\D,+,A)$ using only a fixed multiple.

\emph{Case 1. $1\in E$.}
Choose a forbidden exponent $h\in\D\setminus E$, put $m=m_T$ and fix
$k\ge1$. We want to keep precisely the offsets in
$W=\{mi^2:0\le i\le k\}$. To exclude each integer
$j\in[0,mk^2]\setminus W$, choose a distinct prime $q_j>mk^2$
outside $T$ and impose the congruences
\[
 t\equiv1\pmod m,\qquad t\equiv q_j^h-j\pmod{q_j^{h+1}}.
\]
These congruences ensure that $\nu_{q_j}(t+j)=h$, whereas $q_j$
divides no $t+w$ with $w\in W$. For every prime $p$ outside $T$
and the chosen primes, the residues $-w$ miss $-mp$ modulo $p^2$,
since $p$ is not a square modulo $p^2$. We may therefore apply
\cref{lem:sieve} to find $t>1$ satisfying the congruences for which
every $t+w$ with $w\in W$ is squarefree. As these numbers are
coprime to $m$ and $1\in E$, we obtain exactly the desired pattern
\[
 \EP_T(E)\cap[t,t+mk^2]=\{t+mi^2:0\le i\le k\}.
\]

We can recognise a square from the gap that follows it. Let
$G(t,H,n,y)$ assert that $t+my$ and $t+m(y+2n+1)$ are consecutive
elements of $\EP_T(E)$ in $[t,t+H]$. Since $m$ is fixed, this is a
first-order test over addition and $\EP_T(E)$. Given $M\ge1$, choose
$k=M+1$, $H=mk^2$ and a translation $t$ as above. Each successive gap
$m(2i+1)$ for $0\le i<k$ occurs exactly once, so for $1\le n\le M$
the formula holds precisely when $y=n^2$. This gives multiplication
by \cref{lem:segments}.

\emph{Case 2. $1\notin E$.}
Here $\min E\ge2$, so \cref{prop:full} applies to $\EP_T(E)$.

\emph{Case 3. $E(x)=\varnothing$ for every $x\in A$.}
For $x\in A$, every prime in $\supp(x)$ now contributes to some count
$h_r(x)$ that falls below its threshold $t_r$. It follows that
$|\supp(x)|\le\sum_r t_r$, so we can choose $x\in A$ with $|\supp(x)|$
maximal. Write $x=cp^k$ with $k\ge1$ and $p\nmid c$, and put
$T=S\cup\supp(c)$ and $J=\{j\in\D:cp^j\in A\}$. The latter set contains
$k$ and is therefore nonempty.

If $u\in\D_T$ and $cu\in A$, maximality forces $u$ to have exactly one
prime divisor. Since permutations of the primes outside $T$ fix $c$
and preserve $A$, membership depends only on the exponent of this
prime, giving
\[
                    \{u\in\D_T:cu\in A\}=\cP_T(J).
\]
The left-hand side is again definable over addition and $A$, so we
can conclude by \cref{prop:primes} when $1\in J$ and by
\cref{prop:primepowers} otherwise.
\end{proof}

\begin{remark}[A weaker input for decidability]\label[remark]{rem:fallback}
Only the proof of multiplication from $\cP_T(J)$ for $\min J\ge2$ uses
Gowers uniformity in short intervals. For the classification in
\cref{thm:main} and the family theorem in \cref{thm:families}, we can
instead use an upper-bound sieve and a counter-machine reduction
(\cref{lem:powerruns,lem:runs}). In Case~3 these give undecidability for
$\min J\ge2$, which suffices to show that every decidable expansion is
tame. To detect undecidability by two power predicates alone, as in
\cref{thm:undec}, we use the full multiplication result.
The local criterion in \cref{cor:local} is independent of both arguments.
\end{remark}

\subsection{The case \texorpdfstring{$1\in J$}{1 in J}}\label{sec:primes-mult}

Fix a finite set $S$ of primes and $J\subseteq\D$ with $1\in J$.
To recover the numerical index of a point in a run in $\cP_S(J)$,
we need both a pair of suitably spaced runs and a way to assign
labels to their points. The following two lemmas supply these
ingredients. Their proofs, in \cref{app:spacing,app:labels} respectively,
use results from analytic number theory.

\begin{lemma}[Exact spacing]\label[lemma]{lem:spacing}
For every $k\ge1$ there is $L\ge1$ such that for each $u\ge1$ one can find
runs $a_0<\dots<a_k$ and $b_0<\dots<b_k$ in $\cP_S(J)$ and an integer
$1\le j\le L$ satisfying
\[
 (a_i-a_0)-(b_i-b_0)=iju,\qquad b_i-b_{i-1}>3kLu\qquad(1\le i\le k).
\]
\end{lemma}

\begin{lemma}[Prescribed labels]\label[lemma]{lem:labels}
Let $k,L\ge1$, $h_i=i(i+1)$ and $A=h_k$.
There are $u\ge1$ and $c_1,\dots,c_L\in\D$ such that for all $1\le j\le L$, $0\le i\le k$ and $0\le h\le A$,
\[
c_j+iju+h\in\cP_S(J)\iff h=h_i.
\]
\end{lemma}

Nieuwveld's comparison of two runs~\cite[Lemma~1.5]{Nieuwveld26}
prescribes the order of the displacements $(a_i-a_0)-(b_i-b_0)$ for
$1\le i\le k$ and separates the points of the second run. To recover
the indices we also need the displacements to be equally spaced.
The order of the choices in \cref{lem:spacing} is important here.
Since we can choose $u$ after fixing $L$, we can use \cref{lem:labels}
to prepare labels for every possible $j$ before we know which runs
we will obtain. Giving each $j$ its own base point $c_j$ makes the
linear parts of the forms $c_j+iju+h_i$ pairwise non-proportional,
as required for the theorem of Green, Tao and Ziegler.

\begin{proposition}[Primes]\label[proposition]{prop:primes}
$(\D,+,\cP_S(J))$ defines multiplication.
\end{proposition}

\begin{proof}
We first describe how to check a proposed labelling using addition.
Fix parameters $\bar\lambda=(a,a',b,b',\delta,c,A)$, where $c$ is
the base point and $A$ bounds the labels. We take as \emph{sample
points} the elements $x\in \cP_S(J)$ with $a\le x\le a'$. A
\emph{partner} of a sample point $x$ is an element $y\in \cP_S(J)$
satisfying $b\le y\le b'$ and
$|(x-a)-(y-b)|\le\delta$. When $x$ has a unique partner $y$, we
define its \emph{displacement} by $d(x)=(x-a)-(y-b)$. We then look
for a unique $h\in\N$ satisfying $h\le A$ and $c+d(x)+h\in \cP_S(J)$.
If there is exactly one such value, we call it the \emph{label} of
the sample point.

Let $\Phi(\bar\lambda)$ express the following four requirements.
\begin{enumerate}[(1)]
\item $a\in \cP_S(J)$, and there are at least two sample points.
\item Every sample point has a unique partner, a nonnegative displacement, and a label.
\item The label of $a$ is $0$, and the label of the next point is~$2$.
\item For any three consecutive sample points $x<x'<x''$ with labels $\ell,\ell',\ell''$ we have
$\ell''-2\ell'+\ell=2$.
\end{enumerate}
Here consecutive means consecutive in~$\cP_S(J)$. All four conditions
are first-order over addition and $\cP_S(J)$, since they compare only
fixed linear combinations of the parameters, sample points, partners
and labels. Suppose $\Phi(\bar\lambda)$ holds, and write
$x_0=a<x_1<\dots<x_s$ for the sample points, with $\ell_t$ the label
of~$x_t$. The initial values $\ell_0=0$, $\ell_1=2$ and the recurrence
$\ell_{t+1}-2\ell_t+\ell_{t-1}=2$ force $\ell_t=t(t+1)$ for all~$t$.

Successive labels now tell us which point we have reached. Let
$\mathit{Sq}(n,y)$ say that for some $\bar\lambda$ satisfying
$\Phi(\bar\lambda)$, there are consecutive sample points $x<x'$
with labels $\ell,\ell'$ such that $\ell'-\ell=2n$ and $\ell'=y+n$.
If this holds, then $x'=x_t$ with $2t=2n$, so $y=n(n+1)-n=n^2$.

It remains to find a suitable labelling for every $n\ge1$. Fix
$k\ge n$ and take $L$ from \cref{lem:spacing}, followed by $u$ and
$c_1,\dots,c_L$ from \cref{lem:labels}. Applying \cref{lem:spacing}
with this $u$ gives runs $a_0<\dots<a_k$ and $b_0<\dots<b_k$ and an
index~$j$. With $\bar\lambda=(a_0,a_k,b_0,b_k,kLu,c_j,h_k)$ the sample
points are exactly $a_0,\dots,a_k$. Each $b_i$ is a partner of $a_i$
because $|(a_i-a_0)-(b_i-b_0)|=iju\le kLu$. The spacing of the second
run rules out every other $b_{i'}$ with $i'\ne i$ as a partner of
$a_i$, since $|(a_i-a_0)-(b_{i'}-b_0)|\ge|b_i-b_{i'}|-iju>3kLu-kLu$.
The displacement is therefore $d(a_i)=iju$, so \cref{lem:labels}
assigns to $a_i$ the label $h_i=i(i+1)$.

It follows that $\Phi(\bar\lambda)$ holds and that the sample points
$a_{n-1},a_n$ witness $\mathit{Sq}(n,n^2)$. Thus $\mathit{Sq}$ defines
the graph of squaring on~$\D$, from which we recover multiplication
by $2xy=(x+y)^2-x^2-y^2$.
\end{proof}

\subsection{Exponents at least two}\label{sec:sparse}

When every exponent is at least two, the choice of estimates depends on
how many prime divisors we allow. We first consider the unrestricted
case, where we can count tuples of integers with large exponents.

\begin{proposition}[Exponents at least two]\label[proposition]{prop:full}
Let $S$ be a finite set of primes and $E\subseteq\D$ with $\min E\ge2$.
Then $(\D,+,\EP_S(E))$ defines multiplication.
\end{proposition}

To see how squaring enters the proof, write $e=\min E$ and fix
$W\ge1$. The values $(n+Wi)^e$ belong to $\EP_S(E)$ whenever the
bases $n+Wi>1$ are squarefree and coprime to $m_S$. Interpolating
these values as a polynomial in $i$ recovers $n$ and $n^2$ from the
coefficients of degrees $e-1$ and $e-2$. The difficulty is that other
tuples may satisfy the same difference constraints. In \cref{app:full}
we bound their number by comparing pairs with nearby starting points
and interpolating their difference.

\begin{proposition}[Higher prime powers]\label[proposition]{prop:primepowers}
Let $S$ be a finite set of primes and $J\subseteq\D$ with $\min J\ge2$.
Then $(\D,+,\cP_S(J))$ defines multiplication.
\end{proposition}

Here the bases must be prime, so we construct grids of primes of the
form $a+bi+cj+D(i^2+nij)$ in a short interval. Taking their $e$-th
powers, where $e=\min J$, again gives values of a polynomial whose
coefficients determine $n$ and $n^2$. We show in \cref{app:primepowers-mult}
how a second interpolation argument rules out incorrect values of the square.

\begin{proof}[Proof of \cref{cor:primes}]
Since every nonempty $J\subseteq\D$ either contains $1$ or has least
element at least two, \cref{prop:primes,prop:primepowers} together give
the required definition of multiplication on $\D$. Taking
$S=\varnothing$ and $J=\{1\}$ gives the prime predicate. To obtain
the result over $\N$, we use this definition on positive integers
and extend the product by the two cases of a zero factor.
\end{proof}

\section{Equality outside the named primes}\label{sec:equality}
We begin with tuples in $\D_S^d$, whose coordinates are all greater than $1$
and have no prime divisor in $S$. Throughout this section we assume that
\condition{U} fails in $\Mm$ and that there are infinitely many primes $q$
for which $\Mm$ does not define $q^\N$. These assumptions hold in every
tame expansion, but keeping the weaker hypothesis on powers will also
give us the cofinite conclusion of \cref{thm:paramfree}.

We call a relation on $\D_S^d$ \emph{admissible over $S$} if, as a subset
of $\D^d$, it is both definable in $\Mm$ and Skolem over $S$. The domain
$\D_S$ itself is definable in both languages. The multiplicative
definition gives us a useful symmetry. Every permutation of the primes
outside $S$ extends multiplicatively to an automorphism of $(\D,\times)$
fixing the named constants, so it preserves every admissible relation
even though it need not preserve addition.

\begin{theorem}[Equality outside a finite set of primes]\label[theorem]{thm:equality}
Suppose \condition{U} fails in $\Mm$ and there are infinitely many
primes $q$ for which $\Mm$ does not define $q^\N$. For every finite set
$S$ of primes, each $d$-ary relation admissible over $S$ agrees on
$\D_S^d$ with a Boolean combination of equations $x_i=x_j$.
\end{theorem}

\begin{proof}
The equations $x_i=x_j$ and their negations specify the equality pattern
of a tuple. Since there are only finitely many patterns, a counterexample
must take different truth values on two tuples with the same pattern.
Identifying the variables within each class of this pattern gives an
admissible relation $F\subseteq\D_S^d$ that is nonconstant on tuples
with pairwise distinct entries. Choose $d$ as small as possible over
\emph{all} finite $S$, so that we can still appeal to minimality when we
name additional primes. The failure of \condition{U} ensures that $d\ge2$.
We may restrict $F$ to tuples with pairwise distinct entries, and we record
the consequence of minimality that we shall use repeatedly.
\begin{itemize}
\item[($\ast$)] For every finite set $S'$ of primes, every relation of arity
less than $d$ that is admissible over $S'$ is constant on the tuples with
pairwise distinct entries in its domain.
\end{itemize}

We call a prime divisor of a coordinate \emph{private} if it divides no
other coordinate. The key to reducing the arity is to deal first with
tuples in which such a prime occurs.

\subparagraph*{Claim 1.}
\emph{There is a truth value $v$ such that $F(\bar x)=v$ for every tuple of
pairwise distinct entries in which some coordinate has a private prime.}

Consider a private prime of the first coordinate. Fix a tuple
$\bar y\in\D_S^{d-1}$ of pairwise distinct entries in the remaining
coordinates and let $B=\supp(\bar y)$. We can write each $x\in\D_S$
with a prime divisor outside $B$ as $x=cz$, where $c$ is supported on $B$ and
$z\in\D_{S\cup B}$. For fixed $c$ the unary relation $z\mapsto F(cz,\bar y)$
on $\D_{S\cup B}$ is admissible over $S\cup
B$, so it has a constant truth value, say $\phi(c)$.

Suppose that $\phi$ is nonconstant. Starting at one input and changing
one exponent at a time, we can reach another input with a different
value. At the step where the value first changes we obtain a prime
$p\in B$ and a number $c_0$ supported on $B\setminus\{p\}$ such that
$g(k)=\phi(c_0p^k)$ depends on $k$. To vary just this exponent,
put $C=m_{S\cup(B\setminus\{p\})}$ and choose a prime $r\notin S\cup B$.
The extra factor $r$ guarantees a private prime, so for every $x\in X_C$
we have
\[
 F(c_0rx,\bar y)=g(\nu_p(x)).
\]
Since $g(k)=F(c_0rp^k,\bar y)$, applying \cref{lem:normal} with the
primes in $S\cup B\cup\{r\}$ named shows that $g$ is ultimately periodic.
To transfer this test to any prime $q$ outside the finite set, form
$\bar y'$ by exchanging $p$ and $q$ in $\bar y$. This permutation
preserves $X_C$ and fixes $c_0r$, so
$F(c_0rx,\bar y')=g(\nu_q(x))$ for every $x\in X_C$.

If $g$ is not eventually constant, this is the typical application of
\cref{lem:valuation}. The test defines both the comparison $x\sim y$
given by $g(\nu_q(x))=g(\nu_q(y))$ on $X_C$ and the set
$H=\{h\in X_C:h\not\sim qh\}$. Every level $k\ge0$ occurs in $X_C$,
for instance at $(1+Cq)q^k$, and ultimate periodicity bounds the gaps
between the levels at which $g$ changes. It follows that $\Mm$ defines
$V_q$, and hence $q^\N$, for every $q$ outside the fixed finite set,
contrary to our hypothesis.

If instead $g$ is constant from $a$ onwards, then $g(\nu_q(1+Ct))$
depends only on the residue of $1+Ct$ modulo $q^a$. Since $C$ is
invertible modulo $q^a$, the progression $1+Ct$ meets every residue
class and the test still takes both truth values. Its least eventual
period is therefore a divisor of $q^a$ greater than $1$. As $q$ varies,
we use a single formula $F(c_0r(1+Ct),\bar y')$ in which only the
parameters $\bar y'$ vary. The least eventual periods are therefore
powers of infinitely many distinct primes, so \cref{lem:periods}
gives multiplication, contradicting the failure of \condition{U}.

Having ruled out both possibilities for a nonconstant $g$, we see that
$F(x,\bar y)$ has a single value $v(\bar y)$ whenever $x$ has a prime
divisor outside~$\supp(\bar y)$. To remove the dependence on the other
entries, take a prime $q\notin S$ and consider $\bar y\mapsto F(q,\bar y)$
on $\D_{S\cup\{q\}}^{d-1}$. This relation is admissible over $S\cup\{q\}$,
so by~($\ast$) it is constant on tuples with pairwise distinct entries,
and by symmetry the constant is independent of~$q$. Since every $\bar y$
avoids some such prime $q$, the value $v(\bar y)$ is independent of~$\bar y$.
The same argument applies to each coordinate, and evaluating $F$ at a
tuple of distinct primes shows that the constants all agree.

Complementing $F$ on tuples with pairwise distinct entries if necessary,
we may assume that $v$ is false. Claim~1 then gives the following restriction.
\begin{itemize}
\item[($\ast\ast$)] if $F(\bar x)$ holds, every prime divisor of each coordinate
divides at least one other coordinate.
\end{itemize}

\subparagraph*{Claim 2.}
\emph{Every tuple of distinct values in $\D_S$ for $d-1$ coordinates has
a completion in $F$. Moreover, for any finite $S'$, every nonempty relation
admissible over $S'$ on $\D_{S'}^2$ that relates only numbers of equal
prime support has nonempty rows and columns of uniformly bounded finite size.}

Projecting away any coordinate of $F$ gives a nonempty admissible relation,
so the first assertion follows from $(\ast)$. For the second, observe that
both projections of the binary relation are full because \condition{U}
fails. If we fix a prime $p\notin S'$, every partner of $p$ must be a
positive power of $p$. By \cref{lem:normal} with $p$ named, the
set of exponents of these partners is Presburger and hence ultimately
periodic. If this set were infinite, symmetry and \cref{lem:powers}(b)
would give $q^\N$ for every $q\notin S'$. Thus the row at $p$ has some
finite size $r$. Having exactly $r$ partners is itself an admissible
unary property over $S'$, so it holds for every row, and exchanging the
coordinates gives the corresponding conclusion for columns.

\subparagraph*{Claim 3.}
\emph{A counterexample of minimal arity must be binary.}

Suppose that $d\ge3$ and choose $x_1,\dots,x_{d-1}\in\D_S$ pairwise
coprime. Claim~2 supplies a completion $z$ with $F(x_1,\dots,x_{d-1},z)$.
By~($\ast\ast$), $\supp(z)$ is the union of the supports of the~$x_i$.
To determine the exponents as well, fix $i$ and write $z=cw$, where $w$
is the part of $z$ supported on $\supp(x_i)$. Let $S'$ consist of $S$
and the supports of the $x_j$ with $j\ne i$.
On $\D_{S'}^2$ the binary relation $G(u,w')$ given by
$F(x_1,\dots,u,\dots,x_{d-1},cw')$, with $u$ in place of $x_i$, is
admissible over~$S'$. By~($\ast\ast$) its pairs have equal supports,
while by~($\ast$) it is constant on pairs $u\ne w'$. Two distinct
primes show that this constant must be false. Since $G(x_i,w)$ holds,
we conclude that $w=x_i$, and repeating the argument for each coordinate
gives $z=x_1\cdots x_{d-1}$.

We can now recover a quadratic function by varying just two entries.
Fix $x_1,\dots,x_{d-3}$ to be distinct primes outside $S$ with product
$\Pi$ (the empty product is $1$). With $M=m_S\Pi$, take
$x_{d-2}=Mn+1$ and $x_{d-1}=M(n+1)+1$ for $n\ge1$. All these numbers
are pairwise coprime and lie in $\D_S$, so the uniqueness of the
completion gives a definition of the map
\[
 n\longmapsto \Pi(Mn+1)(Mn+M+1).
\]
Subtracting the constant and linear terms and dividing by the fixed
coefficient $\Pi M^2$ gives squaring and hence multiplication. This
would imply \condition{U}, ruling out $d\ge3$.

\subparagraph*{Claim 4.}
\emph{No binary counterexample exists.}

Suppose that $d=2$. Then $(\ast\ast)$ gives a nonempty admissible binary relation
that avoids the diagonal and relates only numbers of equal prime support.
By Claim~2 every such relation has nonempty rows and columns of uniformly
bounded size. Among all such relations over all finite sets of primes,
choose one, denoted by $R$ over $S$, for which the sum $r+s$ of the
least row and column bounds is minimal.

For $p\notin S$ and $k,l\ge1$, consider the relation
\[
 R^p_{k,l}(u,v)\ \Longleftrightarrow\ R(p^ku,p^lv)
 \qquad (u,v\in\D_{S\cup\{p\}}).
\]
This relation is admissible over $S\cup\{p\}$, retains the restriction
on supports and inherits both bounds. We first show that it too avoids
the diagonal. If it met the diagonal, we would have $k\ne l$, and the
whole diagonal would belong to the relation because its diagonal
restriction is a nonempty admissible unary set and \condition{U} fails.
By symmetry we could replace $p$ by any fresh prime. Take the product
of $r+2$ distinct fresh primes, each raised to the power $k$. Changing
any one exponent to $l$ would give a partner of this product, and
these partners would all be distinct, exceeding the row bound.

For every $k\ge1$ some $R^p_{k,l}$ is nonempty, as we see by taking a
partner of $p^kq$ for a second fresh prime $q$ and removing the $p$-parts
of the pair. If two different values $l,j$ worked, both relations would
project onto all of $\D_{S\cup\{p\}}$ in the first coordinate. Each row
of $R^p_{k,l}$ would then have size at most $r-1$, since the partner
supplied by $R^p_{k,j}$ gives an additional partner in the original row
with a different $p$-exponent. As the column bound remains $s$, this
would contradict minimality. Applying the same argument to the transpose
gives existence and uniqueness in the other direction. The nonempty
relations thus correspond to a bijection $l=f(k)$ which, by symmetry,
is independent of $p$. We extend it by setting $f(0)=0$.

We can now apply the bijection simultaneously at all prime divisors
by fixing $G=R^p_{1,f(1)}$. Every row of $G$ is nonempty, and for
each $(u,v)\in G$ and every prime $q$ dividing $u$ we have
$\nu_q(v)=f(\nu_q(u))$. Indeed,
removing the $q$-parts of the original pair leaves the prime $p$ in
both entries. Equality of supports gives the same identity at all
remaining primes, so $G$ is precisely the graph of the operation that
replaces each exponent by its image under $f$. Applying this description
to powers of a fresh prime shows that $f(k)\ne k$ for $k\ge1$, since
the graph avoids the diagonal. The graph on positive exponents is
Presburger by \cref{lem:normal} applied to a pair of powers of one
further named prime.

We next show that for fixed $a,b,c\in\N$ the truth value of
$f(k+a)+b=f(k)+c$ is eventually constant. For every $q\notin S\cup\{p\}$
the formula
\[
 \exists v,w\ \bigl(G(x,v)\land G(q^a x,w)\land q^b w=q^c v\bigr)
\]
tests exactly this condition at $k=\nu_q(x)$ on $\D_{S\cup\{p\}}$.
The test is ultimately periodic in $k$ by Presburger definability,
so if it changed infinitely often we could apply \cref{lem:valuation}
as in Claim~1. This would give $V_q$ and hence $q^{\N}$ for every such
$q$, contrary to our assumption that infinitely many power predicates
are undefinable.

By semilinearity the infinite Presburger graph contains an arithmetic
progression with positive first increment $h$. Consequently
$f(k+h)-f(k)$ takes a fixed value infinitely often, and the preceding
test shows that it takes this value for all sufficiently large arguments.
Write $g(k)=f(k+1)-f(k)$. Subtracting the eventual identity at $k$ from
the one at $k+1$ gives $g(k+h)=g(k)$ on a tail, so some value of $g$
occurs infinitely often. Applying the test again with $a=1$ shows that
this value occurs eventually everywhere, since choosing $b,c\ge0$ allows
us to express either sign of the difference.

Injectivity rules out a zero difference and nonnegativity rules out a
negative one, so $f$ is strictly increasing on a tail. For large $n$
the images of $0,\ldots,n-1$ are therefore exactly $0,\ldots,f(n)-1$.
Indeed, surjectivity supplies all these values, and $f(n)$ eventually
exceeds every value on the finite initial segment. Comparing cardinalities
gives $f(n)=n$, contrary to the absence of fixed points on the positive
exponents.

Claims 3 and 4 together exclude the minimal counterexample, proving the theorem.
\end{proof}

\subsection{Equality patterns and their recognition}
When the coordinates may also have prime divisors in~$S$, we record the
named exponents separately from the equalities among the outside parts.
For $\bar x\in\D^d$ write $e(\bar x)$ for the array with columns
$e_p=(e_{p,i})_{1\le i\le d}$ indexed by $p\in S$, where
$e_{p,i}=\nu_p(x_i)$. Let $\rho(\bar x)$ be the partition of
$\{0,1,\dots,d\}$ in which $i$ and $j$ are in the same block if and
only if $u_S(x_i)=u_S(x_j)$. Here we take $x_0=1$ and call the block
containing $0$ the \emph{unit block}.

\begin{corollary}[Equality patterns]\label[corollary]{cor:pattern}
Let $R\subseteq\D^d$ be Skolem over $S$ and definable in $\Mm$ under the
two assumptions at the start of this section. For each partition $\rho$
there is a Boolean combination $f_\rho$ of the conditions in
\cref{lem:normal}\iref{it:namedtest} such that
\[
                 R(\bar x)\iff f_{\rho(\bar x)}(e(\bar x)).
\]
\end{corollary}

\begin{proof}
Fix the array $e$ and put $a_i=\prod_{p\in S}p^{e_{p,i}}$.
For a given unit block, substitute $a_i$ at its coordinates and $a_i z_i$
elsewhere, with $z_i\in\D_S$. Since these substitutions preserve both
kinds of definability, \cref{thm:equality} shows that the resulting
relation depends only on the equalities among the $z_i$. If every
coordinate lies in the unit block, the tuple is already fixed. In either
case $R$ depends only on $e$ and $\rho$.

To obtain the stated form of $f_\rho$, we evaluate \cref{lem:normal} on
a representative of each pattern while leaving the array $e$ variable.
A single prime $q\notin S$ suffices for all the representatives. For
each $\rho$ let $b_i$ be the least member of the block of $i$ and put
$x_i=a_i q^{b_i}$. The outside parts then have pattern $\rho$, and
the only possible nonzero outside column is $(b_1,\ldots,b_d)$.
We can therefore evaluate all the tests of
\cref{lem:normal}\iref{it:outsidetest}, leaving a formula $f_\rho$ of
the required kind. As the chosen tuple realises $(e,\rho)$ for every
$e$, this formula works on all tuples with pattern $\rho$.
\end{proof}

\begin{proposition}[Recognising equality patterns]\label[proposition]{prop:patternalgorithm}
Given any Skolem formula over $S$, one can decide whether the description
in \cref{cor:pattern} exists and compute the formulas $f_\rho$ when it does.
On failure one can exhibit two tuples with the same named exponent array
and outside equality pattern but opposite truth values.
\end{proposition}

\begin{proof}
The construction in \cref{cor:pattern} gives candidate formulas directly
from the input. If any family works, these candidates must work too,
since they agree with the relation on the chosen representatives.
To check them it suffices to bound the number of outside primes needed
to witness a discrepancy.

Let $B$ be the sum of the thresholds in the outside tests, counting
occurrences. Given a discrepancy with $f_\rho$, retain enough outside
primes to witness each true threshold, using at most $B$ primes in
total. Deleting the remaining columns cannot make a false threshold
true, but it may introduce new equalities. As long as the resulting
partition is coarser than $\rho$, restore a column separating a pair
that is still incorrectly identified, allowing one member of the pair
to lie in the unit block. Each restoration increases the number of
blocks, so at most $d$ restorations suffice. Throughout this process
the columns form a subset of the original columns containing all the
chosen witnesses, which preserves the truth of every threshold test.

We are left with lists of at most $B+d$ nonzero columns. To make the
search finite, classify a column by the truth values of the local
predicates in the outside tests and by all equalities among its entries
and zero. Presburger arithmetic supplies a representative of each
realisable type. We may assign any list of representatives to distinct
primes outside $S$, even if some types occur more than once. Since the
list fixes both the outside tests and the pattern, a final Presburger
test decides whether some array $e$ makes the resulting Boolean
combination disagree with $f_\rho$.

If it does, the witnessing array and the tested list of at most $B+d$
outside primes give the first tuple, while the representative using
at most one outside prime gives the second. If no list yields a
discrepancy, the bound ensures that the candidates work for every tuple.
\end{proof}

\section{The named primes}\label{sec:named}

By \cref{cor:pattern}, a Skolem relation over $S$ definable in a tame
expansion depends only on the named exponents and the equalities among
the outside parts. Our aim is to determine which of the named primes
we still need in a definition over addition. We begin by asking what
addition can express on powers of a single prime. We then separate the
contributions of the equality patterns so that, after a reduction, we
can test the role of each prime independently.

\subsection{Relations on digit positions}
For a prime $p$ we represent position $i$ in a base-$p$ expansion by
its weight $p^i$. A relation $B\subseteq\N^r$ on positions thus gives
a relation on weights, which we denote by
\[
 \widehat B=\{(p^{i_1},\ldots,p^{i_r}):(i_1,\ldots,i_r)\in B\},
\]
with $p$ fixed in context. We call the class of relations definable in
$\Ord=(\N,<,n\mapsto n+1,(\equiv_h)_{h\ge1})$ the \emph{order fragment},
where $\equiv_h$ denotes congruence modulo $h$. The following lemma,
proved in \cref{app:positions}, explains the role of this fragment in
passing from positions to weights. For order alone the question is
related to work of Milchior on semilinear predicates over finite
words~\cite{Milchior13}.

\begin{lemma}[Positions]\label[lemma]{lem:positions}
Let $p$ be a prime and $B\subseteq\N^r$ a Presburger predicate.
\begin{enumerate}[(a)]
\item\label{it:pos-def} If $B$ belongs to the order fragment, then $\widehat B$ is definable in~$\Bu_p$,
and even in $\Pw_p$.
\item\label{it:pos-fun} Otherwise $B$ and the order define a nondecreasing Presburger function $f$ of unbounded excess.
\item\label{it:pos-mult} Every expansion of $(\D,+)$ that defines $V_p$ and $\Gamma_p(f)$
for a Presburger function $f$ of unbounded excess defines multiplication.
\end{enumerate}
One can decide whether $B$ belongs to the order fragment and, if it does,
compute a definition of $\widehat B$ in $\Pw_p$.
\end{lemma}

For example, $M_p$ represents addition of indices, so identifying
its first two arguments gives the graph of $p^n\mapsto p^{2n}$.
It follows from \cref{lem:positions}\iref{it:pos-mult} that adjoining
$M_p$ to $\Bu_p$ defines multiplication.

\subsection{Separating the contributions of equality patterns}
For the reduction, fix a Skolem relation $R\subseteq\D^d$ over $S$
definable in an expansion $\Mm$ of addition, and assume that it has
the description in \cref{cor:pattern}. This assumption holds whenever
$\Mm$ is tame, and \cref{prop:patternalgorithm} lets us check it directly
on the input. We regard the $f_\rho$ as functions with values in $\{0,1\}$,
so that $f_{\rho(\bar x)}(e(\bar x))$ is the indicator of $R$ at $\bar x$.

It will be convenient to impose the equalities of a pattern while allowing
additional equalities between blocks. To this end, order the partitions
of $\{0,\ldots,d\}$ by refinement, so that $\pi\le\rho$ means that all
equalities of $\pi$ hold in $\rho$ and $\pi\wedge\rho$ retains the
equalities that hold in both. With $[A]$ denoting the indicator of a
statement $A$, set $h_\pi=f_\pi-\sum_{\sigma<\pi}h_\sigma$. By construction,
\begin{equation*}
\mathbf 1_R(\bar x)=\sum_\pi h_\pi(e(\bar x))\,[\pi\le\rho(\bar x)].
\end{equation*}
Each $h_\pi$ is integer-valued with finite range, and its level sets are
Boolean combinations of conditions of \cref{lem:normal}\iref{it:namedtest}.
Before we can apply tameness to an individual summand, we need to show
that we can define it from $R$. For this step the pattern description
alone suffices.

\begin{lemma}[Isolating summands]\label[lemma]{lem:isolate}
For every partition $\pi$ and every integer $v\ne0$, the relation $R_{\pi,v}$ given by $h_\pi(e(\bar
x))=v$ and $\pi\le\rho(\bar x)$ is definable in~$\Mm$.
Conversely, $R$ is definable in $(\D,+)$ expanded by these relations.
\end{lemma}

\begin{proof}
Fix a partition $\tau$. We want to break equalities of outside parts
between different blocks while preserving those within each block.
Give the blocks distinct nonnegative integer labels, reserving $0$
for the unit block, and write
$a_i$ for the label of coordinate $i$. For a prime $t\notin S$ put
\[
  x_i^{(t)}=t^{a_i}x_i,\qquad u_i=u_S(x_i).
\]
This leaves the named exponents unchanged and replaces the outside parts
by $t^{a_i}u_i$. Within a block all outside parts acquire the same factor,
so both equality and inequality are preserved there. An accidental equality
between blocks cannot involve index $0$, since every coordinate with a
positive label now has outside part greater than~$1$.

Call $t$ bad if $t^{a_i}u_i=t^{a_j}u_j$ for some $i,j$ with $a_i\ne a_j$.
Such a pair satisfies $\nu_t(u_i)\ne\nu_t(u_j)$ but
$\nu_q(u_i)=\nu_q(u_j)$ for every other prime~$q$.
For $d\ge1$, list the bad primes in any order and partition the $d$
coordinates by equality of their valuation vectors at the primes listed
so far. We start with one class, and each new prime splits a class
because its witnessing pair $i,j$ agreed at every preceding prime.
There are therefore at most $d-1$ bad primes, and for $d=0$ there
are none.

For every $t$ that is not bad we now have
$\rho(\bar x^{(t)})=\rho(\bar x)\wedge\tau$. Consequently, taking
the majority value of $R(\bar x^{(t)})$ over any
$2\max\{d-1,0\}+1$ fixed distinct primes outside~$S$ gives
\[
  g_\tau(\bar x)=f_{\rho(\bar x)\wedge\tau}(e(\bar x)).
\]
Since the bound on the number of bad primes is independent of $\bar x$,
we can use the same fixed multipliers for every tuple. To see what we
can recover from these tests, fix $\bar x$ and write $e=e(\bar x)$ and
$\rho=\rho(\bar x)$. Our decomposition then gives
\[
  g_\tau(\bar x)=
  \sum_{\sigma\le\tau} h_\sigma(e)\,[\sigma\le\rho].
\]
Inverting this finite table recovers $h_\pi(e)[\pi\le\rho]$, so testing
for equality to $v\ne0$ defines $R_{\pi,v}$ by a Boolean combination of
the tests for $g_\tau$.

Conversely, we can recover the relation by reducing the decomposition
of $\mathbf 1_R$ modulo~$2$. For each $\pi$ take the disjunction of
$R_{\pi,v}$ over the finitely many odd values $v$ of $h_\pi$.
The exclusive or of these disjunctions is exactly $R$.
\end{proof}

\subsection{Exponent differences within a block}

When two coordinates have the same outside part, their ratio depends
only on the differences of their exponents at the named primes. If
these differences are bounded, the ratio lies in a finite set and we
can express the pair using one variable and fixed multipliers. The
next lemma explains what happens when a difference is unbounded and
the common outside part can vary.

\begin{lemma}[Gap obstruction]\label[lemma]{lem:gap}
Let $p$ be a prime, $C\ge1$ with $p\nmid C$, and $L=pC$.
Let $A\subseteq\{(k,l)\in\N^2:k<l\}$ be a Presburger set on which $l-k$ is unbounded.
Then $(\D,+)$ expanded by
\[
G=\{(up^k,up^l):\gcd(u,L)=1,\ (k,l)\in A\}
\]
defines $V_p$ and $\Gamma_p(f)$ for a Presburger function $f$ of unbounded excess.
\end{lemma}

\begin{proof}
For a fixed initial exponent, the possible gaps form the set
$J_k=\{j>0:(k,k+j)\in A\}$. We distinguish two ways in which the
gaps can be unbounded.

\emph{Some $J_k$ is infinite.}
Fix such a $k$ and put $J=J_k$ and $p^J=\{p^j:j\in J\}$. The formula
\[
 G_k(u,v)\iff p\nmid u\ \land\ G(p^ku,p^kv)
\]
says that $\gcd(u,L)=1$ and $v=up^j$ for some $j\in J$.
To ensure that two instances use the same exponent, consider the conjunction
\[
 G_k(1,w),\quad G_k(u,v),\quad G_k(u+L,v+Lw),\quad G_k(1+Lu,w+Lv).
\]
The first two tests give $w=p^i$ and $v=up^j$ with $i,j\in J$.
If $j<i$, then $\nu_p(v+Lw)=j$ and $p\nmid u+L$, so the third test
forces $v+Lw=(u+L)p^j$, contradicting $w\ne p^j$. If $i<j$, the
fourth test similarly forces $w+Lv=(1+Lu)p^i$, contradicting $v\ne up^i$.
When $i=j$, both tests hold because $u+L$ and $1+Lu$ are coprime to~$L$.

Substituting $u=1+Lx$ and $v=w+Ly$ in the conjunction thus gives a
definition of $T(w,x,y)\iff w\in p^J\land y=wx$. To extend this
definition to all powers, use ultimate periodicity to choose $B$ such
that every interval $[n,n+B]$, $n\ge0$, meets~$J$. Then
\[
 P(w,x,y)\iff\bigvee_{r=0}^B T(p^rw,x,p^ry)
 \iff w\in p^{\N}\land y=wx.
\]
Indeed, for $w=p^n$ we can choose $r$ with $n+r\in J$.
Conversely, $p^rw\in p^J$ forces $w$ to be a power of~$p$, and
cancelling $p^r$ recovers the desired product. We can now express
$y=V_p(x)$ by $\exists u\,(p\nmid u\land P(y,u,x))$, while
$P(x,x,y)$ gives the required map with $f(n)=2n$.

\emph{Every $J_k$ is finite.}
In this case we can use the largest available gap. Put $s(k)=\max(\{0\}\cup J_k)$
and define on all of $\D$
\[
 F(x)=\max\bigl(\{x\}\cup\{y:G(x,y)\}\bigr).
\]
For $\gcd(x,C)=1$, writing $x=up^{\nu_p(x)}$ gives $F(x)=p^{s(\nu_p(x))}x$,
whereas in the remaining case $F(x)=x$ and $F(px)=px$.
Consequently $H=\{h>1:F(ph)\ne pF(h)\}$ lies in $X_C$ and its
valuations are precisely the $k$ for which $s(k+1)\ne s(k)$.
Indeed, every $k$ occurs in $X_C$, for instance at $(1+L)p^k$.
Since $s$ is Presburger and unbounded, the levels at which it changes
form an infinite ultimately periodic set.

To detect these changes we use the comparison
$x\sim y\iff F(x+Ly)=F(x)+LF(y)$ on $X_C^2$.
For $a=\nu_p(x)\le b=\nu_p(y)$ we have $x+Ly\in X_C$ and
$\nu_p(x+Ly)=a$, so cancelling the common term $p^{s(a)}x$ gives
$x\sim y\iff s(a)=s(b)$. The comparison therefore holds at equal
valuations and fails at successive levels $k,k+1$ whenever there
is a change. This gives $V_p$ by \cref{lem:valuation}, and restricting
$F$ to $V_p(x)=x$ yields the map with $f(n)=n+s(n)$, including $n=0$.
\end{proof}

The freedom to vary the common outside part is essential. Within a
contribution $R_{\pi,v}$ we have this freedom in every block except
the unit block, where the outside part is fixed at $1$. An unbounded
difference in that block alone therefore need not give the conclusion
of \cref{lem:gap}. For instance, on pairs of powers $p^i,p^j$ with
$i<j$ the difference $j-i$ is unbounded, although the relation is
definable in $\Pw_p$.

Accordingly, the reduction distinguishes \emph{free coordinates} $y_i$,
whose outside parts can vary independently, from \emph{smooth coordinates}
$z_j$, whose outside parts must equal $1$. We write $\nu_p(\bar y)$
for the vector of valuations of the free coordinates and use the same
convention for $\bar z$, allowing either tuple to be empty.

\begin{lemma}[Reduced relations]\label[lemma]{lem:reduced}
For every partition $\pi$ and every $v\ne0$, at least one of the following holds.
\begin{enumerate}[(a)]
\item $\Mm$ defines $V_p$ and a map $p^n\mapsto p^{f(n)}$ as in \cref{lem:gap}, for some $p\in S$.
\item There are finitely many relations $\mathcal R$ of the form
\begin{equation}\label{eq:reduced}
\mathcal R(\bar y,\bar z)\iff\text{all $z_j$ are $S$-smooth}\ \land\ \beta\big((\nu_p(\bar y),\nu_p(\bar z))_{p\in S}\big),
\end{equation}
with $\beta$ a Boolean combination of conditions of \cref{lem:normal}\iref{it:namedtest}, such that every $\mathcal R$ is definable in~$\Mm$
and $R_{\pi,v}$ is definable in $(\D,+)$ expanded by the relations~$\mathcal R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Phi(e)$ for $h_\pi(e)=v$. Membership in $R_{\pi,v}$ requires
in addition that $\pi\le\rho(\bar x)$, so the outside parts agree
within each block. Denote the unit block by $Z_0$.

Suppose first that $e_{p,j}-e_{p,i}$ is unbounded above on $\Phi$
for some $p\in S$ and two indices $i,j$ in a common block other than
$Z_0$. We want to retain this unbounded difference while fixing the
columns at all other named primes. At each $q\in S\setminus\{p\}$
there are only finitely many truth assignments to the tests of
\cref{lem:normal}\iref{it:namedtest} occurring in $\Phi$ at~$q$.
Choose one exponent vector for each realisable assignment. Replacing
a column by its representative preserves $\Phi$ for every possible
$p$-column, so at least one of the finitely many choices
$(\eta_q)_{q\ne p}$ of representatives still allows unbounded
differences. With this choice fixed, let $A$ be the Presburger set
of pairs $(k,l)$ with $k<l$ that occur at $i,j$ in a $p$-column
satisfying $\Phi$ together with the chosen columns.

Put $C=m_S/p$ and $c_r=\prod_{q\in S\setminus\{p\}}q^{\eta_{q,r}}$
for $1\le r\le d$, and consider the formula
\[
 x<y\ \land\ \exists\bar t\,
 \biggl(t_i=x\ \land\ t_j=y\ \land\
 \bigwedge_r\gcd(t_r,C)=1\ \land\ R_{\pi,v}\bigl((c_rt_r)_r\bigr)\biggr).
\]
We claim that this formula defines exactly the relation $G$ of
\cref{lem:gap}. The coprimality tests fix the other columns, and
the block containing the two chosen indices forces $x,y$ to have
the same outside part $u$. Thus $x=up^k$ and $y=up^l$ with
$\gcd(u,pC)=1$ and $(k,l)\in A$. Conversely, given such a pair,
take a witnessing $p$-column $a$ and set $t_r=p^{a_r}$ in $Z_0$
and $t_r=up^{a_r}$ everywhere else. All the required equalities hold
because distinct blocks may share an outside part. Applying the gap
obstruction now gives (a).

In the remaining case, considering both orders of each pair gives a
common bound $B$ on all within-block differences outside $Z_0$.
Presburger arithmetic computes the least nonnegative such $B$, with
$B=0$ if there are no differences to bound. For each such block $Z$
and $r\in Z$, we measure exponents relative to the minimum in the
block by putting
\[
 \delta_{p,r}=e_{p,r}-\min_{s\in Z}e_{p,s},\qquad
 a_r=\prod_{p\in S}p^{\delta_{p,r}}.
\]
It suffices to consider the finitely many patterns $\delta$ with
$0\le\delta_{p,r}\le B$ and minimum zero in each block at each prime.
A Presburger test lets us discard any pattern incompatible with $\Phi$.
For each remaining pattern, substituting $x_r=a_r y_Z$ in these blocks
and $x_r=z_r$ for $r\in Z_0\setminus\{0\}$ defines $\mathcal R_\delta$
directly from $R_{\pi,v}$. Since the substitution makes the outside
parts equal within each block other than the unit block, it remains
only to impose smoothness on the $z_r$. In $\Phi$ each affected
exponent becomes $\nu_p(y_Z)+\delta_{p,r}$, which gives
the required form of~$\beta$.

To reverse the substitution, take a tuple in $R_{\pi,v}$ and put
\[
 y_Z=u_S(x_r)\prod_{p\in S}p^{\min_{s\in Z}e_{p,s}}\qquad(r\in Z).
\]
The common outside part makes this value independent of $r$, and the
minima recover the exponents of $y_Z$. Thus both the pattern and the
reduced tuple are unique. Taking the disjunction over the patterns
and quantifying the reduced variables proves (b).
\end{proof}

\subsection{Which named primes matter?}

For a fixed reduced relation $\mathcal R$ from \cref{lem:reduced}(b),
we test each $p\in S$ separately on the smooth and free coordinates.
\begin{itemize}
\item $p$ is \emph{marked by powers} if $\nu_p(z_j)$ is unbounded on $\mathcal R$ for some~$j$.
\item $p$ is \emph{marked by a valuation} if, for some $i$, changing $\nu_p(y_i)$ from $k$ to $k+1$
while all other exponents stay fixed changes the truth of $\beta$ for arbitrarily large~$k$.
\end{itemize}
We say that a prime is \emph{marked} if it satisfies at least one of
these two conditions, both of which are decidable in Presburger arithmetic.

\begin{lemma}[Powers and valuation tests]\label[lemma]{lem:marks}
If $p$ is marked by powers, then $\Mm$ defines $p^{\N}$.
If $p$ is marked by a valuation, then $\Mm$ defines~$V_p$.
If $p$ is not marked by a valuation, then there is a number $N_p$ such that $\beta$ does not distinguish
the values $\nu_p(y_i)\ge N_p$, for any~$i$. The least such $N_p$ is computable.
\end{lemma}

\begin{proof}
Write $L_p^{\rm pow}$ for the set of levels attained by some
$\nu_p(z_j)$ on $\mathcal R$. To define $L_p^{\rm val}$, we
collect the levels $k$ at which raising the level of some free coordinate $y_i$ from
$k$ to $k+1$ can reverse the truth of $\beta$ while leaving all
other exponents unchanged. Both sets are effectively Presburger
by projection. Since there are only finitely many coordinates, the
two marks are equivalent to infinitude of $L_p^{\rm pow}$ and
$L_p^{\rm val}$, respectively.

As in the preceding proof, we can reduce the other named columns to
finitely many possibilities. Put $C=m_S/p$ and, for each
$q\in S\setminus\{p\}$, choose one exponent vector for each realisable
truth assignment to the tests at $q$ in $\beta$. Let $\lambda$ range
over all combinations of these choices. Replacing the columns away
from $p$ by their representatives preserves the truth of $\beta$
simultaneously for \emph{every} $p$-column. Indexing the coordinates
of $(\bar y,\bar z)$ by $r$, put
\[
 c_{\lambda,r}=\prod_{q\in S\setminus\{p\}}q^{\lambda_{q,r}},\qquad
 \mathcal R^{[\lambda]}(\bar t)\iff
 \bigwedge_r\gcd(t_r,C)=1\ \land\
 \mathcal R\bigl((c_{\lambda,r}t_r)_r\bigr).
\]
These formulas use only addition and $\mathcal R$. In
$\mathcal R^{[\lambda]}$ the coordinates corresponding to $\bar z$
are powers of $p$, while the outside parts of the other coordinates
are unrestricted subject to the displayed coprimality tests.
In particular, every $p$-column $v$ satisfying $\beta$ with the
remaining columns fixed at $\lambda$ is realised by $t_r=p^{v_r}$.

For the first test, take the union over $\lambda$ of the projections
of $\mathcal R^{[\lambda]}$ onto the $\bar z$ coordinates, one
coordinate at a time. By the preceding observation this union is
exactly $\{p^k:k\in L_p^{\rm pow}\}$, so if $L_p^{\rm pow}$ is
infinite, \cref{lem:powers} gives $p^{\N}$.

For the second test we compare the fibres obtained by fixing a
single free coordinate. Given $h,h'\in X_C$, write $h\sim h'$ if,
for every $\lambda$ and every free coordinate $i$, substituting
$h$ or $h'$ there gives identical fibres of $\mathcal R^{[\lambda]}$.
Equal valuations give equal fibres. Conversely, whenever changing
the level of a free coordinate distinguishes two exponent assignments,
we can witness the difference between the fibres by taking the
representatives of the common columns away from $p$ and using pure
powers in all other coordinates.

It follows that for $H=\{h\in X_C:h\not\sim ph\}$ we have
$\{\nu_p(h):h\in H\}=L_p^{\rm val}$, since $(1+pC)p^k\in X_C$ has
valuation $k$ for every $k$. If $L_p^{\rm val}$ is infinite, ultimate
periodicity bounds its gaps. Moreover, for every pair $h,h'\in X_C$
at levels $k,k+1$ with $k\in L_p^{\rm val}$ the same witnesses give
$h\not\sim h'$, so \cref{lem:valuation} yields $V_p$.

If $L_p^{\rm val}$ is finite, take $N_p=0$ when it is empty and
$N_p=1+\max L_p^{\rm val}$ otherwise. Since moving between adjacent
levels at or above $N_p$ preserves $\beta$, we can pass between
any two such levels without changing its truth value. The threshold
is computable, and if it is positive the last change shows that
no smaller threshold suffices.
\end{proof}

The threshold in \cref{lem:marks} applies to the free coordinates
\emph{after} the reduction, as the equation $2x=y$ with $S=\{2\}$
illustrates. Whatever threshold we choose, once $n$ exceeds it
we obtain the same pair of truncated valuations for
$(2^n,2^{n+1})$ and $(2^n,2^{n+2})$, although only the first pair
satisfies the equation. The reduction preserves this distinction by
writing $x=t$ and $y=2t$. Since the remaining free coordinate $t$
is unconstrained, there is no valuation mark.

\subsection{Reconstruction and the order test}

We now show how to reconstruct a reduced relation $\mathcal R$ of
the form \eqref{eq:reduced} when all primes in $S$ except possibly
$p$ are unmarked. At each $q\ne p$ in $S$ the smooth exponents
$\nu_q(z_j)$ are bounded, while \cref{lem:marks} allows us to replace
each free exponent $\nu_q(y_i)$ by $\min\{\nu_q(y_i),N_q\}$.
Let $\eta$ range over the finitely many choices for these exact and
truncated values. Using the variable names $y_i,z_j$ as coordinate
indices $r$, put
\[
 c_r=\prod_{q\in S\setminus\{p\}}q^{\eta_{q,r}}.
\]
Write $B_\eta$ for the Presburger predicate obtained from $\beta$ by
fixing the columns away from $p$ to $\eta$. The next two results
explain how the marks determine which structure we can use to test
the remaining exponents at $p$.

\begin{proposition}[Classification in a tame expansion]\label[proposition]{prop:tame}
Suppose that $\Mm$ is tame and defines a Skolem relation $R$ over $S$.
Then \cref{lem:reduced}(b) applies to every contribution $R_{\pi,v}$.
If no prime is marked among the resulting reduced relations, then $R$ is
Presburger. Otherwise there is a unique marked prime $p\in S$, and
$(\D,+,R)$ defines $p^\N$. A valuation mark at $p$ gives a definition
of $R$ in $\Bu_p$. If $p$ is marked only by powers, $R$ is definable
in $\Po_p$.
\end{proposition}

\begin{proof}
Case (a) of \cref{lem:reduced} would give multiplication by
\cref{lem:positions}\iref{it:pos-mult}, contradicting tameness. It
follows from \cref{lem:isolate,lem:reduced} that $R$ is definable
over $(\D,+)$ from finitely many relations $\mathcal R$ of the
form~\eqref{eq:reduced}. The same constructions also define each
$\mathcal R$ from $R$ and addition. We can therefore apply \cref{lem:marks} to conclude that every marked prime $p$ gives
$p^\N$ in $(\D,+,R)$, since the fixed points of $V_p$ also define
this set. Tameness of $\Mm$ thus allows at most one marked prime
among all the reduced relations.

If no prime is marked, the smooth coordinates take only finitely many
values and we may truncate each free exponent at its threshold.
These replacements can be made successively because each truncation
is valid uniformly in all the other entries. Divisibility tests
with fixed powers then give a Presburger definition of the relation.

Suppose now that $p$ is the unique marked prime. For each reduced
relation $\mathcal R$ we form a disjunction over the choices of $\eta$
above. In each disjunct we test the prescribed free values away from
$p$ and require $z_j=c_{z_j}w_{z_j}$ with $w_{z_j}\in p^{\N}$.
These equations enforce smoothness and give the smooth coordinates
exactly the prescribed exponents at primes other than $p$.

If none of the reduced relations marks $p$ by a valuation, we can
also enumerate and test the truncated free exponents $k_i$ at $p$.
Putting $w_{y_i}=p^{k_i}$ leaves just the test $\widehat B_\eta(\bar w)$.
In $\Po_p$ we can represent each exponent $n$ by $p^n$, using $1$
for zero, interpreting addition by $M_p$ and restricting quantified
variables to $p^{\N}$. This translation works for every Presburger
formula, so the disjunction defines $\mathcal R$ in~$\Po_p$.

In the remaining case, some reduced relation gives $V_p$ in $\Mm$
by \cref{lem:marks}. To use this valuation throughout the reconstruction,
observe that for \emph{every} $\mathcal R$ and every $\eta$ we have
\[
 \widehat B_\eta(\bar w)\quad\Longleftrightarrow\quad
 \bigwedge_r w_r\in p^{\N}\ \land\ \mathcal R\bigl((c_rw_r)_r\bigr).
\]
Indeed, the multipliers realise even the truncated entries exactly,
and the free coordinates impose no condition on the outside parts.
Thus $\Mm$ defines $\widehat B_\eta$. If $B_\eta$ lay outside the
order fragment of \cref{lem:positions}, the order on powers together
with $\widehat B_\eta$ would define a map $p^n\mapsto p^{f(n)}$ as
in \cref{lem:positions}\iref{it:pos-fun}. Combined with $V_p$, this
map would define multiplication, contrary to tameness. We can therefore
use \cref{lem:positions} to define $\widehat B_\eta$ in~$\Bu_p$.
Taking $w_{y_i}=V_p(y_i)$ completes the disjunct for $\eta$, and the
finite disjunction defines $\mathcal R$ in~$\Bu_p$.

In each case the same structure works for every reduced relation,
so we obtain a definition of $R$ there by reversing the substitutions
and combining the contributions.
\end{proof}

When the prime is marked only by powers, the construction uses $M_p$
to add indices. We can dispense with this operation if the remaining
predicates on indices belong to the order fragment. The next lemma
gives an effective test and identifies what becomes definable if it fails.

\begin{lemma}[Order test]\label[lemma]{lem:ordertest}
Suppose that the reduction of $R$ in \cref{prop:tame} marks $p$ only
by powers and marks no other prime. For every reduced relation $\mathcal R$,
every choice $\eta$ of the bounded or truncated exponents away from
$p$ and every tuple $\bar k$ of truncated free exponents at $p$, put
\[
 B_{\eta,\bar k}(\bar n)=B_\eta(\bar k,\bar n).
\]
The predicates $B_{\eta,\bar k}$ are effectively Presburger, and
$(\D,+,R)$ defines each $\widehat B_{\eta,\bar k}$. The following
test is effective.
\begin{enumerate}[(a)]
\item If all $B_{\eta,\bar k}$ belong to the order fragment, one can
compute a definition of $R$ in $\Pw_p$.
\item If any $B_{\eta,\bar k}$ lies outside the order fragment, then
$(\D,+,R)$ defines $\Gamma_p(f)$
for a Presburger function $f$ of unbounded excess.
\end{enumerate}
\end{lemma}

\begin{proof}
Presburger arithmetic computes all the bounds, and substituting the
chosen exponents in $\beta$ gives $B_{\eta,\bar k}$. To define the
lifted predicate we use the fixed multipliers $c_r$ introduced above.
Given a tuple $(w_{z_j})_j$ of powers of $p$, evaluate $\mathcal R$ at
the free coordinates $c_{y_i}p^{k_i}$ and the smooth coordinates
$c_{z_j}w_{z_j}$. This defines $\widehat B_{\eta,\bar k}$ from $R$
and addition, since both $\mathcal R$ and $p^\N$ are available there.

A predicate with no remaining arguments is simply a truth constant,
and for every other predicate \cref{lem:positions} decides membership
in the order fragment. If all pass the test, we can substitute the
resulting $\Pw_p$-formulas in the reconstruction from \cref{prop:tame}.
If one fails, we use the isomorphism between the ordered set of indices
and the ordered powers of $p$ given by $n\mapsto p^n$. Transporting the
definition from \cref{lem:positions}\iref{it:pos-fun} along this
isomorphism gives the required graph using only order, $p^\N$ and
the corresponding $\widehat B_{\eta,\bar k}$.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

We first prove that bounded section counts imply tameness, using
Dirichlet's theorem as our only input on the distribution of primes.
This gives a direct proof of tameness for the Büchi structure. With
the help of a separate argument for the power structure, we can then
give the decision procedure and complete the proofs of the main theorems.

\subsection{Local obstructions}

To distinguish two sections of a unary set $B$, we look for an integer
in $B$ with the smaller residue such that adding the difference between
the residues takes it outside $B$. The quotient stays the same and
therefore witnesses the difference between the sections. For the sets
we consider, the original integer can be taken to be a prime power.
We begin by showing how to prescribe exponents in the factorisation
of its translate while retaining the freedom to choose the prime in a
given residue class.

\begin{lemma}[Prescribing exponents]\label[lemma]{lem:prescribe}
Let $e,\delta\ge1$, let $a$ be coprime to $M\ge1$ and let $L$ be a finite
set of primes. For any list $k_1,\ldots,k_t$ of positive integers there are
distinct primes $\ell_1,\ldots,\ell_t$ outside $L$ such that infinitely many
primes $q\equiv a\pmod M$ satisfy
\[
                 \nu_{\ell_i}(q^e+\delta)=k_i\qquad(1\le i\le t).
\]
\end{lemma}

\begin{proof}
Each refinement of the given reduced residue class will prescribe one
more exponent. For an exponent $k$, put
$W=M e\delta\prod_{p\in L}p$ and $z=\delta W$. Any prime divisor
$\ell$ of $1+z^{e-1}W>1$ is coprime to $W$, hence also to $ez$,
and $\ell$ divides $z^e+\delta=\delta(1+z^{e-1}W)$. To control
the exact exponent, observe that whenever
$\ell^j\mid z^e+\delta$ for $j\ge1$ we have
\[
  \frac{(z+u\ell^j)^e+\delta}{\ell^j}
   \equiv \frac{z^e+\delta}{\ell^j}+u e z^{e-1}\pmod\ell .
\]
The coefficient of $u$ is a unit, so we can choose $u$ to make the
residue zero for $j<k$ and one for $j=k$. Replacing $z$ by $z+u\ell^j$
at each step gives a class of units modulo $\ell^{k+1}$ on which the
exponent is exactly~$k$.

Since $\ell\nmid M$, the Chinese remainder theorem lets us combine this
class with the original one to obtain a reduced class modulo $M\ell^{k+1}$.
We carry this modulus forward and add $\ell$ to $L$ so that the next
exponent will be imposed at a different prime. After the last refinement,
Dirichlet's theorem supplies infinitely many primes in the resulting class.
\end{proof}

\begin{lemma}[Separating sections]\label[lemma]{lem:separate}
Let $B\subseteq\D$ and $e\ge1$. Suppose that for every $\delta\ge1$ and
every reduced residue class there is a prime $q$ in that class with
\[
                         q^e\in B,\qquad q^e+\delta\notin B.
\]
For each $m\ge2$ the distinct residues of $e$-th powers of units modulo
$m$ give pairwise distinct sections of $B$. In particular,
$s_B(m)\to\infty$ as $m\to\infty$.
\end{lemma}

\begin{proof}
Given two such residues $0\le r<s<m$, choose $a$ coprime to $m$ with
$r\equiv a^e\pmod m$. The hypothesis supplies a prime $q\equiv a\pmod m$
for the shift $\delta=s-r$. The quotient $u=(q^e-r)/m$ then belongs
to $B_{m,r}$, whereas $mu+s=q^e+\delta$ shows that $u\notin B_{m,s}$.

It remains to see that the number of available residues tends to infinity.
Fix $h\ge1$, put $H=h^e$ and take $m>(1+(h-1)H!)^e$. If some prime
$\ell>H$ divides $m$, we can lift $1,\ldots,h$ modulo $\ell$ to units
modulo $m$ by imposing residue $1$ at the other prime divisors of $m$.
Their $e$-th powers are distinct already modulo $\ell$. If there is no
such prime divisor, $1+iH!$ is a unit modulo $m$ for $0\le i<h$,
and the $e$-th powers of these integers are distinct and less than $m$.
In either case we obtain $s_B(m)\ge h$.
\end{proof}

\begin{lemma}[Sections of prime powers]\label[lemma]{lem:ppsections}
For every finite set $S$ of primes and every nonempty $J\subseteq\D$,
we have $s_{\cP_S(J)}(m)\to\infty$ as $m\to\infty$.
\end{lemma}

\begin{proof}
Fix $e\in J$. Given a shift $\delta\ge1$ and a reduced residue class,
apply \cref{lem:prescribe} with the list $(1,1)$ to find a prime $q$
in that class outside $S$ such that $q^e+\delta$ has at least two
distinct prime divisors. Since $q^e$ belongs to $\cP_S(J)$ but its
translate cannot be a prime power, \cref{lem:separate} gives the result.
\end{proof}

For a general unary Skolem set we can arrange the same separation by
testing membership at a fixed multiple of the argument and, if necessary,
reversing the truth value. The locations of the resulting changes will
also be important in \cref{app:periods}.

\begin{lemma}[Changes at prime powers]\label[lemma]{lem:shiftwitness}
Let $A$ be a unary Skolem set over $S$ taking both truth values on
$\D_S$. Then $(\D,+,A)$ defines a set $B$ for which some $e\ge1$
satisfies the hypothesis of \cref{lem:separate}.
\end{lemma}

\begin{proof}
Consider the cells and threshold $T$ in the normal form of
\cref{lem:normal} for $A$. Write $\varepsilon$ for the truth value of
this form when all named exponents are zero and each nonempty cell contains
the exponents of at least $T$ outside primes, with empty cells contributing
zero.

Since both truth values occur, we may choose $x\in\D_S$ with
$A(x)\ne\varepsilon$ and write $x=cp^e$ with $p$ prime, $e>0$ and
$p\nmid c$. As $c$ is fixed, the set
\[
   B=\{n\in\D:cn\in\D_S\ \text{and}\ A(cn)\ne\varepsilon\}
\]
is definable in $(\D,+,A)$. For every prime $q\notin S\cup\supp(c)$,
exchanging $p$ and $q$ fixes all named primes and sends $x$ to $cq^e$,
so $q^e\in B$.

To control the translate, fix a shift $\delta\ge1$ and a reduced residue
class. Choose one exponent from each nonempty cell and list each chosen
exponent $T$ times. Applying \cref{lem:prescribe} with $L=S\cup\supp(c)$
gives a prime $q$ in the required class outside $L$ for which
$q^e+\delta$ has the listed exponents at distinct primes outside $L$.
Multiplication by $c$ leaves these exponents unchanged, so whenever
$c(q^e+\delta)\in\D_S$ the normal form has value $\varepsilon$.
Since in all other cases the domain condition in the definition of
$B$ fails, we conclude that $q^e+\delta\notin B$.
\end{proof}

\begin{lemma}[A progression of indices]\label[lemma]{lem:progression}
For a Presburger function $f\colon\N\to\N$ of unbounded excess,
there are integers $0<a<c$ and $0<b<d$ such that
$f(b+ai)=d+ci$ for all $i\in\N$.
\end{lemma}

\begin{proof}
In a quantifier-free definition of the graph of $f$, let $L$ be a common
modulus for the congruences. Whenever $f(n)\ge L$, the pairs $(n,f(n))$
and $(n,f(n)-L)$ agree on all congruences. Since only the first pair
lies on the graph, some inequality must distinguish them. The distance
from its linear form at the first pair to the threshold is at most $L$
times the absolute value of the output coefficient. Thus each inequality
allows only finitely many integer offsets from its threshold, and for
every such input we have $Df(n)=un+v$ for one of finitely many integer
triples with $D>0$.

For at least one such triple the excess $f(n)-n$ is unbounded above on
the corresponding inputs, which forces $u>D$. These inputs form a
Presburger set and hence are ultimately periodic. We can therefore choose
$b>0$ in the periodic tail with $d=f(b)>b$ and take $a$ to be a positive
period of that tail. Along the resulting progression the output increases
at each step by $c=f(b+a)-f(b)=ua/D$, which exceeds $a$.
\end{proof}

\begin{proposition}[Bounded sections imply tameness]\label[proposition]{prop:localtame}
Let $R_1,\dots,R_n$ be relations on $\D$ whose numbers of sections are
bounded on a common infinite set of moduli. Then $(\D,+,R_1,\dots,R_n)$
is tame and defines no $\Gamma_p(f)$ with $p$ prime and $f$ a Presburger
function of unbounded excess.
\end{proposition}

\begin{proof}
By \cref{lem:sections}\iref{it:sec-def}, the section counts of every
relation definable in the expansion are bounded on the same set of
moduli. Part~\iref{it:sec-powers} thus rules out defining the sets of
powers of two distinct primes simultaneously. Nor can the
expansion define a unary Skolem set over $S$ taking both truth values on
$\D_S$, since this would give a definable set $B$ with $s_B(m)\to\infty$
by \cref{lem:shiftwitness,lem:separate}. Together these two exclusions
give tameness.

To exclude the graphs in the statement, observe that \cref{lem:progression}
provides for each such $\Gamma_p(f)$ precisely the progression required
by \cref{lem:sections}\iref{it:sec-map}. Its section counts therefore
tend to infinity, whether or not the expansion defines $V_p$.
\end{proof}

In particular, if a unary Skolem set $A$ over $S$ takes both truth
values on $\D_S$, then $s_A(m)\to\infty$ regardless of its behaviour
off $\D_S$. Otherwise there would be an infinite set of moduli on which
$s_A$ is bounded, and the proposition would make $(\D,+,A)$ tame.

\subsection{A common target and the decision procedure}\label{sec:classify}

By establishing tameness directly for both target structures we can
analyse the classification algorithm and prove uniqueness of the prime
without appealing to the decision procedures for their theories.

\begin{lemma}[The Büchi target]\label[lemma]{lem:valauto}
Every relation definable in $\Bu_p$ is effectively $p$-automatic, and
$\Bu_p$ is tame.
\end{lemma}
\begin{proof}
To recognise the graph $y=V_p(x)$, an automaton reads the common
low zero digits of $x,y$ until it encounters the first nonzero digit
of $x$. At that position it requires a $1$ in $y$ and thereafter
only zeros in $y$, rejecting any input in which $x$
has no nonzero digit. Since a finite carry suffices for addition,
the usual automata constructions now give the first
assertion~\cite{BruyereHMV94}. Positivity is a regular constraint,
and in handling existential quantification we allow for the possibility
that the witness has more digits than the input. To do so, after
projecting away its digit track we allow any finite continuation by
zeros on the retained tracks.

To see how automaticity gives tameness, consider a deterministic
automaton in base $b$. Its state after the first $k$ digit columns
determines the entire section modulo $b^k$, because the remaining
columns encode the quotient tuple. The number of states of the
automaton for $V_p$ thus bounds its section counts uniformly along
$p^k$, and tameness follows from \cref{prop:localtame}.
\end{proof}

For the power structure we appeal to \cref{prop:powertame}, which shows
that adjoining arbitrary relations supported on tuples of powers of $p$
gives a tame expansion in which the valuation $V_p$ is undefinable.
This applies in particular to $\Po_p$ and $\Pw_p$.

\begin{proposition}[A common target]\label[proposition]{prop:common}
Suppose that $\Mm$ is a tame expansion of $(\D,+)$. If every Skolem relation
definable in $\Mm$ is Presburger, any target suffices for all these relations.
Otherwise there is a prime $p$ such that $\Mm$ defines $p^\N$, and
\[
 \K(\Mm)\subseteq
 \begin{cases}
    \K(\Bu_p)&\text{if $\Mm$ defines $V_p$,}\\
    \K(\Po_p)&\text{otherwise.}
 \end{cases}
\]
\end{proposition}
\begin{proof}
Apply \cref{prop:tame} separately to each Skolem relation $R$ definable
in $\Mm$. If all these relations are Presburger the conclusion follows
at once. Otherwise each non-Presburger member yields a power predicate,
and tameness forces all these predicates to concern the same prime $p$.
If $\Mm$ does not define $V_p$, this already settles the choice of
target, since no valuation mark is possible and each relation is
therefore definable in $\Po_p$.

Suppose instead that $\Mm$ defines $V_p$. Even when a member $R$ has
only a powers mark, $\Mm$ defines each lifted predicate in
\cref{lem:ordertest}. A failure of the order test would give
\condition{G} and hence multiplication by
\cref{lem:positions}\iref{it:pos-mult}. As multiplication defines the
primes, we would then have \condition{U} with $S=\varnothing$,
contradicting tameness. The test therefore yields a definition of $R$
in $\Pw_p$ and hence in $\Bu_p$, the same target that \cref{prop:tame}
gives directly for members with a valuation mark.
\end{proof}

\begin{proposition}[Uniqueness of the prime]\label[proposition]{prop:unique}
Let $R$ be a non-Presburger Skolem relation for which $(\D,+,R)$ is tame.
There is a unique prime $p$ such that $(\D,+,R)$ defines $p^\N$.
It belongs to every finite set of primes over which $R$ is Skolem.
Every target defining $R$ is at this prime.
\end{proposition}
\begin{proof}
For any presentation over $S$, \cref{prop:tame} gives a mark at some
prime $p\in S$ and a definition of $p^\N$ from $R$ and addition.
Since tameness allows only one such predicate, the same $p$ must occur
in every presentation. Moreover, a target at $q$ defining $R$ would
define both $p^\N$ and $q^\N$, so the tameness of the target forces
$q=p$ as well.
\end{proof}

\begin{proposition}[Effective classification]\label[proposition]{prop:algorithm}
Given a finite list of Skolem formulas, one can decide whether its expansion
of addition is tame. If it is, one can compute definitions of all entries
in a common target and decide which entries are Presburger.
\end{proposition}
\begin{proof}
Until we compare the marks, we can work separately with the primes named
in each input. In particular, the first two steps require no assumption
of tameness, since \cref{prop:patternalgorithm} checks exactly the
property needed to carry out the reduction.
\begin{enumerate}[(1)]
\item Compute the normal forms and reject the list if the equality
pattern test of \cref{prop:patternalgorithm} fails. Otherwise compute
the coefficients $h_\pi$ by finite inversion and list their possible
nonzero values, retaining the equalities of $\pi$ in every contribution
$R_{\pi,v}$.
\item In each contribution consider the pairs of coordinates that lie
in a common block of $\pi$ other than the unit block. At every named
prime, test the difference between the exponents in both orders.
An unbounded difference in either direction warrants rejection by
\cref{lem:reduced,lem:positions}. If all differences are bounded,
compute bounds and form the finitely many reduced relations of
\cref{lem:reduced}(b).
\item Compute both kinds of marks by \cref{lem:marks} and compare them
across the list. Reject if two distinct primes are marked anywhere in
the list, since this gives \condition{P}. Compute Presburger definitions
for all unmarked entries, so that if no entry has a mark we can take
either target at $2$. If a single prime $p$ is marked and all its
marks are by powers, compute definitions of all entries in $\Po_p$.
\item When there is a valuation mark at $p$, test every predicate
$B_\eta$ in the reconstruction of \cref{prop:tame} for membership in
the order fragment. Reject if any test fails, since the list supplies
both $V_p$ and the lifted predicate in question and would therefore
give \condition{G}. If all tests succeed, compute the definitions
in $\Bu_p$.
\end{enumerate}
The boundedness tests are Presburger sentences, so we can decide whether
a bound exists before searching for one. The reconstruction itself uses
only finite substitutions, Boolean operations and quantification in the
indicated language.

To verify the decision, observe that if the expansion is tame,
\cref{cor:pattern,prop:tame,prop:common} and the argument of step~(4)
rule out every rejection. Conversely, successful reconstruction places
the entire list in a tame target, so its expansion is tame as well.
The marks also identify the Presburger entries. Step~(3) provides
Presburger definitions for unmarked entries, while each marked entry
defines $p^\N$ over addition by \cref{lem:marks} and hence cannot be
Presburger, since $p^\N$ is not ultimately periodic.
\end{proof}

\subsection{Decidability and the case without parameters}

\begin{proof}[Proof of \cref{thm:main}]
If the theory of $\Mm=(\D,+,R_1,\ldots,R_n)$ is decidable, neither
obstruction to tameness can occur. Indeed, \condition{U} would give
multiplication by \cref{thm:unary}, while \condition{P} would give
undecidability by \cref{lem:powers}(c). To deduce that $\Mm$ is tame
we could equally use the weaker argument of \cref{rem:fallback}.

When $\Mm$ is tame, \cref{prop:common} applies to all the $R_i$ at once,
giving definitions in a common target. These definitions in turn allow
us to translate each sentence about the list by substitution into the
language of the target, whose theory is decidable.
\Cref{prop:algorithm,prop:unique} give the effectiveness and uniqueness
assertions, since tameness passes to reducts.
\end{proof}

\begin{proof}[Proof of \cref{thm:undec}]
In an arbitrary expansion, \condition{U} gives multiplication by
\cref{thm:unary}, as does \condition{G} by
\cref{lem:positions}\iref{it:pos-mult}. Conversely, multiplication
defines the primes, which witness \condition{U}, and both $V_p$ and
squaring on $p^\N$, which witness \condition{G} with $f(n)=2n$.

For a finite list of Skolem relations, \cref{thm:main} now identifies
undecidability of the theory with the presence of \condition{U} or
\condition{P}. Since multiplication defines every $p^\N$, the first
condition implies the second, proving the criterion.
\end{proof}

\begin{proof}[Proof of \cref{thm:paramfree}]
We can deduce tameness either from the section bound or from decidability.
Under \iref{it:pf-sec}, applying \cref{prop:localtame} to the single
relation $R$ gives tameness of $(\D,+,R)$, while under \iref{it:pf-dec}
the same conclusion follows because every expansion with decidable
theory is tame.
In either case we may apply \cref{cor:pattern} with
$S=\varnothing$. Since $u_S(x)=x$ and the tuple of named exponents
is empty, each $f_\rho$ has a constant truth value. For each accepting
partition of $1,x_1,\dots,x_d$ we form the conjunction that equates
entries in the same block and separates entries in different blocks.
Taking the disjunction over these partitions gives \iref{it:pf-eq}.
\Cref{prop:patternalgorithm} decides whether such a description exists
and computes it whenever it does.

Conversely, \iref{it:pf-eq} gives \iref{it:pf-dec} by substitution into
Presburger arithmetic and \iref{it:pf-aut} in every base, since an
automaton can check positivity, equality and equality to $1$ in parallel.
The state argument in \cref{lem:valauto} then gives \iref{it:pf-sec}
from \iref{it:pf-aut}.

Suppose now that the equivalent conditions fail. If \condition{U} holds,
\cref{thm:unary} gives multiplication and hence all power predicates.
Otherwise at most finitely many primes can lack a definable power
predicate. Indeed, if there were infinitely many such primes, the
hypotheses of \cref{thm:equality,cor:pattern} would hold, and repeating
the argument with $S=\varnothing$ would give \iref{it:pf-eq}, a
contradiction.

In arity one we can say more, since $R\setminus\{1\}$ must be a nonempty
proper subset of $\D_\varnothing=\D\setminus\{1\}$. Otherwise membership
in $R$ would depend only on $x_1=1$, contrary to our assumption.
Thus \cref{thm:unary} gives multiplication in this case.
\end{proof}

\begin{proposition}[Sharp stabilisation bound]\label[proposition]{prop:sharp}
Let $R\subseteq\D^d$ be a parameter-free Skolem relation.
Either $s_R(m)\to\infty$
or the sets of sections are increasing under inclusion for $m\ge2$
and constant from $m=d+2$ onwards. In the latter case
\[
 s_R(m)=s_R(\min\{m,d+2\})\le (d+2)^d \qquad (m\ge2).
\]
These stabilised counts and the earlier ones are computable from the defining formula,
and the threshold $d+2$ is sharp for every $d\ge1$.
\end{proposition}

\begin{proof}
If \iref{it:pf-sec} of \cref{thm:paramfree} fails, then for each fixed
$K$ only finitely many moduli can satisfy $s_R(m)\le K$, which gives
divergence. In the other case we use the equality description from
\iref{it:pf-eq}. For $x_i=mu_i+r_i$ with $0\le r_i<m$ we have
\[
 x_i=a\iff (u_i=0\ \land\ r_i=a)\quad(a=0,1),\qquad
 x_i=x_j\iff (u_i=u_j\ \land\ r_i=r_j).
\]
Here the test at zero excludes tuples outside $\D^d$. Since the tests
depend only on equalities, keeping the same residues at a larger modulus
preserves the section. Moreover, if we fix $0$ and $1$ and relabel the
other distinct residues injectively by elements of $\{2,\dots,d+1\}$,
all tests still have the same outcomes. Thus every section already
occurs at modulus $d+2$. Applying the same relabelling to quotient
values shows that two sections agree precisely when they agree on
$\{0,\dots,d+1\}^d$, giving an exact finite computation of $s_R(m)$.

To see that the threshold is sharp, let $d\ge1$ and require
$1,x_1,\dots,x_d$ to be pairwise distinct. At modulus $d+2$ the
residues $(2,\dots,d+1)$ give the whole of $\N^d$ as a section,
whereas at $d+1$ no section even contains the zero tuple. Indeed, only
$d-1$ residues avoid both $0$ and $1$, so $s_R(d+1)<s_R(d+2)$ by the
inclusion just proved.
\end{proof}

\subsection{Automaticity and the moduli of bounded section counts}
\begin{proof}[Proof of \cref{cor:local}]
Suppose first that $s_R$ is bounded on an infinite set of moduli, so that
\cref{prop:localtame} gives tameness of $(\D,+,R)$. If there is no mark
or there is a valuation mark, \cref{prop:tame} gives a Büchi definition
directly. If only powers are marked, a failure of the order test in
\cref{lem:ordertest} would give a graph excluded by \cref{prop:localtame}.
The test must therefore succeed, giving a definition even in $\Pw_p$.
Conversely, \cref{lem:valauto} turns a Büchi definition into an automaton,
and the state argument in its proof gives the required section bound
for any automatic relation.

To decide the three equivalent conditions, we run the algorithm of
\cref{prop:algorithm} and, if it succeeds with only a powers mark,
apply \cref{lem:ordertest} as well. Failure of either required test
rules out boundedness on every infinite set of moduli, so for each $K$
only finitely many moduli satisfy $s_R(m)\le K$. This proves divergence.

It remains to determine the possible moduli and bases when $R$ is
automatic and non-Presburger. By \cref{prop:unique} there is a unique
prime $p$ for which $(\D,+,R)$ defines $p^\N$. If $s_R$ is bounded on
$\mathcal I$, the same holds for $s_{p^\N}$ by
\cref{lem:sections}\iref{it:sec-def}, so \eqref{eq:powerbound}
bounds $u_p(m)$ uniformly for $m\in\mathcal I$.

For the converse, take a deterministic base-$p$ automaton for $R$ with
state set $Q$. Given $m=p^a u$ with $p\nmid u$, write each residue
vector uniquely as $\bar r=p^a\bar s+\bar t$, where $0\le s_i<u$ and
$0\le t_i<p^a$. This splits the input into two parts according to
the identity
\[
        m\bar x+\bar r=p^a(u\bar x+\bar s)+\bar t .
\]
The first $a$ digit columns depend only on $\bar t$ and leave the
automaton in a state $q\in Q$,
which is the initial state if $a=0$. The remaining computation reads
$u\bar x+\bar s$ from $q$. Since the automaton checks positivity and
allows high zero padding, this description also covers zero coordinates.
For the given modulus, the pair $(q,\bar s)$ thus determines the entire
section, giving in arity $d$ the bound
\[
                    s_R(m)\le |Q|\,u_p(m)^d .
\]
This bound proves the converse without any assumption on how
$\mathcal I$ is given.

Finally, if $R$ is $b$-automatic, the section counts are bounded along
the moduli $b^n$, so the $p$-free parts $u_p(b)^n$ of these moduli
must be bounded as well.
This forces $b=p^j$ for some $j\ge1$. Conversely, since a base-$p^j$
digit represents a block of $j$ base-$p$ digits, we can simulate the
corresponding $j$ steps of the given automaton to recognise $R$ in
base $p^j$.
\end{proof}

\subparagraph*{An example where the two tests differ.}
Take $R=M_p$ over $S=\{p\}$. Since its indicator vanishes unless every
outside part equals $1$, only the partition with a single block containing
$0$ and all three coordinates contributes. There are consequently no
differences to test outside the unit block. All three coordinates are
smooth, leaving just the condition $i+j=k$ on their exponents. This
marks $p$ by powers, and since no free coordinate remains to give a
valuation mark, the decision procedure succeeds in $\Po_p$.

Success in the order test of \cref{lem:ordertest} would give a
definition of $M_p$ in $\Pw_p$ and hence in $\Bu_p$. To see why
this is impossible, identify the first two arguments to obtain the graph
$p^n\mapsto p^{2n}$. Its section counts tend to infinity by
\cref{lem:sections}\iref{it:sec-map}, whereas a Büchi definition would
bound them along $p^a$. Thus the order test fails, and the same argument
shows that no base makes $M_p$ automatic.

\subsection{Intersections and compatible families}
\begin{proof}[Proof of \cref{thm:families}]
We begin with the intersections in \iref{it:meet}. At distinct primes,
\cref{prop:unique} excludes every non-Presburger Skolem relation from the
intersection, while all Presburger members belong to both families.
Now suppose $R$ belongs to both families at the same prime $p$. If $R$
is Presburger, it is already definable in $\Pw_p$. Otherwise its unique
marked prime is $p$, and a valuation mark would define $V_p$ in $\Po_p$,
contrary to \cref{prop:powertame}. We are thus left with only a powers
mark. Since $R$ is definable in $\Bu_p$, its section counts are bounded
along the powers of $p$. By \cref{prop:localtame} this excludes the
graph in alternative~(b) of \cref{lem:ordertest}, so alternative~(a)
gives a definition of $R$ in $\Pw_p$. The reverse inclusion follows
because both targets at $p$ define $p^\N$.

For \iref{it:lists}, compatibility implies the pair condition, and
a common target gives compatibility by substitution. It therefore
suffices to find a common target assuming that every pair gives a
decidable theory. Any target will do if all members are Presburger, so
suppose we can choose a non-Presburger member $R$. By \cref{thm:main}
each pair containing $R$ has a common target, necessarily at the prime
$p$ determined by $R$.

If neither family at $p$ contained every member, we could choose one
member outside $\K(\Bu_p)$ and one outside $\K(\Po_p)$. Both would
be non-Presburger, and pairing each with $R$ would force both to have
prime $p$. Taken together they would then need a common target at $p$,
yet our choices exclude both possibilities. This argument applies even
when $F$ is infinite.

For \iref{it:maximal}, the graph of $V_p$ belongs to $\K(\Bu_p)$ and
lies outside $\K(\Po_p)$, while the preceding example places $M_p$ in
$\K(\Po_p)$ and outside $\K(\Bu_p)$. Each defines $p^\N$ over addition,
the first by taking fixed points and the second by projection. Neither
can therefore belong to a family at a different prime. The families
are thus pairwise incomparable and, by \iref{it:lists}, are precisely
the maximal compatible sets.

Finally, to decide membership at a specified prime, we use
\cref{prop:algorithm} together with the order test of \cref{lem:ordertest}.
Rejection by the classification algorithm excludes all three structures,
whereas a Presburger result allows all three. In the remaining cases
the specified prime must be the unique marked prime. A valuation mark
allows only $\Bu_p$. With a powers mark alone the relation is always
definable in $\Po_p$, and it is also definable in $\Bu_p$ and $\Pw_p$
precisely when the order test succeeds.
When the algorithm rejects a finite list, we test all pairs of entries,
including repetitions, since \iref{it:lists} guarantees that at least
one pair will be rejected.
\end{proof}

\begin{proof}[Proof of \cref{cor:transfer}]
Substituting the definitions of finitely many relations into sentences
about them gives a decision procedure whenever the ambient structure
is decidable. Hence \cref{thm:families}\iref{it:lists} gives a common
target for $\K(\Mm)$, and \cref{thm:paramfree} identifies its
parameter-free Skolem members.
\end{proof}

\subsection{Transferring relations by their unary sets}\label{sec:containment}
\begin{proof}[Proof of \cref{thm:containment}]
We begin on $\D$. Since $b^\N$ is $b$-automatic, its section counts
are bounded along the powers of the base, and \cref{prop:localtame}
makes $\Pw_b$ tame. As both \condition{U} and \condition{P} concern
only unary sets, either obstruction would transfer under the containment
hypothesis. Thus $\Mm$ is tame as well.

Consider $R\in\K(\Mm)$. Since the conclusion is immediate when $R$
is Presburger, we may assume that the reduction in \cref{prop:tame}
gives a marked prime $p$. Now \cref{lem:marks} makes $p^\N$ definable
in $\Mm$ and hence, by unary containment, in $\Pw_b$. Its section
counts are therefore bounded along $b^n$ by
\cref{lem:sections}\iref{it:sec-def}.
As in the proof of \cref{cor:local}, \eqref{eq:powerbound} now forces
$b=p^a$ with $a\ge1$.

For such a base, $\Pw_b$ and $\Pw_p$ define the same relations. In one
direction, $p^\N$ is the union of the $a$ fixed multiples $p^i b^\N$
with $0\le i<a$. In the other, if $a>1$, the powers of $b$ are precisely
the powers of $p$ congruent to $1$ modulo $p^a-1$. Indeed, reducing the
exponent modulo $a$ leaves only the zero remainder as a possibility,
since $0<p^i-1<p^a-1$ for $0<i<a$. For $a=1$ the two predicates coincide.

\emph{Excluding the valuation.}
If $\Mm$ defined $V_p$, it could recognise the unary set of $x$ with
even $\nu_p(x)$ by testing $V_p(x)\equiv1\pmod{p+1}$. Unary containment
would then give the same parity test in $\Pw_p$. To see how this would
recover the valuation, apply \cref{lem:valuation} with $C=1$, $H=X_1$
and $x\sim y$ expressing that $x$ and $y$ agree on the parity test.
Every level occurs in $H$, including level zero, and the test always
distinguishes consecutive levels. It would follow that $\Pw_p$ defines
$V_p$, contrary to \cref{prop:powertame}. Thus the reduction of $R$
marks the prime only by powers.

\emph{Coding an ordered tuple by its sum.}
The remaining task is to transfer predicates on tuples of powers using
only the hypothesis about unary sets. Consider any $\Mm$-definable
$A\subseteq(p^\N)^r$ with $r\ge1$. Fix the equality classes of the $r$
coordinates and order the classes by increasing value. Equivalently,
fix a surjection $\tau\colon\{1,\ldots,r\}\to\{1,\ldots,t\}$ for which
$\tau(i)$ gives the rank of coordinate $i$ among the distinct entries.
The set
\[
 T_\tau=\{w_1+\dots+w_t : w_1<\dots<w_t,\
             (w_{\tau(1)},\ldots,w_{\tau(r)})\in A\}
\]
is unary and definable in $\Mm$, hence in $\Pw_p$. Because we use
each distinct entry only once, the base-$p$ expansion of the sum has
digit $1$ exactly at the positions of the summands, even when $p=2$.
The sum therefore determines the ordered list of distinct entries,
which together with $\tau$ determines the entire tuple.

We can thus test in $\Pw_p$ whether a tuple belongs to $A$ by checking
that its entries are powers, that their relative ranks are as prescribed
and that the sum of the distinct entries belongs to $T_\tau$. Taking the finite
disjunction over the possible maps $\tau$ gives a definition of $A$.

Apply this observation to the predicates $\widehat B_{\eta,\bar k}$ of
\cref{lem:ordertest}. Each is definable from $R$ and addition and is
supported on tuples of powers, so it transfers to $\Pw_p$, with nullary
tests handled simply as truth constants. The rest of the reconstruction
uses only divisibility by fixed integers, equations with fixed multipliers
and first-order combinations, all available in $\Pw_p$. This gives the
desired definition of $R$ there and hence in $\Pw_b$.

Finally, suppose the hypothesis holds on $\N$ and take the positive
restriction $R_I$ of \cref{sec:prelim} for any fixed pattern of zero
coordinates. Every unary set definable in $(\D,+,R_I)$ is definable in
the original expansion on $\N$ by restricting quantifiers to positive
integers and inserting zeros. By hypothesis it has a definition from
$+$ and $b^\N$ on $\N$, which transfers to $\D$ by splitting off the
zero cases. We can therefore apply the result for positive integers to
each $R_I$ and combine the definitions on the finitely many faces.
\end{proof}

\section{Further questions}\label{sec:conclusion}
\subparagraph*{Multiplication in higher arity.}
Does every parameter-free Skolem relation outside the equality fragment
define multiplication over addition? \Cref{thm:paramfree} gives an
affirmative answer in arity one and yields the powers of cofinitely many
primes in every arity. Since the defining formula may depend on the
prime, any approach that uses a single formula for this family would
also have to establish uniformity.

\subparagraph*{Congruences in the input language.}
The companion paper allows ultimately periodic sets in the additive
language~\cite{Companion}. How would the classification change if we
allowed fixed congruences in the multiplicative input language here?
Such an extension already defines the primes congruent to $1$ modulo
$4$, for example, so the permutation argument of \cref{sec:equality}
no longer applies directly.

\subparagraph*{Fragments and complexity.}
For which lists of Skolem relations is the existential theory decidable
when the relations are supplied as atomic predicates, and can we recognise
such lists from their multiplicative definitions? For the full theory, what
bounds can we obtain on the running time of the classification algorithm
and on the lengths of the definitions it returns?

\section*{Status of the manuscript and AI methodology}
The main purpose of posting this preliminary draft is to establish a time stamp for the claims and results it contains. The authors supplied the initial ideas and directed the research. ChatGPT Astra 6.3 (OpenAI) developed virtually all the technical ideas and proofs, drafted the manuscript, wrote the Lean formalisation and assisted with several rounds of review and revision. Claude Opus 5.5 (Anthropic) refined the proofs and exposition, checked examples, compared the formal statements with those in the paper and extended the Lean proof of Theorem 3.
Human review is still preliminary. Lean has checked the proofs of the formalised results. The authors still need to verify the written arguments in detail and check that the formal statements faithfully capture the claims made here. They plan to complete these checks and revise the manuscript before submitting it for peer review.

\bibliography{skolem_revised}

\appendix

\section{The sieve lemma}\label[appendix]{app:sieve}

\begin{proof}[Proof of \cref{lem:sieve}]
The Chinese remainder theorem settles the case $W=\varnothing$, so
suppose that $W\ne\varnothing$ and let $P_0$ be the product of the moduli
of the prescribed classes. For each prime $p\notin Q$, write $\omega(p)$
for the number of distinct residues $-w\bmod p^2$ as $w\in W$ varies.
By hypothesis $\omega(p)<p^2$, and we also have $\omega(p)\le|W|$.
If we fix $L\ge\max(Q\cup\{1\})$ and impose only the conditions at
primes $p\le L$, the Chinese remainder theorem gives a union of residue
classes modulo $P_0\prod_{p\le L,p\notin Q}p^2$ of density
\[
\delta_L=P_0^{-1}\prod_{p\le L,\ p\notin Q}\Big(1-\frac{\omega(p)}{p^2}\Big)\ \ge\ \delta_\infty=P_0^{-1}\prod_{p\notin Q}\Big(1-\frac{\omega(p)}{p^2}\Big)>0,
\]
where $\delta_\infty>0$ follows from the positivity of each factor
and the bound $\sum_p\omega(p)/p^2\le|W|\sum_pp^{-2}<\infty$.

We can now estimate how many integers the remaining primes exclude.
Among the integers $1\le t\le X$, the number for which $p^2\mid t+w$
for some $w\in W$ and some prime $p>L$ is at most
\[
\sum_{w\in W}\ \sum_{L<p\le\sqrt{X+w}}\Big(\frac X{p^2}+1\Big)\ \le\ |W|\,X\sum_{p>L}p^{-2}+|W|\sqrt{X+\max W}.
\]
If we choose $L$ so that $|W|\sum_{p>L}p^{-2}<\delta_\infty/2$,
then after these exclusions the number of $t\le X$ satisfying all
the conditions is at least $\delta_\infty X/2-O_L(\sqrt X+1)$.
This gives the required positive lower density, with lower bound
$\delta_\infty/2$.
\end{proof}

\section{Runs of consecutive primes}\label[appendix]{app:spacing}

Fix a finite set $S$ of primes, a nonempty $J\subseteq\D$ and an integer
$k\ge1$. A single estimate for the number of different gap patterns
will give both the exact spacing in \cref{lem:spacing} and the weaker
conclusion about order needed in \cref{app:runs}. Write $e=\min J$ and
fix $0<\eta\le1$. It will be important that the constants $c_1,c_2,\dots$
depend only on $k$, $S$ and $J$, although the threshold for the large
integer $X$ may also depend on $\eta$. Put $Y=\lfloor\eta X\rfloor$
and $H=\lceil8k\log X\rceil$.

We call a run $q_0<\dots<q_k$ of consecutive primes \emph{good} if
$q_0\in(X,X+Y]$, $q_k-q_0\le H$, no $q_i$ lies in $S$, and no element of $\cP_S(J)$ other than
$q_0^e,\dots,q_k^e$ lies in $[q_0^e,q_k^e]$. These conditions ensure
that $q_0^e<\dots<q_k^e$
is a run in~$\cP_S(J)$. To compare different runs we record the positions
of the primes relative to the first one in the \emph{offset vector}
$(q_1-q_0,\dots,q_k-q_0)\in[1,H]^k$.

\begin{lemma}[Many offset vectors]\label[lemma]{lem:offsets}
For large $X$, the offset vectors of the good runs form a set of at least $c_4H^k$ vectors, where
$c_4>0$ does not depend on~$\eta$.
\end{lemma}

\begin{proof}
\emph{Many short runs.}
By the prime number theorem the interval $(X,X+Y]$ contains
$(1+o(1))Y/\log X$ primes. All but the last $k$ start a run that
lies entirely in this interval. Since each gap between consecutive primes contributes to
the spans of at most $k$ such runs, the sum of the spans is at most
$kY$. We therefore lose at most $kY/H\le Y/(8\log X)$ runs by
discarding those of span greater than $H$.

To see how many of the remaining runs are good, observe that each
element of $\cP_S(J)$ other than an $e$-th power of a prime has the form
$q^j$ with $j\in J$ and $j>e$. Below $(2X)^e$ there are at most
$\sum_{j>e}\pi((2X)^{e/j})\ll X^{e/(e+1)}\log X$ such powers.
Their number is $o(Y/\log X)$, and each excludes at most $k+1$ runs.
Since all primes in $S$ lie below~$X$ for large $X$, we are left with
at least $c_1Y/\log X$ good runs, where $c_1>0$ is independent of~$\eta$.

\emph{Many offset vectors.}
To pass from runs to offset vectors, we first bound the number of
runs that can share a vector. For strictly increasing offsets
$0=h_0<h_1<\cdots<h_k\le H$, put $\bar h=(h_1,\dots,h_k)$,
$\Delta=\prod_{0\le i<j\le k}(h_j-h_i)$ and
$W(\bar h)=(\Delta/\varphi(\Delta))^{k+1}$, where $\varphi$ is Euler's
totient. We shall prove that
\[
 \#\{1\le n\le Y:X+n+h_i\text{ is prime for every }i\}
 \le c_2 W(\bar h)Y/(\log X)^{k+1}
\]
uniformly in the offsets, with $c_2$ independent of $\eta$.

For the sieve, put $r=k+1$, $R=Y^{1/4}$ and $z=R^{1/(4r)}$, and for each
prime $p$ let $\rho(p)$ count the distinct residues $-X-h_i$ modulo $p$.
If $\rho(p)=p$ for some prime, then $p\le r$ and the count is zero
whenever $X>r$. We may therefore exclude this case and put
$B_z=\prod_{p\le z}p$. Every $n$ counted above avoids all the specified
classes at primes $p\le z$, since $X+n+h_i>z$. For $d\mid B_z$, the
Chinese remainder theorem shows that the integers lying in a forbidden
class at every prime dividing $d$ occupy $\rho(d)=\prod_{p\mid d}\rho(p)$
classes modulo $d$. Their number in $[1,Y]$ thus differs from
$Y\rho(d)/d$ by at most $\rho(d)$.

This gives the remainder bound needed for Selberg's upper-bound
sieve~\cite[Chapter~3]{HalberstamR74}, which we use in the form of
\href{https://terrytao.wordpress.com/2015/01/21/254a-notes-4-some-sieve-theory/}{Tao's
254A, Notes~4, Theorem~30}. Writing $\tau_m(d)$ for the number of
ordered factorisations of $d$ into $m$ positive integers and setting
$g(d)=\prod_{p\mid d}\rho(p)/(p-\rho(p))$ for $d\mid B_z$, we obtain
the upper bound
\[
 \frac{Y}{\displaystyle\sum_{\substack{d\mid B_z\\ d\le R}}g(d)}
 +\sum_{\substack{d\mid B_z\\ d\le R^2}}\tau_3(d)\rho(d).
\]
Since every divisor $d$ in the second sum is squarefree, the inequality
$\tau_3(d)\rho(d)\le\tau_{3r}(d)$ bounds this sum by
$\sum_{d\le R^2}\tau_{3r}(d)\ll_r R^2(\log Y)^{3r-1}$, where the last
estimate follows by summing over the first $3r-1$ factors. To bound
the denominator from below, we first remove the restriction on the
size of the divisors and consider
\[
 G=\sum_{d\mid B_z}g(d)
   =\prod_{p\le z}(1-\rho(p)/p)^{-1}
   \gg_r \frac{(\log Y)^r}{W(\bar h)}.
\]
Indeed, $\rho(p)=r$ for $p\nmid\Delta$, so that
$1-\rho(p)/p\le(1-1/p)^r$ at these primes, and omitting the other
primes costs at most the factor $W(\bar h)$ in Mertens' product
estimate. To put back the restriction on the divisors, we use the
weighted mean of $\log d$, which satisfies
\[
 G^{-1}\sum_{d\mid B_z}g(d)\log d
 =\sum_{p\le z}\frac{\rho(p)\log p}{p}
 \le r\log z+O_r(1)=\tfrac14\log R+O_r(1)
\]
by Mertens' estimate for the sum over primes. The terms with $d\le R$
therefore contribute at least $G/2$ for large $Y$. Combining this with
the bound for the second sum gives the desired estimate, since
$\log Y\ge\tfrac12\log X$ for all sufficiently large $X$ depending
on $\eta$.

It remains to control the weights as the offsets vary. We use the
second-moment bound $\sum_{0<h_1<\cdots<h_k\le H}W(\bar h)^2\le c_3H^k$,
of the kind proved by Gallagher~\cite{Gallagher76}. To verify it, observe
that $\sum_{d\le kH}(d/\varphi(d))^a=O_{a,k}(H)$ for every $a>0$, as
one sees by expanding $(d/\varphi(d))^a$ over the squarefree divisors
of~$d$. We can bound $\Delta/\varphi(\Delta)$ by the product of the
factors $\delta/\varphi(\delta)$ over the individual differences
$\delta=h_j-h_i$. Applying Hölder's inequality to these $\binom{k+1}2$
factors now gives the bound, since each value of any fixed difference
occurs for at most $H^{k-1}$ vectors.

Let $\mathcal H$ be the set of offset vectors of good runs. Summing
the sieve estimate over this set and applying the Cauchy--Schwarz
inequality gives
\[
\frac{c_1Y}{\log X}\ \le\ \frac{c_2Y}{(\log X)^{k+1}}\sum_{\bar h\in\mathcal H}W(\bar h)\ \le\ \frac{c_2Y}{(\log X)^{k+1}}\,|\mathcal H|^{1/2}(c_3H^k)^{1/2},
\]
so $|\mathcal H|\ge c_4H^k$, since $H\asymp\log X$.
\end{proof}

\begin{proof}[Proof of \cref{lem:spacing}]
Since $1\in J$ and $e=1$, every good run is already a run in~$\cP_S(J)$.
Choose $L$ so that $(L+1)c_4/2>2^k$ and, given $u\ge1$, apply
\cref{lem:offsets} with $\eta=1$ and $X$ large in terms of $u$.
We first discard the vectors with some gap $h_i-h_{i-1}\le3kLu$,
where $h_0=0$. At most $3k^2LuH^{k-1}$ vectors are lost, leaving
a set $\mathcal H'$ of size at least $c_4H^k/2$.

To obtain equally spaced displacements, take $\bar\omega=u(1,\dots,k)$
and consider the $L+1$ translates $\mathcal H'+j\bar\omega$,
$0\le j\le L$. They all lie in $[1,2H]^k$ for large $X$, yet their
sizes sum to more than $(2H)^k$. Two translates must therefore meet,
and the difference of their indices gives an integer $1\le j\le L$
such that $\mathcal H'$ contains both $\bar h$ and
$\bar h'=\bar h+j\bar\omega$ for some $\bar h$. Choosing good runs
$a_0<\dots<a_k$ and $b_0<\dots<b_k$ with offset vectors $\bar h'$ and
$\bar h$, respectively, gives $(a_i-a_0)-(b_i-b_0)=h'_i-h_i=iju$
and $b_i-b_{i-1}=h_i-h_{i-1}>3kLu$ for $1\le i\le k$.
\end{proof}

The counter-machine argument in \cref{rem:fallback} requires arbitrary
orders of the displacements, even when $e>1$. We shall arrange the
desired order before taking $e$-th powers, leaving enough space between
the displacements for the order to survive this operation. We say that
$d_1,\dots,d_k$ \emph{realise} a permutation $\sigma$ of $\{1,\dots,k\}$
if $d_{\sigma(1)}<d_{\sigma(2)}<\dots<d_{\sigma(k)}$.

\begin{lemma}[Runs with prescribed order]\label[lemma]{lem:powerruns}
For every $k\ge1$ and every permutation $\sigma$ of $\{1,\dots,k\}$ there are runs $a_0<\dots<a_k$ and
$b_0<\dots<b_k$ in $\cP_S(J)$ such that writing $d_i=a_i-b_i$ for $0\le i\le k$, the differences
$d_1,\ldots,d_k$ realise $\sigma$, and every gap of the second run exceeds $2\max_{1\le i\le
k}|d_i-d_0|$.
\end{lemma}

\begin{proof}
This time we choose the direction of translation according to the
prescribed order, setting $s_0=0$, $s_i=\sigma^{-1}(i)$ for $1\le i\le k$
and $\bar s=(s_1,\dots,s_k)$. By \cref{lem:offsets}, the offset vectors
of good runs form a set $\mathcal H$ with $|\mathcal H|\ge c_4H^k$,
where $c_4$ is independent of~$\eta$. Since at most
$k(\gamma H+1)H^{k-1}$ vectors have a gap $h_i-h_{i-1}<\gamma H$,
we can choose $\gamma>0$ so small that the set $\mathcal H'$ of vectors
remaining in $\mathcal H$ after these deletions has at least $c_4H^k/2$
elements.

Choose an integer $M$ with $(M+1)c_4/2>3^k$ and $\epsilon>0$ with
$Mk\epsilon<\gamma/8$, and put $m=\lfloor\epsilon H\rfloor$. The
translates $\mathcal H'+jm\bar s$ for $0\le j\le M$ lie in $[0,2H]^k$
because $Mmk<H$. As this box has fewer than $3^kH^k$ points and the
sizes of the translates sum to more than $3^kH^k$, two translates
meet. We thus obtain $\bar h,\bar h'\in\mathcal H'$ and $1\le\tau\le M$
with $\bar h-\bar h'=\tau m\bar s$.

It remains to check the effect of taking powers. Let $a$ and $b$ be
the first primes of good runs with offset vectors $\bar h$ and
$\bar h'$, respectively, and set $d_i=(a+h_i)^e-(b+h'_i)^e$.
Applying the mean value theorem to each run gives
\[
\Big|\frac{d_i-d_0}{eX^{e-1}}-\tau ms_i\Big|\le2H\big((1+\eta+H/X)^{e-1}-1\big).
\]
Since all constants chosen so far are independent of $\eta$, we can
take $\eta$ small enough that the right-hand side is less than
$\epsilon H/8$ for large~$X$, and then take $X$ so large that
$m\ge\epsilon H/2$. For $e=1$ the right-hand side is identically~$0$.
The numbers $\tau ms_i$ are distinct multiples of $\tau m\ge\epsilon H/2$
in the order of the $s_i$. As the errors are smaller than $m/4$,
the $d_i$ realise~$\sigma$. The gap condition follows as well, since
$\max_i|d_i-d_0|<eX^{e-1}(Mkm+\epsilon H/8)<eX^{e-1}\gamma H/4$
whereas every gap of the second run is at least $eX^{e-1}\gamma H$.
\end{proof}

\section{Prescribed labels}\label[appendix]{app:labels}

We use the theorem of Green and Tao on linear equations in
primes~\cite[Main Theorem]{GreenT10}, made unconditional
by~\cite{GreenT12,GreenTZ12}, in the following form. Let
$\psi_1,\dots,\psi_t\colon\Z^d\to\Z$ be affine-linear forms with
nonzero, pairwise non-proportional linear parts. Suppose that for
every prime $p$ there is some $\bar x\in\Z^d$ with
$p\nmid\psi_i(\bar x)$ for all~$i$, and that all $\psi_i$ are
positive on $\D^d$. Then the number of $\bar x\in[1,N]^d$ for
which all $\psi_i(\bar x)$ are prime is $\gg N^d/(\log N)^t$
as $N\to\infty$. Indeed, the main term in~\cite{GreenT10} is the
volume of $[1,N]^d$ times a product of local factors, all positive
under our assumptions, while prime powers contribute only a
lower-order term.

\begin{proof}[Proof of \cref{lem:labels}]
Assume $1\in J$, fix $k,L\ge1$ and write $h_i=i(i+1)$ and $A=h_k$.
We shall use congruences to force all values except those at the
prescribed labels to have at least two prime divisors. Call the triples $(j,i,h_i)$ \emph{wanted} and the triples $(j,i,h)$ with
$0\le h\le A$ and $h\ne h_i$ \emph{unwanted}, where $1\le j\le L$
and $0\le i\le k$. There are $t=(k+1)L$ wanted triples.

For each unwanted triple $\tau=(j,i,h)$ choose a distinct prime
$q_\tau>A+kL+t$ outside $S$ and impose at $q=q_\tau$ the congruence
\[
 c_j\equiv q-iju-h\pmod{q^2}.
\]
Then $q$ has exponent exactly one in $c_j+iju+h$, so the unwanted
value must have a second prime divisor as soon as it exceeds the
auxiliary prime.

We check that these congruences leave room for all the wanted values
to be prime. Modulo $q$, each wanted value with the same $j$ is
congruent to $(i'-i)ju+h_{i'}-h$. For $i'=i$ this is nonzero since
$0<|h_i-h|\le A<q$, whereas for $i'\ne i$ it vanishes in just one
residue class of $u$. We can therefore choose $u$ outside these at most
$k$ classes, lift it modulo $q^2$ and set $c_j$ as above. For each
$j'\ne j$ we choose $c_{j'}$ to avoid the at most $k+1$ forbidden
residues modulo $q$ and lift the chosen residue arbitrarily.

At each prime $p\le t$ we also require $u\equiv0\pmod p$ and
$c_j\not\equiv-h_i\pmod p$ for all $j,i$. These choices are possible
because $x\mapsto x(x+1)$ takes the same value at $0$ and $-1$ modulo
$p$ and hence misses a residue. Writing $\Pi$ for the product of the
small primes and all the $q_\tau^2$, we use the Chinese remainder theorem
to fix residues $\gamma_j,\omega\in[1,\Pi]$ for $c_j,u$, respectively.

Substituting $c_j=\gamma_j+\Pi x_j$ and $u=\omega+\Pi y$ gives the
wanted forms
\[
\psi_{j,i}(\bar x,y)=\Pi(x_j+ij\,y)+\gamma_j+ij\omega+h_i
\]
in the $L+1$ variables $\bar x,y$. Their linear parts are pairwise
non-proportional, and all the forms are positive on~$\D^{L+1}$.
For each prime $p\mid\Pi$ the construction makes every form a
nonzero constant modulo~$p$. For a prime $p\nmid\Pi$ we have $p>t$, and each
form vanishes at only $p^L$ of the $p^{L+1}$ points modulo~$p$,
so some point avoids the zeros of all $t$ forms.

The theorem above now gives $\bar x,y$ for which all wanted values
are prime. We may require these primes to exceed every prime in
$S$, since bounding any one form leaves only $O(N^L)$ points in
the box. As $1\in J$, the wanted values then all belong to
$\cP_S(J)$. Each unwanted value exceeds $q_\tau$ because $c_j>\Pi$,
so the exact exponent condition excludes it from $\cP_S(J)$.
\end{proof}

\section{Numbers with all exponents at least two}\label[appendix]{app:full}

To obtain the counting estimate used in \cref{prop:full}, fix $e\ge2$
and consider a positive integer $z$ whose positive prime exponents
are all at least $e$. There is a unique factorisation $z=cy^e$ with $c$ free of $e$-th
powers. Since each prime divisor of $z$ occurs with exponent at least
$e$, every prime divisor of $c$ also divides~$y$. For such $c$ put
$\alpha_c=c^{1/e}$ and $\rad(c)=\prod_{p\mid c}p$. We use the forward
difference operator with the convention
$\Delta^ez_i=\sum_{s=0}^e(-1)^{e-s}\binom esz_{i+s}$.

\begin{lemma}[Recognition by finite differences]\label[lemma]{lem:recognise}
Fix $e\ge2$. Let $\mathcal Z$ be any subset of $\D$ in which every positive prime exponent is at least $e$. Let
$l>e(e-1)$ and $W,C,B_0\ge1$ be integers.
Consider the tuples $z_0<\dots<z_{l-1}$ in $\mathcal Z$ with
\[
X^e\le z_0,\quad z_{l-1}\le(2X)^e,\quad z_{l-1}-z_0\le CX^{e-1},\quad|\mathcal Z\cap[z_0,z_{l-1}]|\le B_0,
\]
and with $\Delta^ez_i=e!\,W^e$ for $0\le i<l-e$.
As $X\to\infty$, all but $o(X)$ of them have the form $z_i=(n+Wi)^e$ for some $n\in\D$.
\end{lemma}

\begin{proof}
Call a tuple \emph{exceptional} if it satisfies the hypotheses but
fails to have the indicated form. Our first observation is that the
difference equations hold precisely when the entries can be written as
\[
 z_i=(Wi)^e+F(i),\qquad \deg F<e .
\]
Indeed, after subtracting $(Wi)^e$ we can interpolate the first $e$
values, and the vanishing $e$-th differences then determine each
subsequent entry.

We first show that it suffices to count exceptional tuples with the
power-free factors fixed. For a fixed $c$ free of $e$-th powers there
are at most $2X/(\alpha_c\rad(c))$ possible entries $cy^e$, since
$\rad(c)\mid y$. The bounds are summable over $c$ after division
by~$X$. To see this, write $c=\prod_{r=1}^{e-1} b_r^r$, where $b_r$ is
the product of the primes of exponent $r$ in $c$. Then
\[
 \sum_c\frac{1}{\alpha_c\rad(c)}
 \le \prod_{r=1}^{e-1}\ \sum_{b\ge1} b^{-1-r/e}<\infty .
\]
Moreover, any given entry belongs to at most $(2B_0+1)^l$ tuples,
since the rank of each other entry in the ordered set $\mathcal Z$
differs from its rank by at most $B_0$. The tail of the series thus
bounds the number of tuples using some $c>B$ by $\epsilon_B X$,
where $\epsilon_B\to0$. We may therefore fix a list $c_0,\ldots,c_{l-1}$
and count the exceptional tuples $z_i=c_i y_i^e$ of this type.

We shall bound the number of exceptional tuples by showing that
strict coordinatewise order forces a separation between their roots.
More precisely, we claim that for each fixed $D>0$ and all sufficiently
large $A$, there are no two exceptional tuples $z,z'$ of the fixed
type with $z_i<z'_i$ for every $i$ and with all their $e$-th roots
in $[A,A+D]$. Suppose otherwise and take a sequence of such pairs with
$A\to\infty$. Passing to a subsequence, we may write
$z'_i=c_i(y_i+a_i)^e$ with fixed positive integers $a_i$, since
$\alpha_{c_i}a_i\le D$. The binomial theorem gives
\[
 \frac{z'_i-z_i}{eA^{e-1}}\longrightarrow \alpha_{c_i}a_i .
\]
Since the leading terms of the two interpolating polynomials cancel,
the limits are the values $P(i)$ of a polynomial of degree less than
$e$. This follows by continuity of interpolation at the first $e$ indices.

To show that the power-free factors coincide, we now raise this
polynomial to the common exponent. Indeed, $P^e$ has degree at most
$e(e-1)<l$ and takes the integer values $c_i a_i^e$ at the $l$ indices,
so interpolation gives rational coefficients for $P^e$. If we put
$Q=P/P(0)$, then $Q^e$ also has rational coefficients and $Q(0)=1$.
We can now recover the coefficients of $Q$ inductively over the
rationals. For $k>0$, the coefficient of degree $k$ in $Q^e$ is $e$
times the coefficient of degree $k$ in $Q$ plus a polynomial with
integer coefficients in the earlier ones. It follows that
$\alpha_{c_i}/\alpha_{c_0}=Q(i)a_0/a_i$ is rational. Since the $c_i$
are free of $e$-th powers, comparison of prime exponents gives
$c_i=c_0=c$ for every $i$.

Now write $y_i=m+h_i$, where $m=y_0$. The integer offsets $h_i$ are
bounded, so we may again pass to a subsequence on which they are
fixed. As $m\to\infty$,
\[
 \frac{F(i)-cm^e}{ce m^{e-1}}
 =\frac{c(m+h_i)^e-(Wi)^e-cm^e}{ce m^{e-1}}\longrightarrow h_i .
\]
The same interpolation argument gives $h_i=H(i)$ for a polynomial
$H$ of degree less than $e$. For each tuple on this subsequence, the
equality
\[
 c(m+H(T))^e=(WT)^e+F(T)
\]
holds at all $l$ indices and is therefore a polynomial identity by
the same degree bound. Comparing degrees shows that $H$ is linear,
and since $h_0=0$ and $h_1>0$, we have $H(T)=sT$ for some positive
integer $s$. Comparing leading coefficients now gives $cs^e=W^e$,
which forces $c=1$ and $s=W$. This contradicts the assumption that
the tuple is exceptional and proves the claim.

To finish the count, observe that the roots in each tuple span at
most $C$ by the span bound and $z_0^{1/e}\ge X$. Partition $[X,2X]$
into $\lceil X/L\rceil$ intervals of length at most $L$, for a fixed
$L>0$, and group the tuples according to the interval containing
their first root. The first roots of any two exceptional tuples in the
same group differ by at most $C$ for large $X$, since a larger
difference would put the tuples in strict coordinatewise order and
contradict the claim with $D=L+C$.

Distinct first roots of the fixed type are at least one apart and
each determines only boundedly many tuples. The number of exceptional
tuples of this type is therefore $O_{C,B_0,l}(X/L+1)$ for all sufficiently
large $X$ depending on $L$ and the type. Letting first $X$ and then $L$
tend to infinity gives $o(X)$. We now sum over the finitely many types
with $c_i\le B$ and let $B\to\infty$ to obtain the result.
\end{proof}

\begin{proof}[Proof of \cref{prop:full}]
For $\EP_S(E)$ with $e=\min E\ge2$, fix $l=e(e-1)+1$, $Y=24l$
and $W=m_S Y!$, and write $n_t=Wt+1$. To recognise squaring we
shall look for rows of the form
\[
 z_i=\sum_{r=0}^e\binom er (Wi)^{e-r}u_r,\qquad
 0\le i<l,\qquad
 u_0=1,\quad u_1=Wt+1,\quad u_2=W^2v+2Wt+1 .
\]
Here the remaining $u_r$ range over the nonnegative integers, which
we encode by their successors. Define $R_{\bar\lambda}(t,v)$ to hold
if there is such a row with entries in $\EP_S(E)$ satisfying the
bounds $z_0\ge\lambda_1$, $z_{l-1}\le\lambda_2$ and
$z_{l-1}\le z_0+\lambda_3$, with at most $B_0$ elements
of $\EP_S(E)$ in $[z_0,z_{l-1}]$. We shall fix $B_0$ below.
Since all coefficients are constants and the last condition uses $B_0$
variables whose values may repeat, this is a first-order formula over
$(\D,+,\EP_S(E))$.

Every such row increases strictly and has the prescribed $e$-th
differences. Interpolation recovers all the $u_r$ from the row,
so in particular a row $(n+Wi)^e$ must have $u_r=n^r$, forcing
$n=n_t$ and $v=t^2$.

We next choose the parameters so that the intended row exists for
most starts. Fix $M\ge1$ and let $N$ run through sufficiently large
multiples of $12M Y$. For the $N$ starts $2N\le t<3N$ take $X=2WN$
and $\bar\lambda=(X^e,(2X)^e,CX^{e-1})$, where
$C=eW(l-1)2^{e-1}$. For every such $t$, the row $(n_t+Wi)^e$
satisfies the three bounds, since $X\le n_t+Wi\le 2X$ and
$b^e-a^e\le e(b-a)b^{e-1}$ for $0<a\le b$.

To bound the number of starts at which the membership test fails,
recall that each base $n_t+Wi$ is coprime to $m_S$ and to every prime
up to $Y$. Whenever the base is squarefree, its $e$-th power therefore
belongs to $\EP_S(E)$. For a fixed $i$ and a prime $p\nmid W$, the
condition $p^2\mid n_t+Wi$ eliminates at most $N/p^2+1$ starts,
and a prime that eliminates any start satisfies $p\le\sqrt{2X}\le N/Y$
for large $N$. Hence the number of starts lost is at most
\[
 l\left(N\sum_{k>Y}k^{-2}+N/Y\right)\le 2lN/Y=N/12
\]
in total. To bound the losses from the occupancy test, observe that
each element of $\EP_S(E)$ lies in at most $l$ of the intervals
$[n_t^e,(n_t+W(l-1))^e]$. The convergent series above gives
$|\EP_S(E)\cap[1,(2X)^e]|\le 2FX$ for some constant $F$, so the
sum of the occupancies is at most $4FWlN$. If we fix
$B_0=48(F+1)Wl$, taking $F$ integral, at most $N/12$ starts have
occupancy greater than $B_0$. Altogether, at most $N/6$ starts
lack the intended row, and all constants in $R$ are independent of $M$.

We must also exclude starts at which some other row gives a wrong
answer. For each $t$ admitting an answer $v\ne t^2$, choose one
witnessing row. Such a row is exceptional, and it determines its
start because it determines $u_1$. By \cref{lem:recognise} there
are only $o(X)$ such starts. Partitioning the $N$ starts into
$B=N/(12M)$ consecutive blocks of length $12M$, we see that for
large $N$ fewer than $B/4$ blocks contain an erroneous answer.
On the other hand, at most $2B/3$ blocks have more than $3M$
missing rows. Thus some block has no erroneous answer and at most
$3M$ missing rows.

For $1\le x\le M$, each missing row rules out at most three starts
of a progression. This leaves at least $12M-2x-9M>0$ choices of $t$
with $t,t+x,t+2x$ in the block and with an answer at each position.
Taking the block endpoints as additional parameters, we ask for such
a triple with answers $v_0,v_1,v_2$ satisfying $2y+2v_1=v_0+v_2$.
Since all three answers are correct, for $x\le M$ this defines exactly
$y=x^2$, and \cref{lem:segments} gives multiplication.
\end{proof}

\section{Prime powers with exponents at least two}\label[appendix]{app:primepowers-mult}

For the construction of the prime grids we use the results of
Matom\"aki, Radziwi\l\l, Shao, Tao and Ter\"av\"ainen on the Gowers
uniformity of the primes in almost all short
intervals~\cite[version~2]{MatomakiRSTT24}.

\begin{lemma}[Prime grids in short intervals]\label[lemma]{lem:grids}
Let $l\ge2$.
There are integers $D,C\ge1$ such that for every $M\ge1$, as $X\to\infty$, all but $o(X)$ integers
$T\in[X,2X]$ have the following property, with $N=DT$.
For each integer $0\le n\le M$ there are positive integers $a,b,c$ such that all $l^2$ numbers
\[
a+bi+cj+D(i^2+nij),\qquad0\le i,j<l,
\]
are primes in $[N,N+CN^{2/5}]$.
\end{lemma}

\begin{proof}
Write $\Lambda$ for the von Mangoldt function. For a large parameter
$w$, put $D=\prod_{p\le w}p$, $H=\lfloor X^{2/5}\rfloor$ and
$H_0=(4l+4)H$. For each $T\in[X,2X]$ we consider the normalised
function $f_T(t)=\frac{\varphi(D)}D\Lambda(D(T+t)+1)$ on $t\in(0,H_0]$.
To keep $D$ independent of $M$, we shall first prove an estimate that
holds uniformly for arbitrary integer shifts $0\le d_{ij}\le H$.
On the box $\mathcal B=[H,2H-1]^3$ consider the forms
\[
 \psi_{ij}(r,s,t)=r+is+jt+d_{ij},\qquad 0\le i,j<l.
\]
Each form maps $\mathcal B$ into $(0,H_0]$, and the linear parts
$(1,i,j)$ are pairwise non-proportional. For each form we can thus
put every other form in a separate class, giving the complexity bound
$\sigma=l^2-2$. This allows us to choose a sufficiently large majorant
parameter $D_0$ in \cite[Lemma~8.4]{MatomakiRSTT24} using only the
dimension, the number of forms, the complexity bound and the bound
on the linear coefficients, all of which depend only on $l$. Since
the lemma allows constant terms of absolute value at most $D_0H_0$,
the choice of $D_0$ is independent of the shifts.

Fix $0<\epsilon<1/15$, so that for large $X$ we have
$X^{1/3+\epsilon}\le H_0\le X^{1-\epsilon}$. Applying~\cite[Theorem~1.3(i)]{MatomakiRSTT24} to
residue $1$ modulo $D$ gives
\[
 \|f_T-1\|_{U^{\sigma+1}(0,H_0]}\le\epsilon_1(w)
\]
for all but $o(X)$ choices of $T$, where we normalise the interval
Gowers norm by the norm of the interval indicator. To pass from the
exceptional measure in the theorem to this count, observe that $H_0$
is integral. Moving the left endpoint from $T$ to any point of
$[T,T+1)$ therefore preserves the integer points of the interval,
so the measure bound gives the asserted count with at most one
extra endpoint.

By~\cite[Lemma~7.5(i)]{MatomakiRSTT24}, after translation by $T$
the function $f_T/C_1$ has a pseudorandom majorant $\nu_T$ on
$(0,H_0]$ for a constant $C_1\ge1$. We take $X$ large enough in terms
of $w$ that $w$ lies below the slowly growing cutoff in that lemma.
With $C_0=2C_1$ we have $(f_T+1)/C_0\le(\nu_T+1)/2$, and the latter
function is $(D_0,\epsilon_2(w))$-pseudorandom, as one sees by
expanding products over subfamilies of forms as in
\cite[Definition~7.1 and the proof of Theorem~1.5]{MatomakiRSTT24}.
Both $\epsilon_1(w)$ and $\epsilon_2(w)$ tend to zero as $w\to\infty$
with $X$ sufficiently large in terms of $w$.

We now expand the product of $1+(f_T-1)$ over the $l^2$ forms and
sum over $\mathcal B\cap\Z^3$. The constant term contributes $H^3$.
In every other term we divide all $l^2$ factors, including the constant
ones, by $C_0$. The majorant then bounds the absolute value of each
factor, and at least one factor has $U^{\sigma+1}$ norm at most
$\epsilon_1(w)/C_0$.

We claim that for any $\delta>0$ each such normalised sum has absolute
value at most $\delta H_0^3$ for all sufficiently large $w$ and then
all sufficiently large $X$, uniformly in the shifts and in $T$ outside
the exceptional set. Otherwise we could find values of $w$ tending to
infinity with arbitrarily large counterexamples $X$ for each such $w$.
Choosing a sequence that satisfies the cutoff above and along which
both errors tend to zero, we could apply the generalised von Neumann
estimate~\cite[Lemma~8.4]{MatomakiRSTT24}. It would give $o(H_0^3)$
for the normalised sums, a contradiction.

Choose $\delta$ so that $(2^{l^2}-1)C_0^{l^2}(4l+4)^3\delta<1/4$.
We can now fix $w$, and hence $D$, in terms of $l$ alone. Given $M$,
take $X$ large enough that $l^2(M+1)\le H$, so that for every
$0\le n\le M$ we may use the shifts $d_{ij}=i^2+nij$. Restoring
the factors $C_0$ gives
\[
 \sum_{(r,s,t)\in \mathcal B\cap\Z^3}\prod_{i,j}f_T(\psi_{ij}(r,s,t))\ge 3H^3/4
\]
for every such $n$ and the same set of $T$ outside the exceptional set.

It remains to remove the contribution of proper prime powers.
The values $D(T+\psi_{ij})+1$ lie in an interval of length $O(X^{2/5})$,
which for each $f\ge2$ contains only $O(1)$ perfect $f$-th powers
because consecutive ones there differ by at least $X^{1/2}$.
There are only $O(\log X)$ possible exponents, and fixing a value and
its indices leaves at most $H^2$ choices of $(r,s,t)$, since $s,t$
determine $r$. The tuples with a proper prime power therefore contribute
$O(H^2(\log X)^{l^2+1})=o(H^3)$, leaving some $(r,s,t)\in \mathcal B$
for which all the numbers $D(T+\psi_{ij}(r,s,t))+1$ are prime.
Taking $a=D(T+r)+1$, $b=Ds$ and $c=Dt$ puts these primes in the
required form $a+bi+cj+D(i^2+nij)$, and they lie in
$[N,N+DH_0+1]\subseteq[N,N+CN^{2/5}]$ for $C=D(4l+5)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:primepowers}]
Fix a finite set $S$ of primes and a set $J\subseteq\D$ with $\min J\ge2$.
Writing $e=\min J$, choose $l>4e^3$ and take $D,C$ from \cref{lem:grids}.
We shall use the constants $K=eD^{e-1}$ and $L=\binom e2D^{e-2}$
when comparing the leading coefficients of the rows.

\emph{Selecting the interval.}
Fix $M$. For large $X$ the lemma gives $\gg X$ distinct starts $N=DT$
for which the required grids exist simultaneously for all $1\le n\le M$.
We enlarge the intervals to a common integer width
$H=\lceil C(2DX)^{2/5}\rceil$ and put $R=\lceil\sqrt{2DX+H}\rceil$.

We claim that at most $2e(R+1)(H+1)$ starts have a prime power $p^f$
with $f\ge2e$ in $I=[N^e,(N+H)^e]$. To see this, choose one such power
for each bad start and assign to the start the triple
\[
 \bigl(p^{\lfloor f/(2e)\rfloor},\ f\bmod 2e,\ N\bmod(H+1)\bigr).
\]
The first entry is at most $R$ since $p^f\le (N+H)^e$, and by unique
factorisation it determines both $p$ and $\lfloor f/(2e)\rfloor$,
so the first two entries determine $p^f$. The last entry distinguishes
all starts for that power, since they lie in an interval of length $H$.
This proves the claim and gives $O(X^{9/10})$ bad starts. We can
therefore choose a start $N$ larger than all primes of $S$, with
the required grids, no such power in the interval and $H^2/N$ as
small as needed.

\emph{A single row.}
Suppose that $F\in\Q[Z]$ has degree $2e$ and leading coefficient $D^e$,
with $F(i)\in \cP_S(J)\cap I$ for $0\le i<l$. By our choice of interval
there is some exponent $e\le f<2e$ such that $F(i)=q_i^f$ on a set
$A$ of more than $4e^2$ indices. Our aim is to recover the polynomial
whose values are the prime bases. Let $m$ be the least positive integer
with $m^f\ge N^e$, so that $m\le N$, and write $q_i=m+r_i$. Since
\[
 (q_i/m)^f\le(1+H/N)^e,
 \qquad 0\le r_i\le mH/N,
 \qquad r_i^2/m\le H^2/N,
\]
the polynomial
\[
 G(Z)=m+\frac{F(Z)-m^f}{fm^{f-1}}
\]
satisfies $|G(i)-q_i|=O_e(H^2/N)$ on $A$ by the binomial theorem.

To turn this approximation into an exact identity, interpolate the
$q_i$ on any $2e+1$ points of $A$ by a polynomial $Q$ of degree at
most $2e$. For each $i\in A$, the value $Q(i)$ is a rational linear
combination of the chosen values, with coefficients in a fixed finite
set because the interpolation nodes and $i$ all lie in
$\{0,\dots,l-1\}$. The same combination applied to the corresponding
values of $G$ gives $G(i)$ exactly. It follows that $Q(i)-q_i$ has
bounded denominator and absolute value $O_{e,l}(H^2/N)$, so it must
vanish for large $X$.

Consequently $F-Q^f$ has degree at most $4e^2$ and vanishes throughout
$A$, giving $F=Q^f$. The degree equation $f\deg Q=2e$ forces $f=e$
and $\deg Q=2$, so after a change of sign if necessary we have
$F=(DZ^2+sZ+t)^e$. In particular, if the next two coefficients of $F$
are $Ks$ and $z$, then $z=Kt+Ls^2$, whence
\[
 (z-Ls^2)^e=K^eF(0).
\]

\emph{Reading the square.}
Using the endpoints of $I$ as parameters, we now construct the test
for squaring. Given $n,y$, we ask for entries $x_{ij}\in \cP_S(J)\cap I$
with $0\le i<l$ and $0\le j\le2e$, together with positive integers
$b,u,v$. Writing $\Delta_i$ and $\Delta_j$ for forward differences in
the two indices, we impose the conditions
\[
 \begin{aligned}
 \Delta_i^{2e}x_{ij}&=(2e)!\,D^e&&\quad(0\le i<l-2e,\ 0\le j\le2e),\\
 \Delta_j^{e+1}x_{0j}&=0&&\quad(0\le j<e).
 \end{aligned}
\]
The first condition says precisely that $x_{ij}=F_j(i)$ for a
polynomial $F_j$ of degree $2e$ with leading coefficient $D^e$,
whereas the second says that $F_j(0)=V(j)$ for a single polynomial
$V$ of degree at most $e$. In each case interpolation fixes the initial
values and the difference equation determines the remaining ones.
To compare rows we also require, for each $j$, that
\[
 [Z^{2e-1}]F_j=K(b+Dnj),\qquad [Z^{2e-2}]F_j=u+vj+LD^2yj^2,
\]
where $[Z^a]$ denotes extraction of the coefficient of $Z^a$.
Interpolation at $0,\dots,2e$ expresses both coefficients as fixed
rational linear combinations of the entries in row $j$. The indices $i,j$
specify a fixed finite conjunction, so after clearing denominators
all the tests use only addition and $\cP_S(J)$.

For $1\le n\le M$, the prime grid supplies the rows
$F_j(Z)=(DZ^2+(b+Dnj)Z+a+cj)^e$ when $y=n^2$. Indeed, taking
$u=Ka+Lb^2$ and $v=Kc+2LbDn$ makes both coefficient tests hold,
and $V(j)=(a+cj)^e$. Conversely, applying the single-row identity
to each row gives
\[
 \bigl((u-Lb^2)+(v-2LbDn)j+LD^2(y-n^2)j^2\bigr)^e=K^eV(j)
\]
at $2e+1$ distinct values of $j$. As both sides have degree at
most $2e$, this is a polynomial identity. If $y\ne n^2$, however,
the left side has degree $2e$ and the right side has degree at most
$e$. Thus every accepted pair satisfies $y=n^2$, and
\cref{lem:segments} gives multiplication.
\end{proof}

\section{Runs and counter machines}\label[appendix]{app:runs}

\begin{lemma}[Counter machines]\label[lemma]{lem:runs}
Let $\Mm$ be an expansion of $(\D,+)$ that defines a set $A\subseteq\D$.
Suppose that for every $k\ge1$ and every permutation $\sigma$ of $\{1,\dots,k\}$ there are runs
$a_0<\dots<a_k$ and $b_0<\dots<b_k$ in $A$ such that writing $d_i=a_i-b_i$ for $0\le i\le k$, the
differences $d_1,\ldots,d_k$ realise $\sigma$, and every gap of the second run exceeds $2\max_{1\le i\le
k}|d_i-d_0|$.
Then the halting problem for two-counter machines~\cite{Minsky67} reduces to the theory of~$\Mm$.
\end{lemma}

The proof combines the counter-machine method of Karimov, Nieuwveld
and Ouaknine~\cite[Theorem~2]{KarimovNO26} with Nieuwveld's comparison
of two runs~\cite{Nieuwveld26}.

\begin{proof}
\emph{Matching.}
Choose endpoints $a_0<a_k$ and $b_0<b_k$ in $A$ and a tolerance
$\delta\in\N$ as parameters. We match each $x\in A\cap[a_0,a_k]$
with all elements $y\in A\cap[b_0,b_k]$ satisfying
$|(x-a_0)-(y-b_0)|\le\delta$. We require the matching to be an
order-preserving bijection, so that we can give $x$ the \emph{label}
$\ell(x)=x-y$ determined by its unique partner $y$. To compare labels
using addition, even when they are negative, we simply transfer the
subtracted terms across the inequality.

For the runs in the hypothesis, take $\delta=\max_{1\le i\le k}|d_i-d_0|$.
Each $a_i$ then matches $b_i$ because
$|(a_i-a_0)-(b_i-b_0)|=|d_i-d_0|\le\delta$, and it cannot match
any other $b_j$ because $|(a_i-a_0)-(b_j-b_0)|\ge|b_j-b_i|-\delta>\delta$.
This is the desired bijection, with the label of $a_i$ equal to~$d_i$.

\emph{Encoding sequences.}
To assign numerical values using the order of the labels, choose a
further point $a_c$ strictly between $a_0$ and $a_k$ in $A$. Call the
points of $A\cap(a_0,a_c]$ \emph{reference points} and those of
$A\cap(a_c,a_k]$ \emph{entries}. The \emph{value} of an entry is the
number of reference points whose label is at most its label. Since
the parameter $a_c$ separates the two intervals, the formula need
never specify the number of reference points.

To encode a nonempty sequence $v_1,\dots,v_r\in\N$, take
$c=1+\max_i v_i$ and $k=c+r$. We prescribe a strict order of the $k$
labels by first arranging those of $a_1,\dots,a_c$ in increasing
order and then inserting the label of the $j$-th entry just after
the first $v_j$ reference labels. For $v_j=0$ we insert the label
before all reference labels, and we order entries with the same
prescribed value arbitrarily among themselves. The hypothesis now
supplies a pair of runs realising this order, in which the $j$-th
entry has value~$v_j$.

\emph{Comparing values.}
For entries $x,x'$ with $\ell(x)\le\ell(x')$, the increase in value
from the first entry to the second counts the reference points whose
labels lie between the two labels, with only the upper endpoint
included. We can therefore use the following tests.
\begin{itemize}
\item $x$ and $x'$ have the same value if and only if no reference point has its label in
$(\ell(x),\ell(x')]$.
\item The value of $x'$ is one more than the value of $x$ if and only if exactly one reference point has
its label in that interval.
\item For fixed $n\in\N$, the value of $x$ is $n$ if and only if exactly $n$ reference points have
labels at most~$\ell(x)$.
\end{itemize}
These tests express every comparison needed for a counter update
in first-order logic. Since they count reference points, they remain
valid for any matching satisfying the requirements, even when several
points share a label.

\emph{Computations.}
Let $\mathcal M$ be a two-counter machine with states $0,\dots,s$,
initial state $0$ and halting state~$s$. We encode a configuration
$(q,n_1,n_2)$ by the four values $0,q+1,n_1+1,n_2+1$ and a computation
by concatenating the codes of its configurations. The sentence
$\varphi_{\mathcal M}$ asserts that there are parameters giving an
order-preserving bijection as above and satisfying the following
conditions.
\begin{itemize}
\item The first entry has value $0$, and every entry of value $0$ is
followed by exactly three entries of positive value. These either end
the sequence or are immediately followed by another entry of value $0$.
\item The first block encodes $(0,0,0)$ and the last block has state~$s$.
\item For any two consecutive blocks, applying the instruction of
the state in the first block to its configuration yields the
configuration in the second block.
\end{itemize}
Since each test uses only the value comparisons above and a fixed
number of successor steps in $A$ to locate the relevant entries, we
can compute $\varphi_{\mathcal M}$ from the machine. If the sentence
holds, every choice of witnesses decodes to a halting computation.
Conversely, if $\mathcal M$ halts, the sequence of values encoding
its computation can be realised by a pair of runs. We conclude that
$\mathcal M$ halts if and only if $\Mm\models\varphi_{\mathcal M}$.
\end{proof}


\section{Positions of digits}\label[appendix]{app:positions}

\begin{proof}[Proof of \cref{lem:positions}]
Fix a prime $p$ and a Presburger relation $B\subseteq\N^r$. As in
\cref{sec:named}, we represent an index $i$ by the power $p^i$.

\iref{it:pos-def}
On $p^\N$ the ordinary order agrees with the order of the indices,
and multiplication by the constant $p$ implements successor. We can
also test congruences of indices, since for $h\ge1$ we have
\[
 i\equiv j\pmod h\quad\Longleftrightarrow\quad
 p^i\equiv p^j\pmod{p^h-1}.
\]
Indeed, we may reduce the exponents modulo $h$, and for $h>1$ the
resulting powers are distinct for distinct reduced exponents and
smaller than $p^h-1$. The case $h=1$ is immediate. It therefore
suffices to relativise the quantifiers to $p^\N$ and require every
free argument to be a power, a condition we can also express by
testing whether the argument is a fixed point of $V_p$.

\iref{it:pos-fun}
We argue by induction on the arity, starting with the immediate nullary
case. Choose a common modulus $L\ge1$ for the congruences in a
quantifier-free Presburger definition of $B$. For each choice of a
largest coordinate $z$, allowing ties, write $\bar\imath$ for the
remaining arguments and $m$ for their maximum, taking it to be $0$
if there are none. We ask how far beyond this maximum the truth value
can still change under a shift by the common modulus. For each fixed
tuple the set
\[
 D(\bar\imath)=\{z\ge m:B(\bar\imath,z)\ne B(\bar\imath,z+L)\}
\]
is finite, since the inequalities eventually stabilise and the
congruences repeat. If the differences $z-m$ are unbounded as the
tuple varies, put
\[
 f(n)=\max\Bigl(\{0,\ldots,n\}\cup\bigcup_{\max\bar\imath\le n}D(\bar\imath)\Bigr),
\]
where the union ranges over tuples of maximum at most $n$. The sets
over which we take the maximum grow with $n$, making $f$ nondecreasing.
Moreover, $f(m)\ge z$ whenever $z\in D(\bar\imath)$ and
$m=\max\bar\imath$, so the differences $f(n)-n$ are unbounded above.
The graph is Presburger, and we can define it from $B$ and order alone
because order suffices to express maxima and fixed shifts.

Suppose instead that $z-m$ is bounded on the sets $D(\bar\imath)$.
Choose $H\ge0$ strictly larger than every such difference and put
$C_j(\bar\imath)=B(\bar\imath,m+j)$ for $0\le j<H+L$. Each $C_j$
is Presburger and definable from $B$ and order alone. Hence, if the
induction hypothesis gives a function as in \iref{it:pos-fun} for
any $C_j$, we can define it from $B$ and order as well. Otherwise
the induction hypothesis puts all these predicates in the order
fragment, and on $z\ge m$ we have
\[
 \begin{split}
 B(\bar\imath,z)\ \longleftrightarrow\ &
 \bigvee_{0\le j<H}\bigl(z=m+j\land C_j(\bar\imath)\bigr)\\
 &{}\lor\bigvee_{H\le j<H+L}
 \bigl(z\ge m+H\land z\equiv m+j\pmod L\land C_j(\bar\imath)\bigr).
 \end{split}
\]
The second line suffices for the entire periodic part because the
periodicity begins at $m+H$. Combining the formulas for all choices
of a largest coordinate gives the desired definition. This argument
is effective, since Presburger arithmetic lets us test boundedness
and find a suitable $H$ in the bounded case.

To see why the two alternatives are exclusive, consider any formula
in the order language of~\iref{it:pos-def}. We show that it has a
modulus $M\ge1$ and a width $K$ such that, whenever every argument
is at most $n$ or at least $n+K$, adding $M$ to all the latter
arguments preserves truth. Choose $M$ to be a common multiple of
the moduli in the formula. For atoms it suffices to take $K$ larger
than the offsets, and for Boolean combinations we take the maximum
of the widths.

For an existential quantifier, let $h$ be the width for the inner
formula and take $K=2h+M+1$. In the forward direction we keep a
witness at most $n+h$ fixed and increase any larger witness by $M$.
In the reverse direction we keep a witness at most $n+h+M$ fixed
and decrease any larger witness by $M$. In either direction we apply
the induction hypothesis with the cut at $n+h+M$ for a fixed witness
and at $n$ for a moved witness. In the first case every argument
above the cut starts at or beyond $n+K>n+h+M+h$, while in the second
the witness before the increase exceeds $n+h$. Thus the required
gap is present in both cases, completing the induction.

Applied to the graph of a function, this property forces $f(n)<n+K$,
since otherwise the same input would have two outputs, $f(n)$ and
$f(n)+M$.

\iref{it:pos-mult}
With position $i$ represented by $p^i$, we shall first define arithmetic
on a progression of positions. We then extend it to all positions and
use digits to identify the integers in this copy of arithmetic with the
corresponding integers in the original domain.

\emph{Digits.}
For $y=p^i$ and each fixed $\delta\in\{0,\dots,p-1\}$, the digit of $x$
at position $i$ is $\delta$ precisely when
\[
 w+\delta y\le x<w+(\delta+1)y
\]
for some $w$ divisible by $py$. We can express this divisibility by
requiring either $w=0$ or $V_p(w)\ge py$. As usual we omit zero
summands and treat $w=0$ separately, in which case the lower bound
is automatic if also $\delta=0$.

Although this test also reads the units digit, we ignore that digit
when coding finite sets of positive positions by the nonzero digits
in positions $i\ge1$. The sum of the corresponding powers then codes
any nonempty set, while $1$ codes the empty set.

\emph{A progression of starts.}
By \cref{lem:progression}, there are $0<a<c$ and $0<b<d$ such that
$f(b+ai)=d+ci$ for every $i\ge0$. On the positions $b+ai$ we round
each output up to the least position in the same progression that is
at least as large. The given graph and order suffice for this operation
by~\iref{it:pos-def}. In index coordinates it gives the map
\[
 J(i)=\min\{j\in\N:b+aj\ge d+ci\}.
\]
This map is strictly increasing and satisfies both $J(i)>i$ and
$J(i+a)=J(i)+c$. Since $c>a$, there must be an integer $s$ strictly
between $J(i)$ and $J(i+1)$ for some index. The same gap then recurs,
with $s+ct$ strictly between $J(i+at)$ and $J(i+1+at)$ for every
$t\ge0$. These indices lie outside the image, so strict increase and
the absence of fixed points give us infinite, pairwise disjoint forward
orbits. We label their starting positions by
\[
 \lambda(t)=p^{h+kt},\qquad h=b+as,\quad k=ac.
\]
Their set is definable by~\iref{it:pos-def}, and successor on the labels
is multiplication by the constant $p^k$.

\emph{Finite tables.}
To test whether an endpoint lies in the orbit of a given start, we
look for a finite set of progression positions. The set must contain
the start, have the endpoint as its largest element and contain the
rounded image of each member below the endpoint. Following the images
in such a set must lead to its largest element. Conversely, if the
endpoint lies in the orbit, the initial segment ending there gives
the required set.

We use two finite sets $P,Q$ of progression positions to code a table.
We read an entry $(i,j)$ whenever two consecutive elements of $P$, the
first marked by $Q$, lie respectively in the orbits starting at
$\lambda(i)$ and $\lambda(j)$. To encode any finite table, take its
entries in turn and choose two positions in the indicated orbits,
each beyond all positions already chosen. Marking just the first
position of each pair ensures that we read only the intended pairs,
and disjointness of the orbits makes their entries unambiguous.

Such tables let us express finite iterations on labels. Suppose that
the initial value $z_0$ and the update $z_{j+1}=F(j,z_j)$ are definable,
possibly with parameters. To test $z_n=y$, we ask for a coded table
containing $(n,y)$ in which every entry at time zero has value $z_0$
and each entry $(j+1,z)$ has a predecessor $(j,w)$ with $z=F(j,w)$.
The actual computation supplies such a table, while induction on time
forces every recorded value in any such table to be correct. We can
therefore define addition on labels by iterating successor and then
multiplication by iterating addition.

\emph{All positions.}
To transfer these operations to all positions, we need to match
$p^n$ to $\lambda(n)$. Given a power $Y$ and a label $\lambda(t)$,
we take the finite disjunction over $0\le r<k$ of
\[
 \exists j\quad t=kj+r\quad\land\quad p^hY=p^r\lambda(j).
\]
The first equation uses the arithmetic on labels, with the quantifier
ranging over $\lambda(j)$, while the second involves only fixed
multiples of the actual arguments. By Euclidean division the test
holds exactly when $Y=p^t$. We can thus transfer both the tables and
the arithmetic operations to all positions $p^t$, including $1$.

\emph{Ordinary multiplication.}
At this point we have arithmetic on positions, with $p^n$ representing
the integer $n$. To compare this copy with the original domain, we
first compute a digit entirely within the interpreted arithmetic.
Starting at the internal integer $1$, we iterate multiplication by
the fixed integer $p$ for $i$ steps using the finite tables above.
This gives the internal divisor $p^i$, so we can use Euclidean
division to find the quotient of $n$ by that divisor and then take
the remainder of the quotient modulo $p$. In this way we compute
$\lfloor n/p^i\rfloor\bmod p$ from the representatives $p^n,p^i$
without assuming a conversion between the two domains.

For an ordinary $x\in\D$, we can compare this digit with the digit of
$x$ at weight $p^i$ read directly by $V_p$, using a finite disjunction
over the possible digit values. The digits agree at every
position precisely when $x=n$, by uniqueness of base-$p$ expansions. This defines
the graph $x\mapsto p^x$ and hence ordinary multiplication, since
$xy=z$ holds precisely when the product of the representatives
$p^x,p^y$ in the interpreted arithmetic equals $p^z$.
\end{proof}

\section{Relations on powers and eventual periods}\label[appendix]{app:periods}

\subsection{What can change after a fixed shift?}
Fix a prime $p$ and let $\mathcal L$ expand $(\D,+)$ by relations
that, in arity $r$, are contained in $(p^\N)^r$. Even with no
restriction on the corresponding sets of exponents, we can control
how often a definable unary set changes membership under a fixed
shift. More precisely, we can choose the shift independently of
the parameters so that the points of change occupy few residue
classes modulo large powers of $p$.

For $T\subseteq\Z$ write $r_T(k)$ for the number of residue classes
met by $T$ modulo $p^k$. We say that $T$ has a \emph{polynomial
residue bound} if $r_T(k)\le C(k+1)^d$ for some $C,d$ and all $k\ge1$.
The basic example is $p^\N$, which meets at most $k+1$ classes.
Two operations preserve this property. Taking a finite union adds
the bounds, while forming fixed integral affine combinations of
elements from several sets multiplies them.

\begin{lemma}[Changes along a line]\label[lemma]{lem:linechanges}
For each formula $F(\bar x)$ of $\mathcal L$ there is an integer $m\ge1$
such that for every integral affine map $\bar v\colon\D\to\D^{|\bar x|}$
the set
\[
 \Delta_{F,\bar v}=\{z\ge1:F(\bar v(z))\ne F(\bar v(z+m))\}
\]
has a polynomial residue bound. In particular it contains no infinite
arithmetic progression of positive step.
\end{lemma}

\begin{proof}
We first describe the information needed to evaluate a formula.
By induction we shall find a modulus $m\ge1$, finitely many integral
affine forms $f_i$ and sets $T_i\subseteq\Z$ with polynomial residue
bounds such that the truth of $F$ is determined by the residues and signs
\[
 \bar x\bmod m,\qquad
 \operatorname{sgn}(f_i(\bar x)-t)\quad\text{for all }i\text{ and }t\in T_i.
\]
For linear equations we need only the threshold zero. For a new
atomic predicate, comparing each argument with every power of $p$
either reveals an argument outside $p^\N$, in which case the predicate
fails, or identifies the tuple exactly. Boolean operations simply
require us to combine the lists of comparisons and take a common
multiple of the moduli.

The main step is to eliminate an existential quantifier over a
positive variable $z$. Write the forms for the inner formula as
$a_i z+g_i(\bar x)$ and include the comparison of $z$ with zero.
If a witness exists, we take the least such $z$. When $z>m$, the
inner formula fails at $z-m$ even though the residues are unchanged,
so at least one comparison must change. When $z\le m$, the comparison
with zero itself changes. In either case we obtain
\[
 a_i z+g_i(\bar x)=t+j,\qquad
 a_i\ne0,\quad t\in T_i,\quad
 \min(0,a_i m)\le j\le\max(0,a_i m).
\]
This equation lets us eliminate the witness from all the comparisons.
For the new modulus we multiply $m$ by a common multiple of the
nonzero $|a_i|$. For every possible $i,j$ and every $h$, we compare
\[
 a_i g_h(\bar x)-a_h g_i(\bar x)
 \quad\text{with}\quad
 a_i u-a_h(t+j)\qquad (u\in T_h,\ t\in T_i).
\]
The new thresholds are affine combinations of the old ones, so their
sets again have polynomial residue bounds. To check that the new data
suffice, suppose $\bar y$ has the same data as $\bar x$. Our choice
of modulus ensures that the equation $a_i w+g_i(\bar y)=t+j$ gives an
integer $w\equiv z\pmod m$. The displayed comparisons recover the
same original signs at $(\bar y,w)$ as at $(\bar x,z)$, since a
negative $a_i$ reverses both signs. In particular, the comparison
with zero gives $w>0$, so we have a witness at $\bar y$. By symmetry
the converse holds as well, completing the induction.

Now fix $\bar v$. At any $z\in\Delta_{F,\bar v}$ the two tuples
have the same residues modulo $m$, so some nonconstant form
$f_i(\bar v(z))=az+b$ must meet or cross a threshold $t\in T_i$.
Consequently $az+b=t+j$ for some $|j|\le |a|m$. For each fixed $j$
and each residue of $t$, the corresponding congruence has at most
$|a|$ solutions modulo $p^k$. Taking the finite union over $i,j$
gives the required polynomial bound, with constants that may depend
on $\bar v$. This also excludes any infinite arithmetic progression
of step $h>0$, since it would meet $p^k/\gcd(h,p^k)$ classes,
eventually exceeding every polynomial in $k$.
\end{proof}

\begin{proposition}[Tameness of expansions by relations on powers]\label[proposition]{prop:powertame}
Fix a prime $p$. Every expansion of $(\D,+)$ by relations supported
on tuples of powers of $p$ is tame. Such an expansion defines neither
$V_p$ nor $q^\N$ for any prime $q\ne p$. In particular these conclusions hold
for $\Po_p$ and $\Pw_p$.
\end{proposition}

\begin{proof}
For each proposed definition $F$ we choose the shift $m$ supplied
by \cref{lem:linechanges}. Suppose first that $F$ defines the graph
of $V_p$. Choosing $p^j>m$ and taking $\bar v(z)=(z,p^j)$, we see
that the graph holds at every $z=p^j+p^{j+1}t$ with $t\ge0$ but
fails at $z+m$. The set of changes would therefore contain an
infinite arithmetic progression, contrary to the lemma.

Suppose next that $F$ defines $q^\N$ for a prime $q\ne p$. Since the
gaps between consecutive powers of $q$ tend to infinity, all sufficiently
large powers are points of change on the identity line. To count their
residues, choose $b=q^h\equiv1\pmod{p^2}$ with $h>0$ and put
$c=\nu_p(b-1)$. We claim that $\nu_p(b^n-1)=c+\nu_p(n)$ for $n\ge1$.
Indeed, the geometric sum formula shows that raising to an exponent
coprime to $p$ preserves the valuation of the difference from $1$.
Raising to the $p$-th power increases it by exactly one, by the binomial
theorem and the fact that the starting valuation is at least two.
It follows that for $k>c$ any $p^{k-c}$ consecutive powers of $b$
are distinct modulo $p^k$, contradicting the polynomial residue bound.

To finish the proof of tameness, it remains to exclude \condition{U}.
If it held, \cref{lem:shiftwitness} would give a definable set $B$ and
an exponent $e\ge1$ satisfying the hypothesis of \cref{lem:separate}.
Taking $F$ to define $B$ and using $\delta=m$, we would obtain,
for every $k\ge1$ and every unit $a$ modulo $p^k$, a prime
$q\equiv a\pmod{p^k}$ with $q^e\in B$ and $q^e+m\notin B$.
The changes on the identity line would thus meet every class of an
$e$-th power of a unit. Given a proposed bound $C(k+1)^d$, consider
the units $a=1+pz$ for $0\le z\le C(k+1)^d$. For all sufficiently
large $k$, their $e$-th powers are distinct and less than $p^k$, so
they already account for more than $C(k+1)^d$ classes. This is the
required contradiction.
\end{proof}

\subsection{Decidability of the power structure}
Although Semenov's theorem~\cite{Semenov84} suffices for $\Po_p$,
we can also decide its theory by reducing it directly to Presburger
arithmetic on indices. We distinguish number variables ranging over
$\D$ from index variables ranging over $\N$, writing the power
predicate as $\exists i\,(x=p^i)$ and $M_p(x,y,z)$ as
\[
  \exists i,j,h\, (x=p^i\land y=p^j\land z=p^h\land i+j=h).
\]
Apart from Presburger conditions on the indices, the resulting
formulas contain only inequalities and fixed congruences on integral
linear combinations of number variables, constants and terms $p^i$.

Select a number quantifier $\exists x$ with no further number
quantifiers in its scope, allowing arbitrary index quantifiers there.
Fix a residue of $x$ modulo a common multiple $L$ of all congruence
moduli and suppose that a witness exists in this class. Unless the
least witness is the first positive integer in the class, replacing
it by $x-L$ changes the truth of the formula in the scope of
$\exists x$. Some inequality must therefore change for some assignment
of the bound indices, since otherwise the atomic truth values would
agree pointwise. Negating the inequality if necessary, write it as
$ax\le t$ with $a>0$ and $t$ independent of $x$. The change then
forces $ax=t+j$ for some $1\le j\le aL$.

This leaves finitely many candidate expressions for the witness,
including the first positive integer in the class. For each candidate
$(t+j)/a$ we quantify fresh copies of the indices occurring in $t$
and test integrality, positivity and the chosen residue. We substitute
the candidate into the original condition, leaving the original index
quantifiers in place. Since clearing fixed denominators keeps all
tests in the same language, we may repeat the procedure until only
index variables remain.

We can now handle congruences by ultimate periodicity of $p^i$ in $i$
modulo any fixed modulus. For an inequality, write constants as terms
of exponent zero and order the exponents in the signed sum
$\sum_j c_jp^{i_j}$. Split the ordered list at gaps greater than $H$,
where $p^H>\sum_j|c_j|$. Within each group the relative offsets then
have only finitely many possibilities. A group with minimum exponent
$u$ contributes a multiple of $p^u$, whereas the total absolute
contribution of all lower groups is less than $p^u$. Thus the highest
group with a nonzero contribution determines the sign. Testing the
relative offsets and including the case in which all groups contribute
zero gives a Presburger formula on the indices.

\subsection{Least eventual periods}
For a decidable expansion of addition by a finite list of Skolem
relations, the possible least eventual periods depend on which of
two cases the procedure of \cref{prop:algorithm} detects.

\subparagraph*{No valuation mark.}
In this case every definable family of unary sets has a common
eventual period for all its ultimately periodic members. Indeed,
take a definition in $\Po_p$ and apply \cref{lem:linechanges} along
the line obtained by fixing the parameters and varying the argument
of the unary set. The resulting
shift $m$ works for every choice of the parameters. For an ultimately
periodic member, the set of changes under this shift is itself
ultimately periodic and would therefore contain an infinite arithmetic
progression if it were infinite. The lemma rules this out, so there
are only finitely many changes and every least eventual period divides~$m$.

\subparagraph*{A valuation mark at $p$.}
The expansion now defines $V_p$, and all its predicates have definitions
in $\Bu_p$. We shall show that for each definable family there is a
constant $M$ such that every least eventual period divides $Mp^j$
for some $j\ge0$.

Take a deterministic automaton for the family, fix the parameters and
choose $j$ large enough to read their full base-$p$ expansions. For each
residue $r$ of the varying argument modulo $p^j$, the first $j$ digits
take the automaton to a state from which it need only read the quotient
of that argument by $p^j$, with zeros on the parameter tracks. The state
alone therefore determines the set of accepted quotients. Whenever the
member is ultimately periodic, so is each of these quotient sets.

Since there are only finitely many states, we can choose $M$ independently
of the parameters by taking a common multiple of the least eventual periods
of all ultimately periodic quotient sets obtained this way. Adding $Mp^j$
preserves $r$ and adds $M$ to the quotient, so $Mp^j$ is an eventual
period of the member.

To see why we cannot dispense with the power of the prime, consider the
family $V_p(x)\ge z$ with $z=p^j$. Its members are the sets of positive
multiples of $p^j$, whose least periods are precisely the numbers $p^j$.
As these periods have no common multiple, the two cases are disjoint.

\section{Scope of the Lean formalisation}\label[appendix]{app:lean}
The Lean development proves both directions of the classification on
positive integers under the explicit hypotheses below. The search for a common language in which to define the input relations
is verified independently of these hypotheses, while interpreting
failure as undecidability requires additional theorems.

\subsection{Statements and hypotheses}
A Skolem presentation specifies an arity, a finite set of named primes
and a multiplicative formula. Lean represents a relation of arity $d$
by a predicate on positive tuples indexed by $\{0,\ldots,d-1\}$ and
expresses definability by the existence of a formula with that
interpretation. To state decidability, the development encodes sentences
of relational expansions of addition by natural numbers and uses
\LeanId{ComputablePred} to express that the set of true sentence codes
is computable. The definition \LeanId{TameCore} expresses the failure
of both \condition{U} and \condition{P}, while compatibility quantifies
over finite lists, allowing repetitions and mixed arities.

The three fields of \LeanId{Unary.PrimeInputs} specify the following
consequences of the arithmetic estimates.
\begin{enumerate}[(1)]
\item For $1\in J$ and fixed $k$, \LeanId{offsets} requires at least
$H^k/C$ distinct vectors of $k$ successive gaps bounded by $H$ to
occur in runs in $\cP_S(J)$ for arbitrarily large $H$, with fixed
$C$. Taking first differences in \cref{lem:offsets} gives precisely
these vectors, with the convention that the code stores each gap
minus one.
\item The field \LeanId{linearPrimes} requires simultaneous prime
values with arbitrarily large variables for the systems satisfying
the local congruence conditions and having the form
$\gamma_j+\Pi x_j+ij(\omega+\Pi y)+i(i+1)$ in \cref{app:labels}.
Lean verifies the congruences and the exclusion of unwanted labels.
The lower bound on the variables follows by discarding the $O(N^{d-1})$
points of a box at which some variable falls below a fixed bound.
\item The field \LeanId{grids} records a finite consequence of
\cref{lem:grids}. Once the row length $l$ is fixed, we choose $D$.
For each $M,B$ we then need common integers $H,R$ and more than
$B(R+1)(H+1)$ distinct starts $N>B$ satisfying $BH^2<N$ and
$N+H\le R^2$, with the required grids in $[N,N+H]$ for $1\le n\le M$.

To obtain these starts with $D$ fixed, take $H\asymp X^{2/5}$ large
enough to cover the intervals for $T\in[X,2X]$ and put
$R=\lceil\sqrt{2DX+H}\rceil$. Since $N=DT$, the inequality $BH^2<N$
eventually holds for every such start. The required threshold is
$O_{B,D}(X^{9/10})$, whereas the lemma supplies a positive proportion
of $X$ distinct starts. Lean proves the exclusion of higher powers
and both interpolation steps of \cref{prop:primepowers}.
\end{enumerate}

The structure \LeanId{Compatibility.External} groups these three
inputs in the field \LeanId{primes} and adds two hypotheses about
theories. The field \LeanId{distinct} asserts the undecidability of
addition with just two unary power predicates for distinct
primes~\cite{HieronymiS22}, while \LeanId{targets} supplies
decidability of $\Bu_p$ and $\Po_p$ for each fixed prime on the chosen
codes~\cite{Buchi60,BruyereHMV94,Semenov84}. Both the reduction from
two definable power predicates and the reduction to a common structure
include the translation of sentence codes.

\subparagraph*{Sentence codes and the external theorems.}
In \LeanId{PositiveSentence.lean}, the set \LeanId{TheoryD} consists
exactly of the codes of true closed formulas whose variables range
over positive integers, so invalid sentence codes lie outside the set.
In \LeanId{SingleLanguages.lean}, the valuation target uses a binary
graph, while the power target uses symbol $0$ for the unary predicate
$p^\N$ and symbol $1$ for the ternary graph $M_p$. All other combinations
of symbol and arity are interpreted as false.

To apply a decision procedure, we therefore parse the code, reject
invalid codes and translate atoms into the indicated language. In doing
so we can restrict variables to positive integers and replace function
symbols by their graphs. For the reduction in the other direction, we
encode an ordinary sentence about the two power predicates using the
two unary symbols in the corresponding list. The zero cases of
\cref{sec:prelim} translate the standard natural-number theory to the
positive domain, so a decision procedure for the coded list would
decide the theory in~\cite{HieronymiS22}. This argument justifies the
application of the external results on paper. Release~16 takes the
corresponding statements about codes as hypotheses.

\subsection{How to locate the proofs}
\Cref{tab:lean} lists declarations relative to \LeanId{Skolem.FV}.
An entry of \emph{none} means that no fields of \LeanId{External}
are needed, though the hypotheses of the statement still apply.
The compact distribution groups the proofs into 48 files under
\LeanId{Skolem}. Each group retains the original module names in
comments, so one can also locate a proof by searching for its earlier
module name. The file \LeanId{Results16.lean} contains the namespaces
\LeanId{Readiness} and \LeanId{Results16}.

\begin{table}[!t]
\caption{Selected results of Release~16 with the original Lean declaration names.}\label{tab:lean}
\centering
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.17\linewidth}@{}}

\toprule
Statement & Namespace and declarations & Inputs used\\
\midrule
\Cref{thm:main}, equivalences and algorithm & \LeanId{Compatibility} \newline
\LeanId{theorem6a_tame}, \LeanId{tame_iff_common}, \LeanId{solve_decision} &
\LeanId{External} for decidability\\
One input & \LeanId{Readiness} \newline \LeanId{theorem2}, \LeanId{theorem2_effective} & \LeanId{External}\\

Uniqueness in \cref{thm:main} & \LeanId{Readiness.prime_unique} & none\\
\Cref{thm:paramfree}, full equivalence & \LeanId{Readiness.theorem3_all} & \LeanId{External}\\
Cofinite and unary conclusions, \cref{cor:primes} on $\D$ & \LeanId{Readiness} \newline
\LeanId{parameter_free_cofinite}, \LeanId{theorem3_one}, \LeanId{corollary4} & \LeanId{primes}\\
\Cref{thm:undec}, full statement & \LeanId{Results16} \newline
\LeanId{theorem5_complete} & \LeanId{External}\\
\Cref{thm:families}(a,b) & \LeanId{Compatibility} \newline \LeanId{theorem6a_all},
\LeanId{compatible_iff_pairs}, \LeanId{theorem6b} & \LeanId{External}\\
\Cref{thm:families}(c) and membership & \LeanId{Patterns.Classify} \newline
\LeanId{theorem6c}, \LeanId{theorem6_membership} & none\\
\Cref{cor:korec} & \LeanId{Compatibility.corollary7} & none\\
\Cref{cor:transfer} for coded signatures & \LeanId{Compatibility.corollary8} & \LeanId{primes},
\LeanId{distinct}\\
\Cref{cor:local}, including moduli and bases & \LeanId{Results16} \newline
\LeanId{corollary9_complete}, \LeanId{corollary9_effective} & none\\
\Cref{thm:containment} on $\D$ and $\N$ & \LeanId{Containment} \newline
\LeanId{theorem10}, \LeanId{theorem10_nat_formula} & none\\
\Cref{lem:linechanges} & \LeanId{PowerCuts.lemma51} & none\\
\bottomrule
\end{tabularx}
\end{table}

The equivalence of \iref{it:pf-eq}--\iref{it:pf-sec} in
\cref{thm:paramfree} and the sharp stabilisation bound in \cref{prop:sharp}
use no external fields. The same holds for \cref{lem:recognise,prop:full}
and for both the classification and the common target in a tame expansion.

The two multiplication assertions of \cref{thm:undec} have different
dependencies. For \condition{U}, \LeanId{Unary.theorem19_of_primes}
uses the three prime estimates to obtain multiplication, and
\LeanId{ParameterFree.transfer_mult} transfers the definition to the ambient
expansion. The converse, \LeanId{ParameterFree.unary_of_mult},
uses the primes as a witness with empty support and needs no external
input. For \condition{G}, the equivalence follows from
\LeanId{Readiness.positions_iff} without external inputs.

The declarations in \LeanId{Theorem6ab.lean} quantify over sets of
relations tagged with their arities. While \LeanId{theorem6} includes
part~(a) for finite sets, \LeanId{theorem6a_all} and
\LeanId{compatible_iff_pairs} give the two equivalences for arbitrary sets.

\subparagraph*{Computing definitions.}
In \LeanId{Compatibility}, \LeanId{solve} tries both targets at each named
prime and at $2$. If it succeeds, it returns definitions in the chosen
target and a translation of sentences. The theorem \LeanId{Solution.reduction}
shows that this translation is primitive recursive on codes. If the search
fails, \LeanId{badPair} returns two input entries with no common target.
The pair suffices because proving undecidability requires no algorithm to
construct definitions of the two power predicates. Both proofs about the
search are independent of the decision procedures.

\subparagraph*{Unary containment.}
The coding lemma \LeanId{UnaryCode.transfer} applies to tuples of
powers of any finite length. For \cref{thm:containment}, Lean needs it
only for the graph on pairs of powers that a failure of the order test
would produce.

Transferring this graph would
contradict the section bound in the target. Once the order test
succeeds, the existing reconstruction gives the required definition.
For the conclusion over $\N$, \LeanId{NatFaces} splits off zero both
in the free coordinates and in the quantified variables.

\subparagraph*{Reproduction and limits.}
Release~16 uses Lean 4.24.0 and the Mathlib revision pinned in the
Lake manifest. From the \LeanId{lean} directory, the following commands
build the proofs and display the main statements together with their
axiom dependencies.
\begin{verbatim}
lake exe cache get
lake build
lake env lean MainResults16.lean
\end{verbatim}
For all 2,070 public theorems, the individual dependency checks are in
\LeanId{Audit.lean}. The only axioms used are \LeanId{propext},
\LeanId{Classical.choice} and \LeanId{Quot.sound}. The prime estimates
and the external decision results remain explicit hypotheses.

The separate counter-machine argument, the direct decision procedure
in \cref{app:periods} and the classification of eventual periods have
paper proofs only. The formal passage between $\D$ and $\N$ described
above concerns \cref{thm:containment}.
\end{document}